\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Quasi-Fuchsian manifolds with particles are determined by the metric or by the bending of their convex core},pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\T}{\mathcal{T}}
\newcommand{\ML}{\mathcal{ML}}

\newcommand{\QF}{\mathcal{QF}}
\newcommand{\F}{\mathcal{F}}

\newcommand{\U}{\mathcal{U}}
\newcommand{\Ow}{O_{\mathrm w}}

\newcommand{\I}{\mathrm{I}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hess}{Hess}

\DeclareMathOperator{\dvg}{div}

\DeclareMathOperator{\artanh}{artanh}
\DeclareMathOperator{\area}{area}

\title[Convex cores of manifolds with particles]{Quasi-Fuchsian manifolds with particles are determined by the metric or by the bending of their convex core}
\author{Tejasvi Singh Tomar}
\date{}
\subjclass[2020]{Primary 57K32; Secondary 30F60, 53C24, 57K20, 35J57}
\keywords{hyperbolic cone-manifolds, particles, convex core, bending laminations, dual volume, rigidity}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
A quasi-Fuchsian manifold with particles is a hyperbolic cone-manifold homeomorphic to $S\times\mathbb R$, where $S$ is a closed surface, whose singular lines join the two ends and have fixed cone angles in $(0,\pi)$, with at least four lines if $S$ is a sphere. We prove that such a manifold is determined up to isotopy by the two metrics on the boundary of its convex core, and also by the two bending laminations if it is not Fuchsian. This answers two questions of Lecuire and Schlenker, who proved existence, and uniqueness for laminations supported on closed curves. We also prove that every pair of a metric on one side and an admissible lamination on the other side is realized by exactly one manifold. The proof extends the second variation formula of Dular and Schlenker for the dual volume to manifolds with singular lines, and it is here that we use that the cone angles are smaller than $\pi$. For laminations we vary the cone angles and use the theorem of Bonahon and Otal for manifolds without singularities; for mixed data we use a preprint of the author.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{Results}\label{sec:results}
Let $S$ be a closed oriented surface, let $x=(x_1,\dots,x_n)$ be distinct points of $S$ with $n\ge1$, and let $\theta=(\theta_1,\dots,\theta_n)\in(0,\pi)^n$. A \emph{quasi-Fuchsian manifold with particles} is a complete hyperbolic cone-manifold $(M,g)$ with $M=S\times\R$, whose singular locus is the union $\Sigma$ of the lines $\Sigma_i=\{x_i\}\times\R$ with cone angles $\theta_i$, and which contains a non-empty compact convex subset. We assume that $n\ge4$ if $S$ is a sphere; if $S$ is a torus or has higher genus, $n\ge1$ is sufficient. These are the assumptions in~\cite[Def.~1.3]{LS14}. A subset $K$ is \emph{convex} if every geodesic segment with endpoints in $K$ is contained in $K$. These manifolds were studied by Moroianu and Schlenker~\cite{MS09} and by Lecuire and Schlenker~\cite{LS14}. We denote by $\QF$ the space of these metrics up to isotopies that preserve every line $\Sigma_i$.

The convex core $C(g)$ is the smallest non-empty compact convex subset of $(M,g)$. If it is a totally geodesic surface, then $g$ is called \emph{Fuchsian}, and we write $g\in\F$. Otherwise the boundary of $C(g)$ consists of two surfaces, which are orthogonal to $\Sigma$ and are pleated along geodesic laminations that do not meet $\Sigma$. In this way one obtains a pair of metrics
\[
m(g)=(m_-(g),m_+(g))\in\T\times\T,
\]
where $\T$ is the space of hyperbolic metrics on $S$ with cone angles $\theta_i$ at $x_i$, up to isotopies relative to $x$, that is, isotopies that fix every $x_i$, and a pair of bending laminations
\[
\beta(g)=(\beta_-(g),\beta_+(g))\in\ML\times\ML,
\]
where $\ML$ is the space of measured laminations with compact support in $S\setminus x$. For $g\in\F$ the two metrics are equal, and $\beta(g)=0$.

\begin{theorem}\label{thm:metric}
Let $\theta\in(0,\pi)^n$. The map $m\colon\QF\to\T\times\T$ is a homeomorphism. In particular $g\in\QF$ is determined up to isotopy by the two metrics on the boundary of its convex core.
\end{theorem}

That every pair of metrics occurs is a theorem of Lecuire and Schlenker~\cite[Thm.~1.14]{LS14}, who ask whether it occurs only once~\cite[Question~7.1]{LS14}; this question and the one for bending laminations are already raised in the introduction of~\cite{MS09}. Let $\U\subset\ML\times\ML$ be the set of the pairs $(b_-,b_+)$ with the following two properties. They fill $S$, that is, there is $\eta>0$ with $i(b_-,c)+i(b_+,c)\ge\eta$ for all closed curves $c$ in $S\setminus x$ that are neither contractible nor homotopic to a multiple of a puncture, and every closed leaf of $b_-$ or $b_+$ has weight less than $\pi$.

\begin{theorem}\label{thm:bending}
Let $\theta\in(0,\pi)^n$. The map $\beta$ is a homeomorphism from $\QF\setminus\F$ onto $\U$. In particular $g\in\QF\setminus\F$ is determined up to isotopy by the two bending laminations of the boundary of its convex core.
\end{theorem}

The image of $\beta$ is described by Lecuire and Schlenker~\cite[Thm.~1.13 and Lemma~4.3]{LS14}. They also prove uniqueness if both laminations are supported on closed curves~\cite[Thm.~1.12]{LS14}; we give a different proof of these results. For general laminations uniqueness is~\cite[Question~7.2]{LS14}. Theorems~\ref{thm:metric} and~\ref{thm:bending} answer both questions for all surfaces and angles that are considered in~\cite{LS14}. For $n=0$ they are contained in the theorems for manifolds without singularities; see Section~\ref{sec:history}.

Let $\mathcal V\subset\ML$ be the set of the laminations $b\ne0$ whose closed leaves have weight less than $\pi$.

\begin{theorem}\label{thm:mixed}
Let $\theta\in(0,\pi)^n$. The maps
\[
(m_-,\beta_+),\ (m_+,\beta_-)\colon\QF\setminus\F\to\T\times\mathcal V
\]
are homeomorphisms. In particular $g\in\QF\setminus\F$ is determined up to isotopy by the metric on one side and the bending lamination on the other side of its convex core.
\end{theorem}

If $\beta_+(g)=0$, then $g\in\F$ by Lemma~\ref{lem:image}, and $g$ is determined by $m_-(g)$. So the metric on one side and the lamination on the other one determine every $g\in\QF$. The proof of Theorem~\ref{thm:mixed} depends on the uniqueness theorem for manifolds without singularities in the author's preprint~\cite[Thm.~1.3]{TomT}; see Section~\ref{sec:depend}.

The conformal structures at infinity are treated in the following proposition. Let $\T_{S,x}$ be the Teichm\"uller space of the surface $S$ with the marked points $x$, and let $c(g)=(c_-(g),c_+(g))\in\T_{S,x}\times\T_{S,x}$ be the pair of conformal structures on $S$ at infinity, which are marked by the endpoints of the lines.

\begin{proposition}\label{prop:bers}
Let $\theta\in(0,\pi)^n$. The map $c\colon\QF\to\T_{S,x}\times\T_{S,x}$ is a homeomorphism.
\end{proposition}

This is a theorem of Lecuire and Schlenker~\cite[Thm.~1.7]{LS14}, which is based on the local result of Moroianu and Schlenker~\cite[Thm.~1.5]{MS09}. We follow their argument with the variation of the angles, and prove the necessary compactness in a different way that also covers spheres and tori.

\subsection{Angles of the form \texorpdfstring{$2\pi/k$}{2pi/k}}\label{sec:orbifoldintro}
If all angles are of the form $2\pi/k_i$ with integers $k_i\ge3$, then $(M,g)$ is the quotient of a quasi-Fuchsian manifold without singularities by a finite group. That finite coverings can be used for such angles is pointed out in the introduction of~\cite{MS09}, and coverings of this kind are used in~\cite[Sec.~6.3]{LS14}. Uniqueness then follows from the theorems for manifolds without singularities, also if conformal structures are prescribed. The short argument is given in Section~\ref{sec:covers}.

\begin{proposition}\label{prop:orbifold}
Let $\theta_i=2\pi/k_i$ with integers $k_i\ge3$. Suppose that on each of the two sides one of the data $c$, $m$ and $\beta$ agrees for $g,g'\in\QF$. Then $g=g'$, or $\beta$ is prescribed on both sides and $g,g'\in\F$.
\end{proposition}

In the proof of Theorem~\ref{thm:mixed} this proposition, and with it the theorem in~\cite{TomT}, is used for one choice of the numbers $k_i$, and the general case is reduced to it by a variation of the angles.

\subsection{History}\label{sec:history}
For quasi-Fuchsian manifolds without particles, and more generally for convex co-compact manifolds, Thurston asked whether the metric or the bending lamination on the boundary of the convex core determines the manifold. Bonahon and Otal~\cite{BO04} described the laminations that occur if the boundary is incompressible, and proved uniqueness for laminations supported on closed curves. Dular and Schlenker proved that a convex co-compact manifold is determined by the bending lamination if it is not Fuchsian~\cite{DS24}, and by the metric~\cite{DS26}. Dular extended the result on the lamination to geometrically finite manifolds~\cite{Dul26}. The author extended the result on the metric to geometrically finite manifolds~\cite{TomT} and treated mixed data in~\cite{TomS,TomT}. For a metric or a conformal structure on one side and a lamination on the other, existence is proved by Mesbah~\cite{Mes23}. It is also stated in unpublished notes of Lecuire~\cite{Lec06}, and the proof in~\cite{Mes23} is independent of these notes. Chen and Schlenker~\cite{CS22} treat conformal structures together with metrics or third fundamental forms.

For manifolds with particles Moroianu and Schlenker~\cite{MS09} proved that the angles and the conformal structures at infinity are local parameters, and developed the theory of the convex core. Lecuire and Schlenker~\cite{LS14} proved an analogue of the theorem of Bers and the existence results mentioned above. Chen and Schlenker~\cite{CS19} showed that hyperbolic ends with particles have a unique foliation by surfaces of constant curvature, which is an analogue of a theorem of Labourie~\cite{Lab91}. Their work uses the theorem of Toulisse~\cite[Thm.~1.3]{Tou16} on minimal Lagrangian maps between surfaces with cone points. A question of~\cite[Sec.~7]{LS14} on convex domains with smooth boundary is discussed in Section~\ref{sec:opensmooth}.

Anti-de Sitter manifolds with particles were studied by Bonsante and Schlenker~\cite{BS09,BS12} and by Chen and Schlenker~\cite{CS20}. In this setting the existence of a manifold with prescribed bending laminations is proved in~\cite{BS12}, and that of a manifold with prescribed metrics on the boundary of the convex core in~\cite[Thm.~2]{TomP}. The analogues of Theorems~\ref{thm:metric} to~\ref{thm:mixed} in this setting, with existence and uniqueness, are proved in~\cite[Thms.~1.1 to~1.3]{TomR}; Theorem~\ref{thm:mixed} without particles is contained in~\cite[Thm.~1.4]{TomR}. In the introduction of~\cite{Mes23} Mesbah expects that the compactness result of that paper for a metric on one side and a lamination on the other extends to quasi-Fuchsian manifolds with particles, and hopes that the existence result does as well. Theorem~\ref{thm:mixed} gives existence and uniqueness for these data, and the compactness result is Proposition~\ref{prop:mixedbound}. Our proof of it is different from that in~\cite{Mes23}.

\subsection{Idea of the proof}\label{sec:idea}
For $k\in(-1,0)$ let $N_k(g)$ be the convex domain that is bounded by the two surfaces of constant curvature $k$ in $(M,g)$, which exist and are unique by a theorem of Chen and Schlenker~\cite{CS19}. Dular and Schlenker~\cite{DS26} compute the second derivative of the dual volume of such domains by an integration by parts. The deformation is represented by a tensor $\dot g$ that is traceless and divergence-free, and the formula contains the integral of $|\dot g|^2$ over $N_k(g)$ and terms on the boundary that are controlled by the variation of the boundary metric. For $k\to-1$ this gives uniqueness.

In the presence of singular lines three points have to be discussed. The first one is the normalization of the deformation. We obtain it from a variational problem for a vector field $V$ on $N_k(g)$. Near a line of angle $\theta$, the components of $V$ orthogonal to the line can contain terms of the order $r^{2\pi/\theta-1}$, where $r$ is the distance to the line. Since $\theta<\pi$, this exponent is larger than one, so that these terms have bounded first derivatives, and it turns out that the first derivatives of $V$ are bounded, also at the points in which the lines meet the boundary (Proposition~\ref{prop:gradient}). With this bound the integration by parts can be done with cut-off functions, and the lines do not contribute (Proposition~\ref{prop:identity}). The second point is the limit $k\to-1$, for which we show that the mean curvature of the surfaces does not concentrate at the cone points. The third point is that the bound from below for the integral of $|\dot g|^2$ must not depend on $k$. For this it is enough to consider a compact set in the interior of the convex core that does not meet the lines. Theorem~\ref{thm:metric} then follows as in~\cite{DS26}.

For Theorem~\ref{thm:bending} we use a comparison of the second derivative of the dual volume with that of the length of the bending lamination, which was proved in~\cite{TomT} for manifolds without singularities and laminations supported on closed curves. We extend it to all laminations (Proposition~\ref{prop:hessian}). Together with the fact that the map $m$ is locally Lipschitz, it implies that $\beta$ is locally injective on $\QF\setminus\F$. So $\beta$ is a local homeomorphism. The same method shows that $(m_-,\beta_+)$ is a local homeomorphism.

For the global statements we consider all cone angles in $(0,\pi)^n$ together, as Lecuire and Schlenker do for the conformal structures at infinity~\cite[Sec.~6.3]{LS14}. We prove a compactness theorem for sequences of metrics with varying angles for which the bending laminations converge in $\U$, or for which the metric on one side converges and the lamination on the other side converges in $\mathcal V$ (Propositions~\ref{prop:laminationbound} and~\ref{prop:mixedbound}). It follows that $\beta$, together with the angles, is a covering of $\U\times(0,\pi)^n$. The number of preimages of a pair of laminations does therefore not depend on the angles. For angles of the form $2\pi/k_i$ and laminations that are supported on closed curves it is one by the theorem of Bonahon and Otal~\cite{BO04}. Since these laminations are dense, it is always one. For mixed data the argument is the same, with the uniqueness theorem in~\cite{TomT}.

The compactness theorem is proved in the branched covering $\bar S\times\R$, whose cone angles are at least $2\pi$ and whose universal covering is a $\mathrm{CAT}(-1)$ space. If the metric on one side of the convex core is not bounded, then there are points of the boundary of the lifted core that are close to each other in space but not on the boundary. We show that near these points the lifted core converges to a complete totally geodesic surface (Lemma~\ref{lem:flat}). So its boundary consists of two almost flat sheets there. If both belong to the same side of the core, then the lamination on this side has a closed leaf whose weight is at least $\pi$ in the limit (Proposition~\ref{prop:sameside}). If they belong to different sides, then there are closed curves that are almost not bent on both sides, and the limit laminations do not fill $S$; if the metric on the other side is bounded, one obtains directly that the first metric is bounded, too. A similar use of the covering gives the existence of the convex core for the sphere, for which $M$ is simply connected, and the compactness of sequences whose boundary metrics are bounded (Propositions~\ref{prop:P0} and~\ref{prop:compactness}).

The proofs do not require a theory of shear-bend coordinates for surfaces with cone points, and we do not use that $m$ is differentiable.

\subsection{Results on which the proofs depend}\label{sec:depend}
The proofs of Theorems~\ref{thm:metric} to~\ref{thm:mixed} and of Proposition~\ref{prop:bers}, which is used in all of them, depend on the following results of other authors and, in the last item, of the author.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The local parametrization of manifolds with particles by the conformal structures at infinity and the angles, and by their holonomy, the irreducibility of the holonomy, and the properties of convex sets, by Moroianu and Schlenker~\cite{MS09}. For the sphere see Section~\ref{sec:conesurfaces}.
\item The existence, the uniqueness and the behaviour at the cone points of the surfaces of constant curvature, by Chen and Schlenker~\cite{CS19}. That paper uses the theorem of Toulisse~\cite{Tou16}.
\item The compactness theorem for cone-manifolds with angles at most $\pi$ and the classification of non-compact Euclidean cone-manifolds, by Boileau, Leeb and Porti~\cite{BLP05}.
\item The theorem of Dehn, Nielsen and Baer for punctured surfaces~\cite{FM12} and a characterization of products among $3$-manifolds~\cite[Thm.~10.2]{Hem76}. They are used for the markings (Lemma~\ref{lem:isotopy}).
\item The Fenchel--Nielsen coordinates for surfaces with cone points~\cite{CS20}, the collar theorem of Dryden and Parlier~\cite{DP07}, the theorem of Bers for the closed surface $\bar S$, and the results of Maclachlan and Harvey~\cite{MH75} on Teichm\"uller spaces of coverings.
\item For Theorem~\ref{thm:bending} the theorem of Bonahon and Otal~\cite{BO04} that a quasi-Fuchsian manifold without singularities is determined by its bending laminations if these are supported on closed curves, and that all such pairs of laminations with weights less than $\pi$ that fill the surface occur.
\item For Theorem~\ref{thm:mixed}, in addition, the uniqueness theorem for mixed data without singularities in the author's preprint~\cite[Thm.~1.3]{TomT}, which is based on~\cite{DS26,Dul26,TomS}. For manifolds without cusps, which is the case used here, it is~\cite[Thm.~1.1]{TomS}.
\end{enumerate}
In addition we use standard facts on elliptic systems, on $\mathrm{CAT}(-1)$ spaces, on pleated surfaces and on curvature measures of convex sets, which are cited where they are used. The compactness results that we need are proved here for all surfaces considered, also in the cases that are known from~\cite{LS14}. Apart from this we use an elementary construction of annuli in~\cite[Lemma~3.2 and Claim~3.3]{LS14}; its use in Section~\ref{sec:shortcut} is taken from~\cite[Claim~3.5]{LS14}. The proofs of~\cite[Thm.~1.12]{LS14} by Lecuire and Schlenker and of the theorem in~\cite{BO04} both use the local rigidity theorem of Hodgson and Kerckhoff~\cite{HK98} for cone-manifolds. Here it enters only through results on manifolds without singularities.

The method for Theorem~\ref{thm:metric} and for the local results is that of the preprints~\cite{DS26} and~\cite{TomT}. The integration by parts of~\cite{DS26} and the comparison of second derivatives in~\cite{TomT} are proved here in the form that we need, so that Theorems~\ref{thm:metric} and~\ref{thm:bending} do not depend on these preprints. Propositions~\ref{prop:orbifold} and~\ref{prop:orbifoldminimum} depend on~\cite{DS24,DS26} and on the results of~\cite{TomT}. All statement numbers refer to the versions given in the list of references.
\space
\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}\label{sec:conventions}
The pair $(S,x)$ is a surface of genus at least two with $n\ge1$, a torus with $n\ge1$, or a sphere with $n\ge4$. In all cases $\sum_i(2\pi-\theta_i)>2\pi\chi(S)$, and $S$ carries hyperbolic metrics with the cone angles $\theta_i$.

We write $M_r=M\setminus\Sigma$, and $r$ denotes the distance to $\Sigma$, or to $x$ on a surface. The model space $\HH^3_\vartheta$ with a singular line of angle $\vartheta$ has the metric
\begin{equation}\label{eq:fermi}
dr^2+\sinh^2r\,d\phi^2+\cosh^2r\,dz^2,\qquad\phi\in\R/\vartheta\Z .
\end{equation}
Let $\alpha\in(0,1)$ be a number with $\alpha<2\pi/\theta_i-2$ for all $i$. It exists because $\theta_i<\pi$, and it may be decreased finitely many times. For a tensor $T$ that is defined and smooth near a cone point or a singular line, but not on it, we write $T=\Ow(r^a)$ if $|\nabla^jT|\le C_jr^{a-j}$ for all $j\ge0$. If a family of tensors is considered, the constants are uniform on compact sets of parameters.

Two maps from a subset of $S\setminus x$ to $S\setminus x$ are called \emph{homotopic in $S\setminus x$} if there is a homotopy between them whose image does not contain points of $x$. For two or more marked points this is a stronger condition than the existence of a homotopy in $S$ that fixes the points of $x$: a Dehn twist about a curve that bounds a disc with two points of $x$ satisfies the second condition with respect to the identity, but not the first one. The points of $\T$ and of $\ML$ and the metrics in $\QF$ are marked by the \emph{pure mapping class group} of $(S,x)$, that is, the group of isotopy classes relative to $x$ of the orientation preserving homeomorphisms of $S$ that fix every $x_i$. A homeomorphism $f$ of this kind is isotopic to the identity relative to $x$ if and only if its restriction to $S\setminus x$ is homotopic to the identity in $S\setminus x$, and if and only if it induces an inner automorphism of $\pi_1(S\setminus x)$; see~\cite[Chs.~1 and~8]{FM12}. The inclusions of the regular parts of $\partial_\pm C(g)$ and of the surfaces isotopic to $S\times\{t\}$ in $M_r$, and the projection $M_r\to S\setminus x$, are homotopy equivalences. For $\partial_\pm C(g)$ this follows from Lemma~\ref{lem:cone}(c): a component of $M_r\setminus C(g)$ is homeomorphic to $F\times(0,\infty)$, where $F$ is the regular part of the unit normal bundle on this side, and the projection of $F$ to the regular part of $\partial_\pm C(g)$ is a homotopy equivalence, because its fibres are points or arcs. As this component is a neighbourhood of an end of $M_r=(S\setminus x)\times\R$ and a product, its inclusion in $M_r$ is a homotopy equivalence. We say that a map $f$ from a subset of $S\setminus x$, or of one of these surfaces, to another one or to $M_r$ is \emph{compatible with the markings} if its composition with the projection to $S\setminus x$ is homotopic in $S\setminus x$ to the projection of its domain. For maps between pairs of surfaces, such as $S\sqcup S$, $\partial C(g)$ and $\partial N_k(g)$ below, we also require that they preserve the indices $-$ and $+$ of the components. A homeomorphism between surfaces that maps $x$ or $\Sigma$ to $x$ or $\Sigma$ is compatible with the markings if its restriction to the regular part has this property.

The surface $\partial C(g)$ for $g\in\F$ is understood as the union of the two sides of $C(g)$. The dimension of $\T$ is $D=6\,\mathrm{genus}(S)-6+2n\ge2$, and $\ML$ is a manifold of the same dimension. The Fenchel--Nielsen coordinates identify $\T$ with $\R^D$; see~\cite[proof of Lemma~3.22]{CS20}. We fix this chart and denote by $|\cdot|$ the Euclidean norm on $\T$ and on $\T\times\T$. A \emph{line} in $\T\times\T$ is an affine path in this chart. We also fix a Riemannian metric on $\QF$, whose norm is again denoted by $|\cdot|$, and we use the smooth structure of $\QF$ from Section~\ref{sec:deformations}.

\subsection{Surfaces with cone points and convex sets}\label{sec:conesurfaces}
We collect some facts that hold for all surfaces considered here. The results of~\cite{MS09} that are quoted in this paper are stated there for all closed surfaces. If $S$ is a sphere, then $M$ is simply connected, and~\cite[Lemma~A.13]{MS09} does not give the existence of the convex core, which is used in the proofs of~\cite[Thms.~1.4 and~1.5]{MS09}. We explain why these theorems hold in this case as well.

The existence of the convex core is proved for all surfaces in Proposition~\ref{prop:P0} below. The proof uses only Lemmas~\ref{lem:cone} and~\ref{lem:cover} and the results~\cite[Lemmas~A.10, A.11 and~A.14 and a step in the proof of Lemma~3.6]{MS09} on arbitrary compact convex sets and on a smallest one, whose proofs are independent of the topology of $M$ and of~\cite[Thms.~1.4 and~1.5]{MS09}. With this convex core the constructions in~\cite[Secs.~3 and~4]{MS09} apply. They take place in the ends, that is, in the complement of a compact convex set, near the singular lines, and on the universal covering of $M_r$, and they do not use $\pi_1(M)$. The $L^2$ argument in~\cite[Sec.~5]{MS09} is local or concerns the ends. This gives~\cite[Thm.~1.4]{MS09}. The deduction of~\cite[Thm.~1.5]{MS09} uses two more facts. The first one is that there is no Killing field on $M_r$ except zero. In~\cite[Lemma~6.5]{MS09} this is proved for each end by counting the singular points, of which there have to be at least three if the end is a sphere and at least one if it is a torus. This is contained in our assumptions. The second fact is that the holonomy of the ends, and hence of $M_r$, is irreducible~\cite[Prop.~6.4]{MS09}. It can be seen as follows. The projective structure at infinity on $S\setminus x$ has a developing map $\mathrm{dev}$ to $\C\cup\{\infty\}$. If the holonomy were reducible, we could assume that it fixes $\infty$, so that it consists of affine maps. Then $d\,\mathrm{dev}$ is a meromorphic $1$-form on $S\setminus x$ with values in a flat complex line bundle. It has no zeros, and its poles have order two. At the point $x_i$ the map $\mathrm{dev}$ is, up to an affine map, of the form $\zeta^{\pm\theta_i/2\pi}$ in a suitable coordinate, and the order of the form is $\pm\frac{\theta_i}{2\pi}-1$. The sum of the orders is $-\chi(S)$, since a flat line bundle has degree zero. So $-\chi(S)\le\sum_i\bigl(\frac{\theta_i}{2\pi}-1\bigr)$, that is, $\sum_i(2\pi-\theta_i)\le2\pi\chi(S)$. This contradicts the inequality in Section~\ref{sec:conventions}. In particular there is no circle: the results in Section~\ref{sec:core} up to Section~\ref{sec:goodcovers} use~\cite[Thm.~1.5]{MS09}, but not Proposition~\ref{prop:bers}, which is a consequence of both.

\begin{lemma}\label{lem:cone}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\rho_i=\operatorname{arcosh}(1/\sin(\theta_i/2))$. For every $h\in\T$ the open discs of radius $\rho_i$ around the points $x_i$ are embedded and disjoint. There is $\rho_0>0$, which depends only on $\theta$, with $\rho_0<\rho_i$ for all $i$ and such that no simple closed geodesic and no leaf of a geodesic lamination in $S\setminus x$ meets the discs of radius $\rho_0$ around the points $x_i$.
\item Let $\Theta\subset(0,\pi)^n$ be compact, and let $h_j$ be elements of $\T$ for angles $\theta_j\in\Theta$. If the lengths $L_a(h_j)$ are bounded for every simple closed curve $a$, then the Fenchel--Nielsen coordinates of the $h_j$ are bounded. Finitely many of the functions $L_a$ define an injective immersion of $\T$ in a space $\R^q$.
\item Let $g\in\QF$, and let $K$ be a non-empty compact convex subset of $(M,g)$. The normal exponential map is a homeomorphism from the product of the unit normal bundle of $K$ and $(0,\infty)$ to $M\setminus K$, and the normal rays that meet $\Sigma$ are the ones that are contained in $\Sigma$. The nearest point retraction $M\to K$ does not increase lengths, maps $\Sigma_i$ to $\Sigma_i$ and $M\setminus(K\cup\Sigma)$ to the complement of $\Sigma$, and its restriction to $M_r$ is homotopic to the identity in $M_r$, if $K$ is orthogonal to $\Sigma$. The function $u=\sinh d(\cdot,K)$ satisfies $\Hess u\ge ug$ on $M\setminus K$ in the sense of barriers.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Every simple closed curve in $S\setminus x$ that is neither contractible nor peripheral is homotopic in $S\setminus x$ to a unique closed geodesic, which is simple, since the angles are smaller than $\pi$; see~\cite{DP07}. The first statement is the collar theorem of Dryden and Parlier~\cite[Thm.~3.1]{DP07}, and we include a proof. We put $\omega_i=\theta_i/2$. Let first $i\neq j$ and let $a$ be a shortest segment between $x_i$ and $x_j$. The boundary of a small neighbourhood of $a$ is neither contractible nor peripheral in $S\setminus x$, because of our assumption on $(S,x)$. The geodesic in its class bounds a disc that contains $x_i$, $x_j$ and $a$. This disc is the double of a quadrilateral with the angles $\omega_i,\omega_j$ at the endpoints of $a$ and two right angles. If $\ell$ is the length of $a$ and $L$ that of the geodesic, then
\[
1<\cosh\tfrac L2=\sin\omega_i\sin\omega_j\cosh\ell-\cos\omega_i\cos\omega_j .
\]
Since $\sinh\rho_i=\cot\omega_i$, this is equivalent to $\cosh\ell>\cosh(\rho_i+\rho_j)$. So $\ell>\rho_i+\rho_j$, and the discs with different centres are disjoint if they are embedded.

Suppose that the open disc of radius $\rho_i$ around $x_i$ is not embedded. Then there is a simple geodesic loop $a$ based at $x_i$ of length $2R$ with $R<\rho_i$. It divides the angle at $x_i$ into two parts. By the formula of Gauss and Bonnet neither of the two curves obtained by pushing $a$ to one of its sides is contractible in $S\setminus x$. If $a$ bounds a disc that contains only one point $x_j$ of $x$, we cut this disc along the segment from $x_i$ to $x_j$, whose length $\ell$ is larger than $\rho_i+\rho_j$ by the first step, which applies to every simple geodesic segment between $x_i$ and $x_j$. We get an isosceles triangle with the angle $\theta_j$, and
\[
\sinh R=\sinh\ell\sin\omega_j>\sinh(\rho_i+\rho_j)\sin\omega_j=\sinh\rho_i+\cosh\rho_i\cos\omega_j>\sinh\rho_i,
\]
a contradiction. Otherwise both curves are homotopic to closed geodesics. At least one of the two angles at $x_i$ is at most $\omega_i$. On this side $a$ and the closed geodesic bound an annulus, and a half of it is a quadrilateral with three right angles, an acute angle $\omega\le\omega_i/2$ at $x_i$ and the side $R$ at this angle. The sides that are adjacent to this side do not meet if they are prolonged, so $\omega$ is larger than the angle of parallelism of $R$, and $\sinh R>\cot\omega>\cot\omega_i=\sinh\rho_i$, which is again a contradiction.

A geodesic that has the distance $d>0$ from $x_i$ and is long enough on both sides of the nearest point intersects itself at the distance $R$ from $x_i$ with $\tanh R=\tanh d/\cos\omega_i$, if this is smaller than $\tanh\rho_i$. A simple closed geodesic and a leaf of a geodesic lamination are simple and leave the disc, and a geodesic of a lamination in $S\setminus x$ does not pass through $x_i$. So we can take every $\rho_0$ with $\tanh\rho_0<\tanh\rho_i\cos\omega_i$ for all $i$.

(b) Consider the curves of a pants decomposition of $S\setminus x$, and for each of these curves $a$ a simple closed curve $a'$ that crosses it and is disjoint from the other ones, together with its image under a Dehn twist about $a$. By~\cite[Thm.~3.1]{DP07} a simple closed geodesic of length $L$ has an embedded collar, whose width tends to infinity for $L\to0$, uniformly for angles in $\Theta$. Since the lengths of the curves $a'$ are bounded, the lengths of the pants curves are bounded from below by a positive constant. The length of $a'$ is a strictly convex and proper function of the twist parameter of $a$ that depends continuously on the lengths of the pants curves and on the angles. For parameters in a compact set the properness is uniform, and the twist parameters are bounded. This proves the first statement; for fixed angles see also~\cite[Lemma~3.22]{CS20}. The lengths of the last two curves are strictly convex functions of the twist parameter, and their minima are attained at different points. So their derivatives with respect to this parameter do not vanish simultaneously. If the first length is $f(t)$ as a function of the parameter $t$, then the second one is $f(t+t_0)$ with a constant $t_0>0$. By strict convexity $f(t+t_0)-f(t)$ is strictly increasing, and hence the two lengths determine $t$.

(c) This is~\cite[Lemma~A.11 and the proof of Lemma~A.12]{MS09}. Geodesics that start orthogonally to $\partial K$ diverge, since $K$ is convex, and therefore the retraction does not increase lengths. The normal ray from a point outside $\Sigma$ does not meet $\Sigma$, and if $K$ is orthogonal to $\Sigma$, then the only normal ray at a point of $\Sigma\cap\partial K$ is contained in $\Sigma$. So the segments from points of $M\setminus(K\cup\Sigma)$ to their images under the retraction do not meet $\Sigma$, and they define the homotopy.
\end{proof}

\begin{lemma}\label{lem:cover}
There is a finite Galois covering $\bar S\to S$, branched over $x$, such that $\bar S$ has genus at least two and for every $g\in\QF$ the metric $\bar g$ on $\bar S\times\R$ that is induced by $g$ has cone angles at least $2\pi$. The universal covering $X$ of $(\bar S\times\R,\bar g)$ is a complete $\mathrm{CAT}(-1)$ space, and a connected closed subset of $X$ is convex if it is locally convex.
\end{lemma}
\begin{proof}
Choose integers $k_i$ with $k_i\theta_i\ge2\pi$. If the angles vary in a compact subset of $(0,\pi)^n$, the same integers can be used for all of them. If the $k_i$ are large, then the orbifold with underlying surface $S$ and cone points $x_i$ of order $k_i$ is hyperbolic, and it has a finite Galois covering by a closed surface of genus at least two. Its branching order over $x_i$ is $k_i$. This covering is used in~\cite[Sec.~3.2]{LS14}. A hyperbolic cone metric with angles at least $2\pi$ along lines is locally $\mathrm{CAT}(-1)$, and by the theorem of Cartan and Hadamard $X$ is $\mathrm{CAT}(-1)$~\cite[Ch.~II.4]{BH99}.

Let $Y\subset X$ be closed, connected and locally convex. With its length metric $Y$ is a complete space that is locally isometric to convex subsets of $X$, hence locally $\mathrm{CAT}(-1)$, and the inclusion $Y\to X$ is a local isometry. By~\cite[Ch.~II.4]{BH99} it is injective on fundamental groups and lifts to an isometric embedding of the universal covering of $Y$. Since $X$ is simply connected, $Y$ is its own universal covering, and $Y$ is isometrically embedded and hence convex.
\end{proof}

\subsection{Deformations}\label{sec:deformations}
Let $g_0\in\QF$. By~\cite[Thm.~1.5]{MS09} the metrics in $\QF$ close to $g_0$ correspond to the conjugacy classes of representations of $\pi_1(M_r)=\pi_1(S\setminus x)$ in $\PSL_2(\C)$ that are close to the holonomy of $g_0$ and map the loops around the lines $\Sigma_i$ to rotations by the angle $\theta_i$. These classes form a complex manifold of complex dimension $D$, since the condition on the loops fixes their traces. This defines a complex structure on $\QF$, and $\QF$ is a manifold of real dimension $2D$. If the angles vary, then by the same theorem the metrics close to $g_0$ correspond to the representations for which the loops around the lines are mapped to rotations by angles close to $\theta_i$. We give the union $\mathcal Q$ of the spaces $\QF$ for all $\theta\in(0,\pi)^n$ the corresponding topology. It is a manifold of dimension $2D+n$, and the pair of the conformal structures at infinity and of the angles defines local coordinates. That $\mathcal Q$ is a Hausdorff space is proved in Lemma~\ref{lem:hausdorff}, and the results before that lemma do not use it. The Fuchsian metrics form a real submanifold $\F$ of dimension $D$, which is diffeomorphic to $\T$ and corresponds to representations in $\PSL_2(\R)$. It is totally real, because $\mathfrak{sl}_2(\C)$ is the direct sum of $\mathfrak{sl}_2(\R)$ and $i\,\mathfrak{sl}_2(\R)$ as a module over $\pi_1(M_r)$, and the first cohomology groups split in the same way.

\begin{lemma}\label{lem:deformation}
Let $g_0\in\QF$ and let $W_0\subset M$ be compact. There are a neighbourhood $U$ of $g_0$, a compact set $W$ that contains $W_0$ in its interior, and hyperbolic cone metrics $\mathbf m_g$ on $W$ for $g\in U$ that represent $g$ on $W$, depend smoothly on $g$, and coincide with $\mathbf m_{g_0}$ in a neighbourhood of $\Sigma\cap W$ that does not depend on $g$. More generally there are such metrics for $g$ in a neighbourhood of $g_0$ in $\mathcal Q$. If $\theta_i'$ are the angles of $g$, then $\mathbf m_g$ is equal to
\[
dr^2+(\theta_i'/\theta_i)^2\sinh^2r\,d\phi^2+\cosh^2r\,dz^2
\]
near $\Sigma_i\cap W$, in the coordinates~\eqref{eq:fermi} for $\mathbf m_{g_0}$. In particular, if $g_j\to g_0$ in $\mathcal Q$, then the metrics $\mathbf m_{g_j}$ converge to $\mathbf m_{g_0}$ uniformly in the bilipschitz sense and smoothly on compact subsets of $W\setminus\Sigma$.
\end{lemma}
\begin{proof}
We choose $W$ diffeomorphic to $S\times[-1,1]$ such that $W\cap\Sigma_i$ is a segment, and small tubes $E_i$ around these segments, which are isometric to subsets of $\HH^3_{\theta_i}$. Let $\rho_g$ be a smooth family of representations that corresponds to $g\in U$. The stabilizer of a component of the preimage of $E_i$ in the universal covering of $W\setminus\Sigma$ is generated by a loop $\gamma_i$ around $\Sigma_i$. As $\rho_g(\gamma_i)$ is a rotation by the constant angle $\theta_i$, there are $\psi_{i,g}\in\PSL_2(\C)$, depending smoothly on $g$, with $\rho_g(\gamma_i)=\psi_{i,g}\rho_{g_0}(\gamma_i)\psi_{i,g}^{-1}$ and $\psi_{i,g_0}=\id$. Let $\mathrm{dev}$ be the developing map of $g_0$. On the component of the preimage of $E_i$ we put $\mathrm{dev}_g=\psi_{i,g}\circ\mathrm{dev}$, and extend this equivariantly to the other components. By the relative form of the theorem of Ehresmann and Thurston~\cite[Sec.~I.1.7]{CEG87} these maps extend to $\rho_g$-equivariant local diffeomorphisms on the universal covering of $W\setminus\Sigma$ that depend smoothly on $g$, if $U$ is small. The pull-back of the hyperbolic metric is $\mathbf m_g$. It represents $g$ on $W$, since a cone metric close to $g_0$ is determined by its holonomy. If the angles vary, then $\rho_g(\gamma_i)$ is a rotation by the angle $\theta_i'$, and $\mathrm{dev}$ is replaced on the preimage of $E_i$ by its composition with the map that multiplies the coordinate $\phi$ by $\theta_i'/\theta_i$. The rest of the proof is the same.
\end{proof}

For $v\in T_{g}\QF$ we denote by $\dot{\mathbf m}(v)$ the derivative of $g\mapsto\mathbf m_g$ in the direction $v$. This is a symmetric tensor on $W$ that vanishes near $\Sigma$. A symmetric tensor on an open subset of $W\setminus\Sigma$ \emph{represents} $v$ if it is of the form $\dot{\mathbf m}(v)+\mathcal L_Vg$ with a vector field $V$.

\subsection{Length functions}\label{sec:length}
For $b\in\ML$ let $L_b(h)$ be the length of $b$ for $h\in\T$.

\begin{lemma}\label{lem:lengths}
If $b_j\to b$ in $\ML$, then $L_{b_j}\to L_b$ in $C^q$ on every compact subset of $\T$, for every $q$. In particular $L_b$ is smooth.
\end{lemma}
\begin{proof}
Let $h_0\in\T$ and let $g_0\in\F$ be the Fuchsian metric with $m_\pm(g_0)=h_0$. We consider metrics $g$ in a small ball $\mathcal B\subset\QF$ around $g_0$ and use the metrics $\mathbf m_g$ from Lemma~\ref{lem:deformation}. Let $\eps>0$. If $\mathcal B$ is small, then $\mathbf m_g$ is $(1+\eps)$-bilipschitz to $\mathbf m_{g_0}$ for $g\in\mathcal B$. Let $a$ be a simple closed curve in $S\setminus x$ that is neither contractible nor peripheral. Its geodesic for $g_0$ lies in $C(g_0)$, and by Lemma~\ref{lem:cone}(a) it has a distance of at least $\rho_0$ from $\Sigma$. In the $\mathrm{CAT}(-1)$ space $X$ of Lemma~\ref{lem:cover} for $g$ the lifts of this geodesic are locally quasi-geodesics with constants that tend to $1$ for $\eps\to0$. So the closed geodesic for $g$ in the corresponding class lies in a small neighbourhood of the first one, whose size depends on $\eps$ and not on $a$. For small $\eps$ corresponding points of the two geodesics are joined by short segments that do not meet $\Sigma$, and so the geodesic for $g$ is homotopic to $a$ in $M_r$. Hence the holonomy of $a$ is loxodromic for all $g\in\mathcal B$, and the real part of its complex length $\lambda_a(g)$ is between $\frac12L_a(h_0)$ and $2L_a(h_0)$.

The function $\lambda_a$ is holomorphic on $\mathcal B$, if its imaginary part is normalized to be zero at $g_0$. By the inequality of Borel and Carath\'eodory $|\lambda_a|\le C_1L_a(h_0)$ on a smaller ball $\mathcal B'$, where $C_1$ does not depend on $a$. On $\mathcal B'\cap\F$ we have $\lambda_a=L_a$, if $\F$ is identified with $\T$. For a weighted multicurve $b=\sum_lw_la_l$ let $\Lambda_b=\sum_lw_l\lambda_{a_l}$. Then $|\Lambda_b|\le C_1L_b(h_0)$ on $\mathcal B'$.

Let first $b_j$ be weighted multicurves that converge to $b\in\ML$. The numbers $L_{b_j}(h_0)$ are bounded, and the functions $\Lambda_{b_j}$ form a normal family on $\mathcal B'$. On $\F$ they converge pointwise to $L_b$. As $\F$ is totally real of maximal dimension, a holomorphic function on $\mathcal B'$ is determined by its values on $\mathcal B'\cap\F$, and the whole sequence converges uniformly with all derivatives on compact subsets of $\mathcal B'$. This proves the assertion in this case, and also that $L_b$ is smooth near $h_0$. If the $b_j$ are arbitrary, we approximate each $b_j$ by a weighted multicurve $b'_j$ such that $L_{b_j}-L_{b'_j}$ is smaller than $1/j$ in $C^q$ on the given compact set near $h_0$ and $b'_j\to b$.
\end{proof}
\space
\section{The convex core and sequences of metrics}\label{sec:core}

In this section we prove the facts on convex cores and on convergence that are needed later. For surfaces of genus at least two most of them are known; the sources are given with the statements. The proofs do not depend on the genus. The angles are allowed to vary. Let $\QF_\theta$ be the space $\QF$ for the angles $\theta$, let $\T_\theta$ be the space $\T$, and let $\mathcal Q$ be the union of the spaces $\QF_\theta$ with the topology of Section~\ref{sec:deformations}. We use two parts of the proof of Lemma~\ref{lem:position}: the local convexity near the singular lines, which depends only on Lemma~\ref{lem:cover}, and the formula for the area of $\partial C(g)(t)$, which depends only on Proposition~\ref{prop:P0}. We fix a compact set $\Theta\subset(0,\pi)^n$. The constants in this section depend on $\Theta$ and $(S,x)$, if nothing else is said, and the angles belong to $\Theta$. By its proof the number $\rho_0$ in Lemma~\ref{lem:cone}(a) can be chosen such that it is suitable for all angles in $\Theta$, and we do this. We use the covering of Lemma~\ref{lem:cover} with integers $k_i$ such that $k_i\theta_i\ge2\pi$ for all $\theta\in\Theta$. Let $\bar M=\bar S\times\R$, let $\mathcal G$ be the group of the covering $\bar S\to S$, let $\Gamma=\pi_1(\bar S)=\pi_1(\bar M)$, and let $\hat\Gamma$ be the group of all lifts of the elements of $\mathcal G$ to the universal covering $X$ of $\bar M$. Then $X/\Gamma=\bar M$ and $X/\hat\Gamma=M$. The group $\Gamma$ acts freely and properly discontinuously on $X$. The singular lines of $X$ are the lifts of the lines $\Sigma_i$. The stabilizer in $\hat\Gamma$ of a lift of $\Sigma_i$ is generated by a rotation by the angle $\theta_i$, whose order is $k_i$. The stabilizer in $\Gamma$ of a singular line is trivial, because the preimage of $\Sigma$ in $\bar M=\bar S\times\R$ consists of embedded lines.

\subsection{Existence and shape of the convex core}\label{sec:P0}
\begin{proposition}\label{prop:P0}
Every $g\in\QF$ has a convex core $C(g)$, and it is contained in every non-empty compact convex set. If $g\notin\F$, then $\partial C(g)$ is the union of two surfaces that meet each line $\Sigma_i$ exactly once and orthogonally, are totally geodesic near $\Sigma$, and are pleated along the supports of $\beta_\pm(g)\in\ML$. They are totally geodesic on the discs of radius $\rho_0$ around the points of $\Sigma$, with $\rho_0$ as in Lemma~\ref{lem:cone}(a).
\end{proposition}

If $\pi_1(M)$ is not trivial, this is proved in~\cite[Lemmas~A.13 to~A.15]{MS09} and~\cite[Thm.~2.2 and Lemma~2.6]{LS14}. For the sphere $\pi_1(M)$ is trivial, and we use closed curves in the covering.

\begin{proof}
\emph{Preimages of convex sets.} Let $K\subset M$ be non-empty, compact and convex. We show that the preimage $\tilde K$ of $K$ in $X$ is convex. By~\cite[Lemmas~A.10 and~A.11 and the proof of Lemma~3.6]{MS09}, whose arguments for this do not use the topology of $M$, the complement of $K$ is the product of the unit normal bundle of $K$ and $(0,\infty)$, and for $t>0$ the closed $t$-neighbourhood $K(t)$ has a boundary of class $C^{1,1}$ that is orthogonal to $\Sigma$ and strictly convex. Its preimage $\tilde K(t)$ is closed. It is connected, because $K(t)\setminus\Sigma\to M\setminus\Sigma$ is a homotopy equivalence. It is locally convex: outside the singular lines this is clear, and at a point of a singular line it follows as in the proof of Lemma~\ref{lem:position} below, since near this point $\tilde K(t)$ is the region below the graph of a function that is concave on all segments that do not meet the axis and has derivative zero at the axis. By Lemma~\ref{lem:cover} $\tilde K(t)$ is convex, and so is $\tilde K=\bigcap_{t>0}\tilde K(t)$.

\emph{Existence.} Let $\gamma\in\Gamma$, $\gamma\ne1$. As $\Gamma$ acts cocompactly on $\tilde K$, the isometry $\gamma$ has an axis $a$ in $\tilde K$. The axis of an isometry of a $\mathrm{CAT}(-1)$ space is unique, and hence $a$ does not depend on $K$. So the image of $a$ in $M$ is a non-empty compact set that is contained in every non-empty compact convex set. The intersection of two compact convex sets is convex. Therefore the intersection $C(g)$ of all non-empty compact convex sets is non-empty, compact and convex.

\emph{The boundary.} The set $C(g)$ meets each line $\Sigma_i$ in a compact interval, which is not empty, since the retraction $M\to C(g)$ maps $\Sigma_i$ to itself. The complement of $C(g)$ is homeomorphic to the product of the unit normal bundle of $C(g)$ and $(0,\infty)$, and it has two components, because $M$ has two ends. If $C(g)$ had empty interior and were not a totally geodesic surface without boundary, then its unit normal bundle would be connected. So either $C(g)$ is such a surface and $g\in\F$, or $C(g)$ has interior points and its boundary consists of two surfaces. In the second case the boundary is orthogonal to $\Sigma$ by~\cite[Lemma~A.14]{MS09}. By the minimality of $C(g)$ its boundary has no extreme points outside $\Sigma$, and it is pleated along a geodesic lamination there~\cite{EM87}.

We show that no leaf ends at a point $p$ of $\Sigma_i\cap\partial C(g)$. Let $E$ be the totally geodesic disc orthogonal to $\Sigma_i$ at $p$. As $\partial C(g)$ is orthogonal to $\Sigma_i$, the set $C(g)$ lies on one side of $E$ near $p$. A leaf that ends at $p$ is contained in $E$ near $p$, and then $C(g)\cap E$ contains a point $q\ne p$. Since $\theta_i<\pi$, the convex set $C(g)\cap E$ also contains the geodesic loop based at $q$ around $p$ and the disc bounded by this loop. So $\partial C(g)$ coincides with $E$ near $p$, and there is no leaf near $p$. Hence all leaves are complete simple geodesics of $\partial C(g)\setminus\Sigma$. By Lemma~\ref{lem:cone}(a) they do not meet the discs of radius $\rho_0$ around the cone points. So the lamination has compact support, and $\partial C(g)$ is totally geodesic on these discs.
\end{proof}

In the following $\tilde C(g)\subset X$ denotes the preimage of $C(g)$, and for $g\notin\F$ let $\tilde S_\pm(g)$ be the components of its boundary. They are the preimages of $\partial_\pm C(g)$, and each of them is a universal covering of $\bar S$, because $\partial_\pm C(\bar g)\to\bar M$ is a homotopy equivalence, where $C(\bar g)$ is the preimage of $C(g)$ in $\bar M$. We call $C(\bar g)$ the lifted core. Its boundary carries the lifted metrics $\bar m_\pm$ and laminations $\bar\beta_\pm$.

\subsection{Rigidity of maps that do not increase distances}\label{sec:rigidmaps}
\begin{lemma}\label{lem:lipschitz}
Let $h,h'\in\T$, represented by metrics on $S$, and let $f\colon(S,h)\to(S,h')$ be a map of degree one that does not increase distances and satisfies $f(x_i)=x_i$ for all $i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The map $f$ is an isometry, and $f^{-1}(x)=x$.
\item Let $S^\circ\subset S\setminus x$ be the complement of small open discs around the points of $x$. If $f|_{S^\circ}$ is homotopic in $S\setminus x$ to the inclusion, then $f$ is isotopic to the identity relative to $x$, and $h=h'$ in $\T$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The map $f$ is onto. By the formula of Gauss and Bonnet $h$ and $h'$ have the same area. Since $f$ does not increase the area of measurable sets, it preserves it, and the images of disjoint measurable sets are disjoint up to a set of measure zero. Let $p\in S\setminus x$. For small $\rho$ the image of the disc $D_\rho(p)$ is contained in $D_\rho(f(p))$. If $f(p)=x_i$, then the area of this disc is smaller than that of $D_\rho(p)$ by the factor $\theta_i/2\pi$, which is a contradiction. So $f(p)\notin x$, and $f^{-1}(x)=x$. For small $\rho$ the two discs have the same area. The image of the closed disc $D_\rho(p)$ is compact and has full measure in the closed disc $D_\rho(f(p))$, and it is therefore equal to it. Let $p,p'\in S\setminus x$ be close to each other and at the distance $2\rho$. The open discs $D_\rho(p)$ and $D_\rho(p')$ are disjoint, and so are $D_\rho(f(p))$ and $D_\rho(f(p'))$ up to a set of measure zero. Hence the distance of $f(p)$ and $f(p')$ is at least $2\rho$, and it is equal to $2\rho$. So $f$ is a local isometry from $S\setminus x$ to itself. As $f^{-1}(x)=x$, this map is proper, and it is a covering of degree one. Thus $f$ is an isometry.

(b) By~(a) the map $f$ restricts to a homeomorphism of $S\setminus x$ that extends to $S$ by $f(x_i)=x_i$. The inclusion $S^\circ\to S\setminus x$ is a homotopy equivalence. So $f|_{S\setminus x}$ is homotopic to the identity in $S\setminus x$, and by Section~\ref{sec:conventions} $f$ is isotopic to the identity relative to $x$. Then $h=f^*h'$ represents the same point of $\T$ as $h'$.
\end{proof}

The condition in~(b) is not preserved by uniform limits of maps without an argument, since points close to $x$ can be moved across $x$. In the applications we first use~(a), by which the limit maps $S^\circ$ to a compact subset of $S\setminus x$, and compare the maps only on $S^\circ$.

\subsection{Limits of boundary surfaces}\label{sec:boundarylimits}
Let $g_j\to g$ in $\mathcal Q$ with $g_j\in\QF_{\theta_j}$ and $g\in\QF_\theta$. We represent these metrics on a compact set $W$ as in Lemma~\ref{lem:deformation}. The following lemma is applied to the convex cores and to the domains that are bounded by surfaces of constant curvature.

\begin{lemma}\label{lem:boundarylimit}
Let $K_j\subset(M,g_j)$ be compact convex sets that contain $C(g_j)$, have boundaries orthogonal to $\Sigma$, and converge to $C(g)$ in the Hausdorff topology. If $K_j$ has empty interior, then its boundary is understood as the union of its two sides. Suppose that the path metric on $\partial K_j$ is isometric to $|k_j|^{-1}h_j$ with $k_j\in[-1,0)$, $k_j\to-1$, and with metrics $h_j$ on $S\sqcup S$ in $\T_{\theta_j}\times\T_{\theta_j}$, by isometries $i_j\colon(S\sqcup S,|k_j|^{-1}h_j)\to\partial K_j$ that are compatible with the markings. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $h_j\to m(g)$ in the sense that the Fenchel--Nielsen coordinates converge.
\item Suppose that $g\notin\F$, and that the $h_j$ converge as metrics to a metric $h_\infty$, uniformly in the bilipschitz sense and smoothly on compact subsets of $(S\sqcup S)\setminus x$. Then the maps $i_j$ converge uniformly to the isometry $i\colon(S\sqcup S,h_\infty)\to\partial C(g)$ that is compatible with the markings, and the mean curvature measures of $\partial K_j$, regarded as measures on $S\sqcup S$, converge weakly on $(S\sqcup S)\setminus x$ to the product of the transverse measure of $\beta(g)$ and the length along the leaves.
\end{enumerate}
\end{lemma}
\begin{proof}
We represent $\partial C(g)$ by $(S\sqcup S,m(g))$ with the marking.

(a) For $\eps>0$ let $C_\eps$ be the closed $\eps$-neighbourhood of $C(g)$ for the metric $g$. For large $j$ it contains $K_j$. The nearest point retraction onto $K_j$ for the metric $g_j$ defines maps $f_{j,\eps}\colon\partial C_\eps\to(S\sqcup S,h_j)$. By Lemma~\ref{lem:cone}(c) they are compatible with the markings and map exactly the points of $\Sigma$ to $x$, and they are Lipschitz with a constant that tends to $1$ for $j\to\infty$ and fixed $\eps$, because the metrics $g_j$ converge to $g$ in the bilipschitz sense and $k_j\to-1$. So the lengths of closed geodesics for $h_j$ are bounded, and by Lemma~\ref{lem:cone}(b) the Fenchel--Nielsen coordinates of the $h_j$ are bounded. Consider a subsequence for which the $h_j$ converge to a metric $h$ in $\T_\theta\times\T_\theta$, uniformly in the bilipschitz sense and smoothly on compact subsets of $(S\sqcup S)\setminus x$, for suitable representatives of the isotopy classes relative to $x$.

The retraction $r_\eps\colon\partial C_\eps\to\partial C(g)$ for $g$ does not increase lengths. Conversely, a geodesic segment on $\partial C(g)$ that is transverse to $\beta(g)$ is the image of a path on $\partial C_\eps$ whose length exceeds that of the segment at most by $C\eps$ times the sum of the length and of the transverse measure. Shortest segments on $\partial C(g)$ have bounded length and transverse measure, and the fibres of the retraction are points or arcs of length at most $C\eps$. So the retractions $r_\eps$ change distances for the path metrics at most by $C\eps$. We choose $\eps_j\to0$ so slowly that the maps $f_j=f_{j,\eps_j}$ are defined and Lipschitz with constants that tend to $1$. By the theorem of Arzel\`a and Ascoli, applied to the compositions of $f_j$ with (not necessarily continuous) right inverses of $r_{\eps_j}$, there is a subsequence and a map $f\colon\partial C(g)\to(S\sqcup S,h)$ that does not increase distances such that
\begin{equation}\label{eq:closemaps}
\sup_{\partial C_{\eps_j}}d(f_j,f\circ r_{\eps_j})\to0 .
\end{equation}

We verify the assumptions of Lemma~\ref{lem:lipschitz}, where a component of $\partial C(g)$ is identified with $(S,m_\pm(g))$ by its marking. The points of $\Sigma$ are mapped to the corresponding points of $x$. By~\eqref{eq:closemaps} the maps $f_j$ and $f\circ r_{\eps_j}$ are homotopic as maps to $S\sqcup S$ for large $j$. Since $f_j$ and $r_{\eps_j}$ have degree one, so does $f$. By Lemma~\ref{lem:lipschitz}(a) $f$ is an isometry that maps only the points of $\Sigma$ to $x$. Let $S^\circ\subset\partial C(g)\setminus\Sigma$ be the complement of small open discs around the points of $\Sigma$ in which $\partial C(g)$ is totally geodesic, and let $S^\circ_j=r_{\eps_j}^{-1}(S^\circ)$. The set $f(S^\circ)$ is compact and does not meet $x$. By~\eqref{eq:closemaps}, for large $j$ the points $f_j(p)$ and $f(r_{\eps_j}(p))$ with $p\in S^\circ_j$ are joined by a unique shortest segment, and this segment does not meet $x$. So the two maps are homotopic in $S\setminus x$ on $S^\circ_j$, on each side. By Lemma~\ref{lem:cone}(c), for the metric $g$ and the set $C(g)$ and for the metric $g_j$ and the set $K_j$, the restrictions of $r_{\eps_j}$ and of $f_j$ to the regular part of $\partial C_{\eps_j}$ are compatible with the markings. Near $\Sigma$ the map $r_{\eps_j}$ is a homeomorphism, so that $S^\circ_j$ is the complement of discs around $\Sigma$ in $\partial C_{\eps_j}$, and $r_{\eps_j}\colon S_j^\circ\to S^\circ$ is a homotopy equivalence. It follows that $f|_{S^\circ}$ is compatible with the markings. By Lemma~\ref{lem:lipschitz}(b) $h=m(g)$ in $\T\times\T$. As this holds for every subsequence, (a) is proved.

(b) The maps $i_j$ are uniformly Lipschitz, map $x_i$ to $\Sigma_i$, and have images in a fixed compact set. By the theorem of Arzel\`a and Ascoli every subsequence has a subsequence that converges uniformly to a map $i$. Since $K_j\to C(g)$, the image of $i$ is contained in $\partial C(g)$, and $i$ does not increase the lengths of paths. The map $i$ preserves the indices $\pm$ of the components. Indeed, for a point $p$ of $\partial_\pm C(g)$ outside $\Sigma$ the sets $K_j$ contain a fixed interior point of $C(g)$ near $p$ for large $j$, and near $p$ the surface $\partial K_j$ is a graph as seen from this point, whose rays leave $K_j$ into the end $\pm$. So $p$ is not a limit of points of the other component of $\partial K_j$. Hence $i$ is a map $(S\sqcup S,h_\infty)\to\partial C(g)$ that does not increase distances for the path metrics and maps $x_i$ to $\Sigma_i$. For large $j$ the maps $i$ and $i_j$ are homotopic in $M$, and since the inclusions of the components of $\partial C(g)$ and of $\partial K_j$ in $M$ are homotopy equivalences, $i$ has degree one on each component. By Lemma~\ref{lem:lipschitz}(a), in which a component of $\partial C(g)$ is identified with $S$ by its marking, $i$ is an isometry and maps only $x$ to $\Sigma$. Let $S^\circ\subset(S\sqcup S)\setminus x$ be the complement of small open discs around the points of $x$. The compact set $i(S^\circ)$ does not meet $\Sigma$. So for large $j$ the points $i_j(p)$ and $i(p)$ with $p\in S^\circ$ are joined by a unique shortest segment in $M$ that does not meet $\Sigma$, and $i|_{S^\circ}$ and $i_j|_{S^\circ}$ are homotopic in $M_r$. As $i_j$ is compatible with the markings, so is $i|_{S^\circ}$, and by Lemma~\ref{lem:lipschitz}(b) $i$ is the isometry that is compatible with the markings, which is unique. Hence the whole sequence $i_j$ converges to $i$. As $g\notin\F$, the map $i$ is a homeomorphism onto the surface $\partial C(g)$ embedded in $M$.

Next we consider the mean curvature. Lifted to $\HH^3$, the sets $K_j$ converge locally, near points of $\partial C(g)\setminus\Sigma$, to convex sets with interior points. The mean curvature measures of convex sets are locally determined and depend continuously on the set for the weak topology~\cite{Koh91,Ver19}. For a convex set whose boundary is pleated along a measured lamination this measure is the product of the transverse measure and of the length. This is clear if the bending locus consists of finitely many geodesics, and it follows in general by approximation, since the bending measure is defined as the limit of the bending measures of approximating surfaces that are bent along finitely many geodesics~\cite{EM87}, and these surfaces bound convex sets that converge locally. As the $i_j$ are homeomorphisms that converge uniformly to a homeomorphism, the second statement of (b) follows.
\end{proof}

\subsection{Continuity}\label{sec:continuity}
\begin{proposition}\label{prop:continuity}
Let $g_j\to g$ in $\mathcal Q$. Then $C(g_j)\to C(g)$ in the Hausdorff topology, $m(g_j)\to m(g)$ in the Fenchel--Nielsen coordinates, and $\beta(g_j)\to\beta(g)$ in $\ML\times\ML$.
\end{proposition}

For genus at least two this is~\cite[Lemma~3.16 and its proof]{LS14}.

\begin{proof}
\emph{The convex cores.} Let $u=\sinh d_g(\cdot,C(g))$, and let $C_\delta=\{u\le\delta\}$ for $\delta\in(0,1)$. We show that $C_\delta$ is convex for $g_j$ if $j$ is large, where $\delta$ is fixed. Outside $C(g)$ we have $\Hess_gu\ge ug$ in the sense of barriers by Lemma~\ref{lem:cone}(c). There is $r_0>0$ such that the points of $C_1\setminus C(g)$ with $r\le r_0$ have their nearest points in the discs of radius $\rho_0$ on $\partial C(g)$ in Proposition~\ref{prop:P0}. For $g\in\F$ the core is totally geodesic, and this is also true. In the coordinates~\eqref{eq:fermi} we have at these points
\begin{equation}\label{eq:uflat}
u=\cosh r\sinh|z-z_0|,
\end{equation}
where $z_0$ is the coordinate of the disc. In the representation of Lemma~\ref{lem:deformation} the metric $g_j$ has the form~\eqref{eq:fermi} near $\Sigma$ in the same coordinates $r$ and $z$, with $\phi$ multiplied by a constant. So the function~\eqref{eq:uflat} satisfies $\Hess_{g_j}u=ug_j$ for $r\le r_0$. On the set $\{r\ge r_0\}\cap C_1$ the metrics $g_j$ converge to $g$ smoothly, and $|du|$ is bounded. So $\Hess_{g_j}u\ge(u-\eps_j)g_j$ there with $\eps_j\to0$. Hence, for large $j$, the function $u$ is strictly convex for $g_j$ on $\{\frac\delta2\le u\le1\}$, and the preimage of $C_\delta$ in the space $X$ for $g_j$ is locally convex. It is closed and connected, and by Lemma~\ref{lem:cover} it is convex. As in the proof of Lemma~\ref{lem:position} it follows that $C_\delta$ is convex for $g_j$, and $C(g_j)\subset C_\delta$.

Conversely let $K$ be the Hausdorff limit of a subsequence of $C(g_j)$. Then $K\subset C(g)$. Let $a$ be a geodesic segment of $(M,g)$ with endpoints in $K$. We lift $a$ to $X$. The endpoints are limits of points of the preimages of $C(g_j)$, and the geodesic segments of $g_j$ between these points in $X$ are contained in these preimages. They converge to $a$, since geodesics in $\mathrm{CAT}(-1)$ spaces are unique and stable. So $a\subset K$, $K$ is convex, and $K=C(g)$.

\emph{The metrics.} We apply Lemma~\ref{lem:boundarylimit}(a) to $K_j=C(g_j)$ with $k_j=-1$.

\emph{The laminations.} We first show that
\begin{equation}\label{eq:limsuplength}
\limsup_{j\to\infty}L_{\beta(g_j)}(m(g_j))\le L_{\beta(g)}(m(g)) .
\end{equation}
For $t>0$ let $K(t)$ be the closed $t$-neighbourhood of a set $K$. Let $\delta>0$. For large $j$ the set $C(g_j)$ is contained in the $g_j$-convex set $C_\delta$, and the nearest point retraction maps the boundary of the $1$-neighbourhood of $C_\delta$ for $g_j$ onto the boundary of $C(g_j)(1)$ and does not increase areas. For $j\to\infty$ the $1$-neighbourhoods of $C_\delta$ for $g_j$ converge to that for $g$, and since these sets are convex, the areas of their boundaries converge. With $\sinh\delta'=\delta$ and with the formula for the area of $\partial C(g)(t)$ in the proof of Lemma~\ref{lem:position} we get
\[
\limsup_{j\to\infty}\bigl(A_j\cosh^21+L_{\beta(g_j)}(m(g_j))\sinh1\cosh1\bigr)\le A\cosh^2\delta''+L_{\beta(g)}(m(g))\sinh\delta''\cosh\delta''
\]
with $\delta''=1+\delta'$,
where $A_j$ and $A$ are the areas of the boundary surfaces. They depend only on the angles, and $A_j\to A$. For $\delta\to0$ this gives~\eqref{eq:limsuplength}.

We choose metrics $h_j$ on $S\sqcup S$ that represent $m(g_j)$ and converge to a metric $h_\infty$ that represents $m(g)$. By~\eqref{eq:limsuplength} the laminations $\beta(g_j)$ stay in a compact subset of $\ML\times\ML$. Let $b'$ be the limit of a subsequence. If $g\in\F$, then $L_{b'}(m(g))=0$ by~\eqref{eq:limsuplength}, and $b'=0=\beta(g)$. Let $g\notin\F$. For $(h,b)$ let $M_b$ be the product of the transverse measure of $b$ and the length along the leaves for $h$. It is the mean curvature measure of the boundary of the convex core if $h$ and $b$ are its metric and bending lamination; see the proof of Lemma~\ref{lem:boundarylimit}. It depends continuously on $(h,b)$ on $(S\sqcup S)\setminus x$. So the measures for $(h_j,\beta(g_j))$ converge to that for $(h_\infty,b')$, and by Lemma~\ref{lem:boundarylimit}(b) also to that for $(h_\infty,\beta(g))$. The measure determines the lamination, and $b'=\beta(g)$.
\end{proof}

\subsection{Uniform estimates}\label{sec:uniform}
\begin{lemma}\label{lem:tubes}
There is $\eps_1>0$ such that, for every $g\in\QF_\theta$ with $\theta\in\Theta$, every geodesic segment in $M$ of positive length with endpoints in $\Sigma$ that is orthogonal to $\Sigma$ at its endpoints has length at least $2\eps_1$. So the normal tubes of radius $\eps_1$ around the lines $\Sigma_i$ are embedded and disjoint, and two different singular lines of $X$ have distance at least $2\eps_1$.
\end{lemma}

For segments between different lines this is~\cite[Lemma~2.8]{LS14}, which is also proved by rescaling.

\begin{proof}
Let $2\delta(g)$ be the infimum of the lengths of these segments. The retraction to $C(g)$ maps a path between points of $\Sigma$ to a path between points of $\Sigma$ in $C(g)$ and does not increase its length, and it preserves its homotopy class relative to $\Sigma$. So it is enough to consider segments in $C(g)$, and the infimum is attained and positive. Suppose that the assertion is false. Then there are $g_j\in\QF_{\theta_j}$ with $\theta_j\in\Theta$ and $\delta_j=\delta(g_j)\to0$. After passing to a subsequence $\theta_j\to\theta\in\Theta$. Let $y_j\in\Sigma$ be an endpoint of a segment of length $2\delta_j$. We multiply the metric of $(M,g_j)$ by $(2\delta_j)^{-1}$. For the new metric the ball of radius $\frac12$ around $y_j$ is isometric to a ball around a point of the singular line in a model space, and it contains a smooth ball whose radius is bounded from below, because the angles are. By the compactness theorem of Boileau, Leeb and Porti~\cite[Cor.~3.22]{BLP05}, applied with the centres of these smooth balls as base points, which have bounded distance from $y_j$, a subsequence of the pointed cone-manifolds converges geometrically to a complete Euclidean cone-manifold $\mathcal E$ of dimension three. This means that for every $R$ there are bilipschitz embeddings $\psi_j$ of the ball of radius $R$ in $\mathcal E$ in $(M,g_j)$ with constants that tend to $1$, which map singular points to singular points and regular points to regular points and whose images contain the balls of radius $R-1$ around $y_j$.

The cone-manifold $\mathcal E$ is not compact, since $M$ is not compact and connected. Its cone angles are the limits of angles of $g_j$ and are smaller than $\pi$. Its singular set has no vertices, since different singular segments of $(M,g_j)$ have distance at least one after the rescaling, and it has no circles, since $\Sigma$ has none. It contains a segment of length one that is orthogonal to the singular set at its endpoints. By the classification of non-compact Euclidean cone-manifolds with angles at most $\pi$~\cite[Thm.~4.1]{BLP05} there are only the following possibilities. Either $\mathcal E$ is the product of $\R$ and a cone, and this space does not contain a segment as above. Or $\mathcal E$ is the product of $\R$ and a closed flat surface $\mathcal E_0$ with cone points, or a quotient of such a product by a map $(y,t)\mapsto(\tau(y),-t)$ with an isometric involution $\tau$ of $\mathcal E_0$ that has no fixed points and reverses the orientation. The remaining types on the list are smooth, or have closed singular curves, singular curves of angle $\pi$, or a vertex. In the last two cases with $\mathcal E_0$ the surface $\mathcal E_0$ is orientable, since $\mathcal E$ is. The curvature of a cone point of $\mathcal E_0$ is larger than $\pi$ and smaller than $2\pi$, and the total curvature is $2\pi\chi(\mathcal E_0)>0$. So $\mathcal E_0$ is a sphere, its total curvature is $4\pi$, and it has exactly three cone points. An involution without fixed points permutes the cone points without fixing one, and their number would be even. So the quotient does not occur, and $\mathcal E=\mathcal E_0\times\R$.

For large $j$ the image $\mathcal E_j=\psi_j(\mathcal E_0\times\{0\})$ is a sphere embedded in $S\times\R$ that crosses $\Sigma$ in exactly three points, and it crosses it there, that is, the lines pass from one side of a neighbourhood of $\mathcal E_j$ to the other. If $\mathcal E_j$ does not separate the two ends of $S\times\R$, then it bounds a compact set or its complement is connected. The second case is impossible, because $H_1(S\times\R)$ is generated by curves in $S\times\{t\}$ for arbitrary $t$, which are disjoint from $\mathcal E_j$ for large $t$. In the first case each line crosses $\mathcal E_j$ in an even number of points, which is a contradiction. If $\mathcal E_j$ separates the ends, then each line crosses it in an odd number of points, and $n\le3$. Moreover the map of degree one from $\mathcal E_j$ to $S$ that is given by the projection shows that $S$ is a sphere. But for the sphere we have $n\ge4$, a contradiction.
\end{proof}

We decrease $\rho_0$, if necessary, such that $\rho_0\le\eps_1$ for all angles in $\Theta$.

\begin{lemma}\label{lem:lambdadistance}
There is $\rho_1\in(0,\eps_1)$ with the following property. Let $g\in\QF_\theta\setminus\F$ with $\theta\in\Theta$, and let $p\in\partial C(g)$ be a point whose distance from $\Sigma$ for the path metric of $\partial C(g)$ is at least $\rho_0$. Then its distance from $\Sigma$ in $(M,g)$ is at least $\rho_1$. In particular this holds for the points of the support of $\beta(g)$.
\end{lemma}
\begin{proof}
Let $y\in\Sigma_i$ be the point of $\Sigma$ that is nearest to $p$, let $d=d(p,y)$ and suppose that $d<\eps_1$. By Lemma~\ref{lem:tubes} the disc $\mathcal D$ of radius $\eps_1$ orthogonal to $\Sigma_i$ at $y$ is embedded and isometric to a cone disc of angle $\theta_i$, and $p\in\mathcal D$. The set $K=C(g)\cap\mathcal D$ is convex. We use the following fact. If $q\in K$ has distance $s>0$ from $y$, then $K$ contains the disc of radius $s'$ around $y$, where $\tanh s'=\tanh s\cos\frac{\theta_i}2$. Indeed, $K$ contains the geodesic loop based at $q$ around $y$, whose distance from $y$ is $s'$. A point $z\ne y$ inside the loop lies on the geodesic through $z$ that is orthogonal to the segment from $y$ to $z$. This geodesic leaves the inside of the loop in both directions, and so $z\in K$. As $K$ is closed, $y\in K$.

Suppose first that $p$ is an interior point of $K$ in $\mathcal D$. As $p\in\partial C(g)$, the disc $\mathcal D$ is contained in the support plane of $C(g)$ at $p$ near $p$. The segment from $p$ to $y$ is contained in $K$ by the fact above, and by convexity $K$ and $C(g)$ lie on one side of $\mathcal D$ near this segment. So the segment is contained in $\partial C(g)$, and $d\ge\rho_0$ by assumption.

Suppose now that $p$ is a boundary point of $K$ in $\mathcal D$. By the fact above it is enough to find a point of $K$ whose distance from $y$ is at least $\rho_0$, because then the interior of $K$ contains all points at distance less than $s_0$ from $y$ with $\tanh s_0=\tanh\rho_0\cos\frac{\theta_i}2$, and $d\ge s_0$. If $K$ contains a point at distance $\eps_1$ from $y$, we are done. Otherwise the boundary of $K$ is a closed curve $a$ in $\partial C(g)$, which is contained in one component of $\partial C(g)$, say in $\partial_+C(g)$, and is homotopic in $M_r$ to a loop around $\Sigma_i$. Let $D_0$ be the disc of radius $\rho_0$ in $\partial_+C(g)$ around the point $p_0=\Sigma_i\cap\partial_+C(g)$. It is totally geodesic and orthogonal to $\Sigma_i$ by Proposition~\ref{prop:P0}. If $p_0=y$, then $D_0\subset\mathcal D$, and $K$ contains points at distance $\rho_0$ from $y$. If $p_0\ne y$, then $D_0$ and $\mathcal D$ are disjoint, since they are contained in the embedded tube of radius $\eps_1$ and in different discs orthogonal to $\Sigma_i$. So $a$ is a curve in $\partial_+C(g)\setminus D_0$ that is homotopic in the complement of $\Sigma$ to $\partial D_0$ or to its inverse. We claim that the length of $a$ is at least that of $\partial D_0$, which is $\theta_i\sinh\rho_0$. A shortest curve in the class of $\partial D_0$ in $\partial_+C(g)\setminus D_0$ exists. It does not pass through other cone points, because the angles there are smaller than $\pi$. Outside $\partial D_0$ it is geodesic. If it were different from $\partial D_0$, it would contain a geodesic arc that bounds a disc together with an arc of $\partial D_0$, or it would be a closed geodesic that bounds an annulus together with $\partial D_0$. In both cases the geodesic curvature of $\partial D_0$, seen from the outside of $D_0$, is negative, and since the curvature of the surface is $-1$ and the angles at the endpoints of the arc are not larger than $\pi$, this contradicts the formula of Gauss and Bonnet. This proves the claim. Let $s$ be the maximum of the distances of points of $K$ from $y$. The retraction of the disc of radius $s$ around $y$ to the convex set $K$ does not increase lengths, and hence the length of $a$ is at most $\theta_i\sinh s$. So $s\ge\rho_0$.
\end{proof}

\begin{lemma}\label{lem:lengthbound}
There is a constant $C_\Theta$ with $L_{\beta(g)}(m(g))\le C_\Theta$ for all $g\in\QF_\theta$ with $\theta\in\Theta$.
\end{lemma}
\begin{proof}
Let $g\notin\F$, and let $q\in\tilde S_\pm(g)$ be a point over the support of $\beta_\pm(g)$. By Lemma~\ref{lem:lambdadistance} the ball $B_{\rho_1}(q)$ in $X$ does not meet the singular lines. Since $X$ is a simply connected $\mathrm{CAT}(-1)$ space, this ball is isometric to a ball in $\HH^3$, and $K=\tilde C(g)\cap B_{\rho_1}(q)$ is a convex subset of it. As in the proof of Lemma~\ref{lem:position} we compare the areas of the boundaries of the $t$-neighbourhoods in $\HH^3$ of $K$ and of the ball for $t\to\infty$. It follows that the total mean curvature of $\partial K$ is bounded by a constant $C_1$. The mean curvature measure of $\tilde S_\pm(g)$ is the measure $\tilde M$ that is the product of the transverse measure of the lifted lamination and the length. So $\tilde M(D_{\rho_1}(q))\le C_1$ for the disc of radius $\rho_1$ around $q$ in $\tilde S_\pm(g)$. If $p\in\tilde S_\pm(g)$ is arbitrary, then $\tilde M(D_{\rho_1/2}(p))\le C_1$, since this disc is contained in $D_{\rho_1}(q)$ for a point $q$ of the support, if it meets the support. We integrate this over $p$ in a fundamental domain $\mathcal D$ of $\Gamma$ and exchange the order of integration:
\[
C_1\area(\bar S)\ge\int_{\mathcal D}\tilde M(D_{\rho_1/2}(p))\,da(p)=\int_{\mathcal D}\area(D_{\rho_1/2}(q))\,d\tilde M(q)\ge c_1\,\tilde M(\mathcal D),
\]
where $c_1>0$ is the area of a disc of radius $\rho_1/2$ in the hyperbolic plane. The areas are bounded by a constant, and $\tilde M(\mathcal D)$ is the length of the lift of $\beta_\pm(g)$ to $\bar S$, which is a multiple of the length of $\beta_\pm(g)$.
\end{proof}

\subsection{Homeomorphisms that preserve the singular lines}\label{sec:isotopylemma}
\begin{lemma}\label{lem:isotopy}
Let $\varphi$ be an orientation preserving homeomorphism of $S\times\R$ that preserves the two ends and every line $\Sigma_i$. There is a homeomorphism $f$ of $S$ that preserves the orientation and fixes every $x_i$ such that $\varphi$ is isotopic to $f\times\id$ by an isotopy that preserves every line. The class of $f$ in the pure mapping class group of $(S,x)$ is determined by the outer automorphism of $\pi_1(M_r)=\pi_1(S\setminus x)$ that $\varphi$ induces.
\end{lemma}
\begin{proof}
The automorphism induced by $\varphi$ preserves the conjugacy classes of the loops around the points $x_i$. By the theorem of Dehn, Nielsen and Baer for punctured surfaces~\cite[Ch.~8]{FM12} it is induced by a homeomorphism $f$ of $(S,x)$, whose class is unique. We replace $\varphi$ by $\varphi\circ(f\times\id)^{-1}$ and assume that $\varphi$ induces an inner automorphism. We have to show that $\varphi$ is isotopic to the identity by an isotopy that preserves the lines. The isotopies below are first defined on $S^\circ\times\R$, where $S^\circ$ is the complement of small open discs around $x$, and they are extended to the tubes around the lines. By an isotopy we may assume that $\varphi$ preserves $S^\circ\times\R$ and $\partial S^\circ\times\R$.

Let $F_l=S^\circ\times\{l\}$ for $l\in\Z$. For large $T$ the surface $\varphi(F_0)$ does not meet $S^\circ\times\{T\}$. The region between these two surfaces is a compact irreducible manifold, and the inclusions of the two surfaces are homotopy equivalences. So it is a product~\cite[Thm.~10.2]{Hem76}. The product structure can be chosen such that it is the given one on the annuli in the boundary that come from $\partial S^\circ\times\R$, because these annuli are products and a product structure on an annulus is unique up to isotopy, relative to one boundary curve. Therefore $\varphi$ is isotopic to a homeomorphism that maps $F_0$ to $F_0$. In the same way we obtain that $\varphi$ maps $F_l$ to $F_l$ for all $l\in\Z$, first for $l=\pm1$, then for $l=\pm2$, and so on, where the isotopy for $F_l$ is constant on $S^\circ\times[-|l|+1,|l|-1]$. The restriction of $\varphi$ to $F_l$ induces an inner automorphism, and it is isotopic to the identity; the isotopy may rotate the boundary curves. So we may assume that $\varphi$ is the identity on every $F_l$.

Consider $\varphi$ on $S^\circ\times[l,l+1]$. Let $c_1,\dots,c_n$ be the boundary curves of $S^\circ$. The restriction of $\varphi$ to $c_i\times[l,l+1]$ is isotopic relative to the boundary to the $k_i$-th power of a twist. We show that $k_i=0$. Let $a$ be an essential arc in $S^\circ$ from a point of $c_i$ to a point of $c_{i'}$, where $i'=i$ is allowed. The disc $\varphi(a\times[l,l+1])$ shows that in the free group $\pi_1(S^\circ)$ a relation
\[
c_i^{k_i}=a\,c_{i'}^{k_{i'}}a^{-1}
\]
holds, with a suitable orientation of the curves. Since $S^\circ$ is not an annulus or a disc and $a$ is essential, $c_i$ and $ac_{i'}a^{-1}$ generate a free group of rank two, and $k_i=k_{i'}=0$. So we may assume that $\varphi$ is the identity on the boundary of $S^\circ\times[l,l+1]$. We cut $S^\circ$ along disjoint arcs into a disc. The images of the discs $a\times[l,l+1]$ for these arcs $a$ have the same boundary as the discs themselves, and since $S^\circ\times[l,l+1]$ is irreducible, $\varphi$ is isotopic, relative to the boundary, to a homeomorphism that is the identity on these discs, by the usual argument of innermost circles. The complement of the discs is a ball, and by the theorem of Alexander $\varphi$ is isotopic to the identity relative to the boundary.

On a tube $D\times\R$ around a line, where $D$ is a disc with centre $0$ and radius $1$, the map $\varphi$ is now the identity on the boundary and preserves the line $\{0\}\times\R$. After conjugation by a map $\id\times\varsigma$, where $\varsigma$ is a homeomorphism of $\R$ that grows sufficiently slowly, the displacement $|\varphi(p)-p|$ is bounded. Then for $0<t\le1$ the maps $\varphi_t$ with $\varphi_t(p)=t\varphi(p/t)$ for $p=(y,z)$ with $|y|\le t$ and $\varphi_t(p)=p$ for $|y|\ge t$ define an isotopy from $\varphi$ to the identity, which is reached for $t\to0$. It preserves the line and is constant on the boundary.
\end{proof}

\begin{lemma}\label{lem:hausdorff}
The space $\mathcal Q$ is a Hausdorff space.
\end{lemma}
\begin{proof}
Let $g_j\to g$ and $g_j\to g'$ in $\mathcal Q$. By Lemma~\ref{lem:deformation} the isotopy classes $g_j$ have representatives that converge to $g$ and representatives that converge to $g'$, uniformly in the bilipschitz sense on compact sets. They are related by isometries $\psi_j$ that are isotopic to the identity by isotopies that preserve every line. By the first part of the proof of Proposition~\ref{prop:continuity}, the convex cores of the representatives converge to $C(g)$ and $C(g')$, and $\psi_j$ maps the convex cores to each other. So a subsequence of the $\psi_j$ converges, uniformly on a neighbourhood of $C(g)$, to an isometry onto a neighbourhood of $C(g')$. It extends along the normal rays to an isometry $\psi\colon(M,g)\to(M,g')$, which preserves the two ends and every line. On the complement of small tubes around $\Sigma$ in a compact neighbourhood of $C(g)$ the maps $\psi$ and $\psi_j$ are close to each other for large $j$, and their images have a positive distance from $\Sigma$. So they are homotopic there in $M_r$, and $\psi$ induces an inner automorphism of $\pi_1(M_r)$. By Lemma~\ref{lem:isotopy} $\psi$ is isotopic to the identity by an isotopy that preserves the lines, and $g=g'$ in $\mathcal Q$.
\end{proof}

\subsection{Compactness}\label{sec:compactness}
\begin{proposition}\label{prop:compactness}
Let $g_j\in\QF_{\theta_j}$ with $\theta_j\to\theta$ in $(0,\pi)^n$, and suppose that the Fenchel--Nielsen coordinates of the metrics $m(g_j)$ are bounded. Then a subsequence of $(g_j)$ converges in $\mathcal Q$ to an element of $\QF_\theta$.
\end{proposition}

For genus at least two the convergence without markings is~\cite[Lemma~3.13]{LS14}.

\begin{proof}
We may assume that $\theta_j\in\Theta$. The proof has two steps.

\emph{Step 1. The diameter of $C(g_j)$ is bounded.} For $g_j\in\F$ this is clear. Let $g_j\notin\F$. Fix a finite set of generators of $\Gamma$. Since the metrics $m_\pm(g_j)$ are bounded and marked, there are points $p_\pm=p_{\pm,j}$ on $\tilde S_\pm(g_j)$ that are moved by these generators at most by a constant $C_1$ for the path metrics on $\tilde S_\pm(g_j)$, and such that every orbit of $\Gamma$ on $\tilde S_\pm(g_j)$ has a point at distance at most $C_1$ from $p_\pm$. There is a $\Gamma$-equivariant homotopy equivalence $\tilde S_-(g_j)\to\tilde S_+(g_j)$ that maps the points at distance at most $C_1$ from $p_-$ to points at bounded distance from $p_+$. We join each point of $\tilde S_-(g_j)$ to its image by the geodesic in $X$. These geodesics define an equivariant homotopy in $\tilde C(g_j)$, and since the homotopy has degree one as a map to $C(\bar g_j)$ relative to the boundary, every point of $\tilde C(g_j)$ lies on one of them. So it is enough to show that the numbers $d_j=d(p_{+,j},p_{-,j})$ are bounded.

Suppose that $d_j\to\infty$ for a subsequence. We omit the index $j$. Let $\varsigma\colon[0,d]\to X$ be the geodesic from $p_+$ to $p_-$, and let $\mathcal S=\varsigma([\frac d3,\frac{2d}3])$. The geodesic $\varsigma$ is contained in $\tilde C(g_j)$. Let $u$ belong to a fixed finite subset of $\Gamma$. The distances of $p_\pm$ and $up_\pm$ are bounded by a constant $C_2$. In a $\mathrm{CAT}(-1)$ space the geodesics $\varsigma$ and $u\varsigma$ are therefore exponentially close to each other away from their endpoints: there is a number $s_u$ with $|s_u|\le C_2$ and
\[
d(u\varsigma(t),\varsigma(t+s_u))\le C_3e^{-d/4}\qquad\text{for }\tfrac d4\le t\le\tfrac{3d}4 .
\]
This follows from the comparison with hyperbolic triangles, which gives the bound $C(e^{-t}+e^{-(d-t)})$ for the distance. We apply this to commutators. If $w=u_1u_2u_1^{-1}u_2^{-1}$ with $u_1,u_2$ in the given finite set, then
\begin{equation}\label{eq:commutator}
d(w\varsigma(t),\varsigma(t))\le C_4e^{-d/4}\qquad\text{for }\tfrac d3-1\le t\le\tfrac{2d}3+1
\end{equation}
for large $d$, since the parameters are shifted by a bounded amount and stay in $[\frac d4,\frac{3d}4]$, the errors add up, and the shifts cancel. Since $\Gamma$ is the fundamental group of a closed surface of genus at least two, its commutator subgroup contains commutators, or products of a fixed number of commutators, $w_1,\dots,w_4$ that generate a free group of rank four. We fix them. The estimate~\eqref{eq:commutator} holds for them, with another constant $C_4$.

Suppose that all points of $\mathcal S$ have a distance of at most $e^{-d/8}$ from the union of the singular lines. By Lemma~\ref{lem:tubes} the closed neighbourhoods of radius $e^{-d/8}$ of different singular lines are disjoint for large $d$. As $\mathcal S$ is connected, it is contained in the neighbourhood of one singular line $l$. By~\eqref{eq:commutator} the line $w_1l$ comes closer to $l$ than $3e^{-d/8}$ for large $d$, and $w_1l=l$ by Lemma~\ref{lem:tubes}. This is impossible, since the stabilizer of $l$ in $\Gamma$ is trivial.

So there is a point $z=\varsigma(t)$ in $\mathcal S$ whose distance from the singular lines is larger than $\rho=e^{-d/8}$. The ball $B_\rho(z)$ is isometric to a ball in $\HH^3$. By~\eqref{eq:commutator} the isometry $w_i$ moves the points of $\varsigma$ in this ball at most by $C_4e^{-d/4}=C_4\rho^2$. So near $z$ it is the restriction of an isometry $\phi_i$ of $\HH^3$. We measure the size of an isometry $\phi$ of $\HH^3$ by the number
\[
|\phi|=\rho^{-1}\max\{d(\phi(q),q):q\in B_{\rho/2}(z)\} .
\]
After a rescaling by the factor $1/\rho$ we have isometries of a space of curvature $-\rho^2$, and these groups converge to the isometry group of Euclidean space for $\rho\to0$. So there are constants $\eps_2>0$ and $C_5$, which do not depend on $j$, such that
\begin{equation}\label{eq:zassenhaus}
|\phi\phi'\phi^{-1}\phi'^{-1}|\le C_5|\phi||\phi'|\qquad\text{if }|\phi|,|\phi'|\le\eps_2 .
\end{equation}
The isometry $\phi_i$ preserves the orientation and moves the points of the segment $\varsigma\cap B_{\rho/2}(z)$, whose length is $\rho$, at most by $C_4\rho^2$. So there is a rotation $\phi_i'$ about the geodesic that contains this segment with $|\phi_i\phi_i'^{-1}|\le C_6\rho$. The angle of this rotation is not controlled. But the rotations about a fixed geodesic commute, and hence the isometries that correspond to $v_1=w_1w_2w_1^{-1}w_2^{-1}$ and $v_2=w_3w_4w_3^{-1}w_4^{-1}$ have the size at most $C_7\rho$. For large $j$ this is smaller than $\min(\eps_2,\frac1{2C_5})$. We now fix such a $j$ and define $z_1=v_1$ and $z_{i+1}=z_iv_2z_i^{-1}v_2^{-1}$. By~\eqref{eq:zassenhaus} the sizes of the isometries that correspond to $z_i$ tend to zero for $i\to\infty$. The elements $v_1$ and $v_2$ generate a free group of rank two. In it $z_1$ is not a power of $v_2$, and by induction $z_i$ is not trivial and does not commute with $v_2$: for $i\ge2$ the element $z_i$ belongs to the commutator subgroup and is not trivial, and no non-trivial power of $v_2$ is in the commutator subgroup. So all $z_i$ are different from $1$. As $\Gamma$ acts freely, $0<d(z_iz,z)\to0$ for $i\to\infty$. This contradicts the proper discontinuity of the action of $\Gamma$ on $X$. Hence the $d_j$ are bounded.

\emph{Step 2. Convergence.} Let $y_j\in\Sigma_1\cap C(g_j)$. By Lemma~\ref{lem:tubes} the ball of radius $\eps_1$ around $y_j$ is a standard ball, and it contains a smooth ball whose radius is bounded from below. By~\cite[Cor.~3.22]{BLP05} a subsequence of $((M,g_j),y_j)$ converges geometrically to a complete hyperbolic cone-manifold $(M_\infty,g_\infty)$ with a base point $y_\infty$. For every $R$ and large $j$ we have embeddings $\psi_j$ of the ball $B_R(y_\infty)$ in $(M,g_j)$ that preserve the singular sets and are bilipschitz with constants that tend to $1$. Since the curvature is constant, we can choose the $\psi_j$ such that $\psi_j^*g_j$ converges to $g_\infty$ smoothly on compact sets of regular points and such that, near the singular set, $\psi_j$ is given by the identity in the coordinates $(r,\phi/\theta_i,z)$ of~\eqref{eq:fermi}. Indeed, after conjugations the holonomies converge, and the developing maps, which converge uniformly on compact sets of the universal covering of the regular part, can be changed by equivariant approximation such that they converge smoothly; near the singular set the metrics have a standard form. The cone angles of $g_\infty$ are limits of the angles of $g_j$ and belong to $(0,\pi)$. By Step~1 there is $R$ with $C(g_j)\subset\psi_j(B_R(y_\infty))$ for all large $j$. After passing to a subsequence the sets $\psi_j^{-1}(C(g_j))$ converge to a compact set $C_\infty\subset M_\infty$ in the Hausdorff topology. A geodesic segment of $g_\infty$ with endpoints in $C_\infty$ is a limit of geodesic segments of $\psi_j^*g_j$ with endpoints in $\psi_j^{-1}(C(g_j))$. This is seen in a covering of the ball $B_{R'}(y_\infty)$ for large $R'$ that is branched over the singular set such that the angles become at least $2\pi$, where geodesic segments are locally unique and stable. So $C_\infty$ is convex.

Let $u=\sinh d(\cdot,C_\infty)$ on $M_\infty$ and $N=\{u\le1\}$. By~\cite[Lemmas~A.10 and~A.11]{MS09} $M_\infty\setminus N$ is homeomorphic to $\partial N\times(0,\infty)$, where the singular set corresponds to a product. We claim that for large $j$ the set $\psi_j(N)$ is convex for $g_j$. By Proposition~\ref{prop:P0} the sets $C(g_j)$ contain, for each line $\Sigma_i$ and at each of the two endpoints of $\Sigma_i\cap C(g_j)$, a totally geodesic disc of radius $\rho_0$ that is orthogonal to $\Sigma_i$ and contained in the boundary, and $\rho_0$ does not depend on $j$. So $C_\infty$ has the same property. Near the singular set and outside $C_\infty$ the function $u$ is therefore given by~\eqref{eq:uflat}, and it satisfies $\Hess u=u\,\psi_j^*g_j$ there also for the metric $\psi_j^*g_j$. Away from the singular set the metrics $\psi_j^*g_j$ converge smoothly to $g_\infty$, and $\Hess u\ge ug_\infty$. As in the proof of Proposition~\ref{prop:continuity} it follows that $\psi_j(N)$ is locally convex for $g_j$ and large $j$. The preimage of $\psi_j(N)$ in the space $X$ for $g_j$ is closed and locally convex. It is connected: since $\psi_j(N)$ is connected and contains $C(g_j)$ for large $j$, every component of the preimage meets the preimage of $C(g_j)$, which is connected and contained in it. By Lemma~\ref{lem:cover} it is convex, and $\psi_j(N)$ is convex for $g_j$.

Therefore the complement of $\psi_j(N)$ in $M$ is homeomorphic to $\partial\psi_j(N)\times(0,\infty)$, where $\Sigma$ corresponds to a product. So $\psi_j|_N$ extends to a homeomorphism $\varphi_j\colon M_\infty\to M$ that maps the singular set to $\Sigma$. We identify $M_\infty$ with $S\times\R$ by one of these homeomorphisms, $\varphi_{j_0}$. Then $g_\infty\in\QF_\theta$, since $M_\infty$ contains the compact convex set $C_\infty$, and $\varphi_j$ becomes a homeomorphism of $(S\times\R,\Sigma)$ with $\varphi_j^*g_j\to g_\infty$ in $\mathcal Q$. After passing to a subsequence and changing $j_0$ we may assume that the $\varphi_j$ preserve the orientation, the two ends and every line. By Lemma~\ref{lem:isotopy} $\varphi_j$ is isotopic to $f_j\times\id$ relative to the lines, with homeomorphisms $f_j$ of $(S,x)$, and $(f_j\times\id)^*g_j\to g_\infty$ in $\mathcal Q$. By Proposition~\ref{prop:continuity} the Fenchel--Nielsen coordinates of $f_j^*m(g_j)$ converge. Those of $m(g_j)$ are bounded. Metrics with bounded Fenchel--Nielsen coordinates and angles in $\Theta$ are uniformly bilipschitz to a fixed metric, by maps that are compatible with the markings. So the conformal structures of $m_\pm(g_j)$ and of $f_j^*m_\pm(g_j)$ all lie in one compact subset of $\T_{S,x}$. The conformal structure of $f_j^*m_\pm(g_j)$ is the image of that of $m_\pm(g_j)$ under the class of $f_j$, and the pure mapping class group acts properly discontinuously on $\T_{S,x}$. Hence the $f_j$ belong to finitely many isotopy classes relative to $x$, and for a subsequence they belong to one class, represented by $f$. So $g_j\to((f\times\id)^{-1})^*g_\infty$ in $\mathcal Q$.
\end{proof}

\subsection{Coverings without singularities}\label{sec:goodcovers}
Let $\theta_i=2\pi/k_i$ with integers $k_i\ge3$. The orbifold with the underlying surface $S$ and cone points $x_i$ of order $k_i$ is hyperbolic. For the sphere this follows from $\sum_i(1-\frac1{k_i})\ge\frac83>2$. It has a finite Galois covering $\bar S\to S$ by a closed surface of genus at least two, which is branched of order $k_i$ over $x_i$. For $g\in\QF$ the induced metric $\bar g$ on $\bar S\times\R$ is a complete hyperbolic metric without singularities. The group of the covering is denoted by $\mathcal G$ as before. As in the proof of Proposition~\ref{prop:P0} the preimages of compact convex sets are convex. So $\bar g$ is quasi-Fuchsian, and its convex core is contained in the preimage of $C(g)$. Conversely, the convex core of $\bar g$ is invariant under $\mathcal G$. A geodesic segment of $M$ with endpoints in its image lifts to a geodesic segment with endpoints in this core, so that the image is a compact convex set and contains $C(g)$. Therefore the convex core of $\bar g$ is the preimage of $C(g)$, and the metrics, the bending laminations and the conformal structures at infinity for $\bar g$ are the lifts of those for $g$.

\begin{lemma}\label{lem:descend}
Let $g,g'\in\QF$. If the metrics $\bar g$ and $\bar g'$ on $\bar S\times\R$ are isotopic, then $g=g'$ in $\QF$.
\end{lemma}
\begin{proof}
Let $\varphi$ be an isometry from $(\bar S\times\R,\bar g)$ to $(\bar S\times\R,\bar g')$ that is isotopic to the identity. It is unique, because an isometry of a quasi-Fuchsian manifold that is homotopic to the identity is the identity. For $\varsigma\in\mathcal G$ the map $\varsigma\varphi\varsigma^{-1}$ has the same properties. So $\varphi$ commutes with $\mathcal G$ and induces an isometry $\varphi_0\colon(M,g)\to(M,g')$ that preserves $\Sigma$ and the two ends. The conformal structures at infinity of $\bar g$ and $\bar g'$ are equal in the Teichm\"uller space of $\bar S$. The natural map from the Teichm\"uller space of $(S,x)$ to that of $\bar S$ is injective~\cite{MH75}. Hence $c(g)=c(g')$, and on each side there is a conformal map between the two structures that is isotopic to the identity relative to $x$. It has a lift to $\bar S$ that is isotopic to the identity. The extension of $\varphi$ to the boundary at infinity is a conformal map between the same structures with this property, and the two maps are equal, because there is only one such map. So the extension of $\varphi_0$ to each of the two boundaries at infinity fixes every $x_i$ and is isotopic to the identity relative to $x$. Hence $\varphi_0$ preserves every line $\Sigma_i$, and it acts on $\pi_1(M_r)=\pi_1(S\setminus x)$ by an inner automorphism.

By Lemma~\ref{lem:isotopy} $\varphi_0$ is isotopic to the identity by an isotopy that preserves the lines. So $g=g'$ in $\QF$.
\end{proof}

\subsection{The conformal structures at infinity}\label{sec:bers}
We prove Proposition~\ref{prop:bers}. If $g\in\QF$, then $c(g)\in\T_{S,x}\times\T_{S,x}$ denotes the pair of the conformal structures at infinity. For a simple closed curve $a$ in $S\setminus x$ that is neither contractible nor peripheral let $\mathrm{Ext}_a(c)$ be the extremal length of its class on the punctured surface $S\setminus x$ with the conformal structure $c$.

\begin{lemma}\label{lem:extremal}
Let $g\in\QF_\theta$ and let $A_\pm$ be the areas of $m_\pm(g)$. Then
\[
\mathrm{Ext}_a(c_\pm(g))\ge\frac{L_a(m_\pm(g))^2}{A_\pm+L_{\beta_\pm(g)}(m_\pm(g))} .
\]
\end{lemma}
\begin{proof}
For $t>0$ let $S_t$ be the surface at the distance $t$ from $C(g)$ on the side $\pm$, with the metric induced by $g$. The normal flow from $S_t$ to infinity is quasiconformal with a constant that tends to $1$ for $t\to\infty$, since the principal curvatures of $S_t$ lie in $[\tanh t,\coth t]$. It is compatible with the markings of $S\setminus x$. The nearest point retraction from $S_t$ to $\partial_\pm C(g)$ multiplies lengths at most by $1/\cosh t$ and preserves homotopy classes in the regular parts. So every curve in the class of $a$ on $S_t$ has length at least $\cosh t\,L_a(m_\pm(g))$. The area of $S_t$ is $A_\pm\cosh^2t+L_{\beta_\pm(g)}(m_\pm(g))\sinh t\cosh t$. By the definition of extremal length
\[
\mathrm{Ext}_a(S_t)\ge\frac{\cosh^2t\,L_a(m_\pm(g))^2}{A_\pm\cosh^2t+L_{\beta_\pm(g)}(m_\pm(g))\sinh t\cosh t} .
\]
For $t\to\infty$ and fixed $g$ this gives the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:bers}]
Consider the map
\[
(c,\theta)\colon\mathcal Q\to\T_{S,x}\times\T_{S,x}\times(0,\pi)^n .
\]
By~\cite[Thm.~1.5]{MS09} it is a local homeomorphism. We show that it is proper. Let $g_j\in\QF_{\theta_j}$ such that $\theta_j\to\theta\in(0,\pi)^n$ and $c(g_j)$ converges. The extremal lengths of a fixed simple closed curve for $c_\pm(g_j)$ are bounded. By Lemmas~\ref{lem:extremal} and~\ref{lem:lengthbound} the lengths of all simple closed curves for $m(g_j)$ are bounded, and by Lemma~\ref{lem:cone}(b) the Fenchel--Nielsen coordinates of $m(g_j)$ are bounded. By Proposition~\ref{prop:compactness} a subsequence of $(g_j)$ converges in $\mathcal Q$. The space $\mathcal Q$ is a Hausdorff space by Lemma~\ref{lem:hausdorff}. So the map is a proper local homeomorphism between manifolds, and as its target is connected and simply connected, it is a covering, and the number $N$ of preimages is the same for all points.

Let $\theta_i=2\pi/k_i$ with integers $k_i\ge3$. If $g,g'\in\QF_\theta$ and $c(g)=c(g')$, then the metrics $\bar g$ and $\bar g'$ on $\bar S\times\R$ in Section~\ref{sec:goodcovers} have the same conformal structures at infinity and are isotopic by the theorem of Bers, and $g=g'$ by Lemma~\ref{lem:descend}. So $N\le1$. For $c_-=c_+$ there is a Fuchsian metric with these conformal structures at infinity, and $N\ge1$. Hence $N=1$, the map $(c,\theta)$ is a homeomorphism, and so is $c\colon\QF_\theta\to\T_{S,x}\times\T_{S,x}$ for every $\theta$.
\end{proof}

By Proposition~\ref{prop:bers} the space $\QF$ is connected, and it is homeomorphic to $\R^{2D}$.
\space
\section{Analysis near the singular lines}\label{sec:analysis}

\subsection{Domains and admissible data}\label{sec:domains}
In this section $g\in\QF$ is fixed, and $N\subset M$ is a compact domain that is homeomorphic to $S\times[-1,1]$ and whose boundary consists of two surfaces that meet every line $\Sigma_i$ once. We call $N$ \emph{regular} if $\partial N$ is orthogonal to $\Sigma$ and smooth outside $\Sigma$, and if there is a number $s>0$ for each point $p\in\Sigma\cap\partial N$ such that the shape operator $B$ with respect to the exterior unit normal vector $n$, defined by $B\xi=\nabla_\xi n$, satisfies
\begin{equation}\label{eq:regular}
B\ge0\quad\text{on }\partial N\setminus\Sigma,\qquad B=s\id+\Ow(r^\alpha)\quad\text{near }p .
\end{equation}
Let $H=\tr B$. Near $p$ we use the coordinates~\eqref{eq:fermi} with $p=(0,0)$, and with $z$ increasing in the direction of $n$. The points $y=re^{i\phi}$ form a cone $\mathcal C_\theta$ of angle $\theta=\theta_i$. Since $\partial N$ is orthogonal to $\Sigma$ and $B$ is bounded, $\partial N$ is a graph
\begin{equation}\label{eq:graph}
z=\mathsf h(y),\qquad \mathsf h(y)=-\tfrac s2r^2+\Ow(r^{2+\alpha}).
\end{equation}

A vector on the cone $\mathcal C_\theta$ is described by a complex number in a parallel frame, and the frame is rotated by the angle $\theta$ when one goes around the cone point. So a vector field corresponds to a complex function $\zeta$ on the universal covering of $\mathcal C_\theta\setminus0$ with $\zeta(r,\phi+\theta)=e^{i\theta}\zeta(r,\phi)$, and its Fourier series in $\phi$ contains only the functions $e^{i\nu\phi}$ with
\begin{equation}\label{eq:exponents}
\nu\in1+\tfrac{2\pi}\theta\Z .
\end{equation}
The two smallest values of $|\nu|$ are $1$ and $\frac{2\pi}\theta-1$, and the second one is larger than $1$ because $\theta<\pi$. The field $\nu=1$ is $y$ itself; its complex multiples are the infinitesimal dilations and rotations of the cone, and we write $\kappa y$ for them, with $\kappa\in\C$. For functions on the cone we have $\nu\in\frac{2\pi}\theta\Z$, and the smallest non-zero value of $|\nu|$ is $\frac{2\pi}\theta>2$. The endomorphisms of $T\HH^3_\theta$ at a point of the singular line that are invariant under the rotation by $\theta$ are those of the form
\begin{equation}\label{eq:invariant}
(y,z)\mapsto(\kappa y,\lambda z),\qquad\kappa\in\C,\ \lambda\in\R,
\end{equation}
since $0<\theta<\pi$.

\subsection{The boundary value problem}\label{sec:bvp}
Let $N$ be regular. Let $F$ be a smooth vector field on $N$ that vanishes near $\Sigma$, let $\mathsf X$ be a tangential vector field on $\partial N\setminus\Sigma$ that is smooth and satisfies
\begin{equation}\label{eq:Xform}
\mathsf X=\kappa y+\Ow(r^{1+\alpha})
\end{equation}
near every point of $\Sigma\cap\partial N$, with $\kappa\in\C$ depending on the point, and let $\varrho$ be a smooth function on $\partial N\setminus\Sigma$ of the form $\varrho=\varrho_0+\Ow(r^\alpha)$ near these points, with a constant $\varrho_0$. The component of a vector field $V$ along $\partial N$ that is tangential to $\partial N$ is denoted by $V^\top$, and $V^\perp=\langle V,n\rangle$. By $H^1(N;TN)$ we mean the space of vector fields on $N\setminus\Sigma$ for which $V$ and $\nabla V$ are in $L^2$.

\begin{proposition}\label{prop:gradient}
There is exactly one $V\in H^1(N;TN)$ with $V^\top=\mathsf X$ on $\partial N$ and
\begin{equation}\label{eq:weak}
\int_N\bigl(\langle\nabla V,\nabla W\rangle+2\langle V,W\rangle\bigr)dv+\int_{\partial N}HV^\perp W^\perp\,da=\int_N\langle F,W\rangle\,dv+\int_{\partial N}\varrho W^\perp\,da
\end{equation}
for all $W\in H^1(N;TN)$ with $W^\top=0$ on $\partial N$. The field $V$ is smooth on $N\setminus\Sigma$ up to the boundary, and $V$ and $\nabla V$ are bounded on $N\setminus\Sigma$.
\end{proposition}

The bound for $\nabla V$ depends on $N$ and on the data. We shall use the proposition for one domain at a time and only in order to prove identities, and no uniformity is needed.

The proof takes up the rest of this subsection and the next two. By~\eqref{eq:Xform} the field $\mathsf X$ has an extension to $N$ that is bounded together with its first derivatives. The left side of~\eqref{eq:weak} is a scalar product on the space of $W\in H^1(N;TN)$ with $W^\top=0$, because $H\ge0$, and it defines the topology of this space, since the trace on $\partial N$ is continuous. So existence and uniqueness follow from the theorem of Lax and Milgram. In $N\setminus\Sigma$ the field $V$ solves the elliptic system $-\Delta V+2V=F$, where $\Delta=-\nabla^*\nabla$, with the Dirichlet condition $V^\top=\mathsf X$ and the condition
\begin{equation}\label{eq:natural}
\langle\nabla_nV,n\rangle+HV^\perp=\varrho
\end{equation}
on $\partial N\setminus\Sigma$, and it is smooth there up to the boundary. It remains to bound $V$ and $\nabla V$ near $\Sigma$. We consider a neighbourhood of a point $p\in\Sigma\cap\partial N$. The interior points of $\Sigma\cap N$ that are far from $\partial N$ are treated in the same way, and this case is simpler.

We flatten the boundary. Let $K=\{(y,z)\in\mathcal C_\theta\times\R:z\le0\}$ with the flat cone metric, let $\mathcal A=\{y=0\}$ be its axis and let $K_R=\{|(y,z)|<R\}\cap K$. We put $\Phi(y,z)=(y,z+\mathsf h(y))$. This maps $K_{R_0}$ onto a neighbourhood of $p$ in $N$. By~\eqref{eq:fermi} and~\eqref{eq:graph} the pull-back $\tilde g=\Phi^*g$ is Lipschitz and satisfies $|\tilde g-g_{\mathrm{flat}}|\le Cr$. For $q\in K_{R_0}\setminus\mathcal A$ let $E_3$ be the unit normal vector of the image of the horizontal plane through $q$, and let $A_q\colon T_qK\to T_{\Phi(q)}N$ be the isometry that maps $\partial_z$ to $E_3$ and the horizontal vectors to the plane orthogonal to $E_3$ by the orthogonal part of the polar decomposition of $d\Phi$. The construction is invariant under rotations and defines an isometry of bundles, which maps $\partial_z$ to $n$ on $\{z=0\}$. The connection on $TK$ that corresponds to $\nabla$ is $\mathsf D+\Upsilon$, where $\mathsf D$ is the flat connection. The form $\Upsilon$ is a smooth function of $r$, $z$, $\mathsf D\mathsf h$ and $\mathsf D^2\mathsf h$ that is compatible with rotations, and $\mathsf D^2\mathsf h=-s\id+\Ow(r^\alpha)$.

We say that a bounded tensor $T$ on $K_{R_0}\setminus\mathcal A$ belongs to $\mathcal H^\alpha$ if there is a constant $C$ with the following two properties. For every $a\in\mathcal A\cap K_{R_0}$ there is a parallel tensor $T_a$ that is invariant under the rotation by $\theta$ with $|T(q)-T_a|\le C|q-a|^\alpha$ for all $q$, and $|T(q)-T(q')|\le C|q-q'|^\alpha$ if $|q-q'|\le\frac12r(q)$. A tensor of the form $T_0+\Ow(r^\alpha)$ with an invariant parallel tensor $T_0$ belongs to $\mathcal H^\alpha$, because $r^{\alpha-1}|q-q'|\le C|q-q'|^\alpha$ for $|q-q'|\le\frac12r$. So $\Upsilon\in\mathcal H^\alpha$.

Let $\tilde V=A^{-1}V$, and let $\tilde{\mathsf X}(y,z)=\tilde{\mathsf X}(y)$ be the extension of the transported field $\mathsf X$ that does not depend on $z$. By~\eqref{eq:Xform} we have $\mathsf D\tilde{\mathsf X}\in\mathcal H^\alpha$. The field $Y=\tilde V-\tilde{\mathsf X}$ satisfies $Y^\top=0$ on $\{z=0\}$. We write $Y=Y^\top+Y_3\partial_z$ also in the interior. Since $F=0$ near $\Sigma$, equation~\eqref{eq:weak} becomes, after $R_0$ has been decreased,
\begin{equation}\label{eq:system}
\begin{aligned}
\int_K\bigl(\langle\mathsf a\mathsf DY,\mathsf DW\rangle&+\langle\mathsf bY,\mathsf DW\rangle+\langle\mathsf b'\mathsf DY,W\rangle+\langle\mathsf cY,W\rangle\bigr)+\int_{\{z=0\}}\mathsf kY_3W_3\\
&=\int_K\bigl(\langle G,\mathsf DW\rangle+\langle G',W\rangle\bigr)+\int_{\{z=0\}}\varrho'W_3
\end{aligned}
\end{equation}
for all $W\in H^1$ with compact support in $K_{R_0}$, where this set contains the points with $z=0$, and with $W^\top=0$ on $\{z=0\}$. Here $\mathsf a=\tilde g^{-1}\sqrt{\det\tilde g}$ acts on the cotangent factor and satisfies $|\mathsf a-\id|\le Cr$, the tensors $\mathsf b,G,\mathsf k,\varrho'$ belong to $\mathcal H^\alpha$, and $\mathsf b',\mathsf c,G'$ are bounded.

\subsection{Homogeneous solutions}\label{sec:model}
\begin{lemma}\label{lem:model}
Let $\gamma=\min(1,\frac{2\pi}\theta-2)>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $Z\in H^1(K_R)$ satisfy $\Delta Z=0$ in $K_R\setminus\mathcal A$, $Z^\top=0$ and $\partial_zZ_3=0$ on $\{z=0\}$. Then $\int_{K_\rho}|\mathsf DZ|^2\le(\rho/R)^{3+2\gamma}\int_{K_R}|\mathsf DZ|^2$ for $\rho\le R$.
\item Let $a\in\mathcal A$, let $B_R(a)$ be a ball that does not meet $\{z=0\}$, and let $Z\in H^1(B_R(a))$ satisfy $\Delta Z=0$ outside $\mathcal A$. Let $\mathcal I$ be the space of the parallel endomorphisms~\eqref{eq:invariant}. Then
\[
\min_{l\in\mathcal I}\int_{B_\rho(a)}|\mathsf DZ-l|^2\le(\rho/R)^{3+2\gamma}\min_{l\in\mathcal I}\int_{B_R(a)}|\mathsf DZ-l|^2 .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
In case~(a) we extend $Z$ to the ball of radius $R$ in $\mathcal C_\theta\times\R$ by reflection, such that $Z^\top$ is an odd and $Z_3$ an even function of $z$. By the boundary conditions the extension is a weak solution of the equation and thus harmonic. So in both cases we consider a harmonic field $Z$ in $H^1$ on a ball around a point of the axis, and we use polar coordinates with the radius $t$ and the angle $\vartheta\in[0,\pi]$ from the axis. The Laplace operator on the unit sphere of $\mathcal C_\theta\times\R$, defined by the quadratic form on $H^1$, has a discrete spectrum. For the Fourier component $e^{i\nu\phi}$ the eigenfunctions are the functions $e^{i\nu\phi}(\sin\vartheta)^{|\nu|}P_j(\cos\vartheta)$ with Gegenbauer polynomials $P_j$ of degree $j=0,1,2,\dots$. The solutions with the exponent $-|\nu|$ at the axis are not in $H^1$, and the same holds for the logarithmic solutions in the case $\nu=0$. The eigenvalue is $\mu(\mu+1)$ with $\mu=|\nu|+j$. Consequently
\[
Z=\sum_\mu Z_\mu,\qquad Z_\mu=t^\mu\Theta_\mu(\phi,\vartheta),
\]
since the solutions with the factor $t^{-\mu-1}$ are not in $H^1$ near the centre. By Green's formula the gradients of different components are orthogonal in $L^2(B_\rho)$, and $\int_{B_\rho}|\mathsf DZ_\mu|^2=\mu\rho^{2\mu+1}\int|\Theta_\mu|^2$.

For the component $Z_3$ the possible degrees are $\mu=|\nu|+j$ with $\nu\in\frac{2\pi}\theta\Z$. They are $0$, $1$ for the function $z$, and otherwise at least $2$. For $Z^\top$ we have~\eqref{eq:exponents}. The degree $1$ belongs to the fields $\kappa y$, and all other degrees are at least $\min(2,\frac{2\pi}\theta-1)=1+\gamma$. In case~(b) the gradients of the solutions of degree $1$ form the space $\mathcal I$, and the minimum over $\mathcal I$ is attained if this part is subtracted. The remaining part has only the degree $0$, which does not contribute to the gradient, and degrees $\mu\ge1+\gamma$, which proves~(b). In case~(a) only odd values of $j$ occur for $Z^\top$ and only even values for $Z_3$. So the degree $1$ does not occur, and~(a) follows.
\end{proof}

\subsection{The bound for the gradient}\label{sec:iteration}
We prove that the solution $Y$ of~\eqref{eq:system} is bounded together with $\mathsf DY$ near $p$. This is an application of the method of Campanato; see~\cite[Ch.~III]{Gia83}. We consider sets $\mathcal B=B_R(q)\cap K$ with $R\le R_1$ of three kinds: $q\in K\setminus\mathcal A$ and $R\le\mathsf c_\theta r(q)$ with $\mathsf c_\theta=\frac12\sin\frac\theta2$, so that $B_R(q)$ is isometric to a Euclidean ball, or $q\in\mathcal A$ and $B_R(q)\cap\{z=0\}=\emptyset$, or $q=p$. Let $Z$ be the harmonic field on $\mathcal B$ with $Z=Y$ on the part of $\partial \mathcal B$ in the interior of $K$, with $Z^\top=0$ on $\{z=0\}$ and with $\partial_zZ_3=\varrho_{\mathcal B}$ there, where $\varrho_{\mathcal B}$ is a constant that is chosen below. Then $W=Y-Z$, extended by zero, can be used in~\eqref{eq:system}. We have $\int_{\mathcal B}|W|^2\le CR^2\int_{\mathcal B}|\mathsf DW|^2$ and $\int_{\mathcal B\cap\{z=0\}}|W|^2\le CR\int_{\mathcal B}|\mathsf DW|^2$.

\emph{Boundedness of $Y$.} Let $\varrho_{\mathcal B}=0$. From~\eqref{eq:system} and $\int_{\mathcal B}\langle\mathsf DZ,\mathsf DW\rangle=0$ we obtain
\begin{equation}\label{eq:compare}
\int_{\mathcal B}|\mathsf DW|^2\le C\Bigl(\epsilon_{\mathcal B}\int_{\mathcal B}|\mathsf DY|^2+\int_{\mathcal B}|Y|^2+\int_{\mathcal B\cap\{z=0\}}R|Y|^2+R^3\Bigr).
\end{equation}
Here $\epsilon_{\mathcal B}$ is the square of the maximum of $r+R$ on $\mathcal B$, because $|\id-\mathsf a|\le Cr$. For the second and the third kind $\epsilon_{\mathcal B}\le CR^2$. For the first kind we only have $\epsilon_{\mathcal B}\le CR_1^2$, if $q\in K_{R_1}$. Homogeneous solutions have gradients of degree at least zero, and hence $\int_{B_\rho}|\mathsf DZ|^2\le C(\rho/R)^3\int_{\mathcal B}|\mathsf DZ|^2$ for balls with the same centre, for all three kinds of sets. By the Sobolev inequality $\int_{\mathcal B}|Y|^2\le CR^2$, and the trace of $Y$ is in $L^4$, so that the third term on the right side of~\eqref{eq:compare} is at most $CR^2$. Therefore
\[
\int_{B_\rho}|\mathsf DY|^2\le C\bigl((\rho/R)^3+\epsilon_{\mathcal B}\bigr)\int_{\mathcal B}|\mathsf DY|^2+CR^2,\qquad\rho\le R .
\]
The iteration lemma~\cite[Ch.~III]{Gia83} allows a constant term $\epsilon_{\mathcal B}$ in the bracket if it is smaller than a number that depends only on $C$ and on the exponents, and if the exponent of the last term is smaller than $3$. So we fix $R_1$ small enough, and the lemma gives $\int_{B_\rho}|\mathsf DY|^2\le C_\eps\rho^{2-\eps}$ for every $\eps>0$, first for centres $p$, then for centres $a\in\mathcal A$, where one starts with the radius $R=\frac14|a-p|$, and then for the other centres $q$, where one starts with the radius $\mathsf c_\theta r(q)$. By the theorem of Morrey $Y$ is bounded. Then the second and the third term in~\eqref{eq:compare} are at most $CR^3$, and the same argument, with $CR^{3-\eps}$ as the last term, gives
\begin{equation}\label{eq:morrey}
\int_{B_\rho(q)\cap K}|\mathsf DY|^2\le C_\eps\rho^{3-\eps}
\end{equation}
for every $\eps>0$, where $R_1$ and the constant depend on $\eps$. In the following we use this for one sufficiently small $\eps$. So $Y$ is H\"older continuous with the exponent $1-\frac\eps2$. On the axis $Y^\top=0$, since there is no invariant horizontal vector. It follows that $\mathsf bY$ and $\mathsf kY_3$ belong to $\mathcal H^{\alpha'}$ with some $\alpha'\in(0,\alpha]$.

\emph{Excess at the points of the axis.} Let $q\in\mathcal A$. Let $T_q\in\mathcal I$ be the value of $G-\mathsf bY$ at $q$ in the sense of the definition of $\mathcal H^{\alpha'}$, and let $\lambda_q$ be the number $\lambda$ in~\eqref{eq:invariant} for $T_q$. As $T_q$ is parallel and $W=0$ on the spherical part of $\partial \mathcal B$, we have
\[
\int_{\mathcal B}\langle T_q,\mathsf DW\rangle=\lambda_q\int_{\mathcal B\cap\{z=0\}}W_3 .
\]
There is no contribution of the axis, since $W\in H^1$. If $q=p$, we choose $\varrho_{\mathcal B}=\tau$, where $\tau$ is the sum of $\lambda_p$ and of the value of $\varrho'-\mathsf kY_3$ at $p$. If $q\neq p$, then $\mathcal B$ does not meet $\{z=0\}$, and the integral is zero. Inserting $W$ in~\eqref{eq:system} we get
\[
\int_{\mathcal B}|\mathsf DW|^2\le C\Bigl(R^2\int_{\mathcal B}|\mathsf DY|^2+R^{2\alpha'}R^3+R^2R^3\Bigr)\le C'R^{3+2\delta}
\]
with some $\delta\in(0,\gamma)$. Here the terms $\langle(\id-\mathsf a)\mathsf DY,\mathsf DW\rangle$ and $\langle\mathsf b'\mathsf DY,W\rangle$ are estimated with~\eqref{eq:morrey}, the differences of $G-\mathsf bY$ and of $\varrho'-\mathsf kY_3$ to their values at $q$ are at most $CR^{\alpha'}$, and for the integral over $\{z=0\}$ we use $R^{\alpha'}\cdot R\cdot R^{1/2}$ as a bound for the factor of $(\int_{\mathcal B}|\mathsf DW|^2)^{1/2}$.

For $q=p$ the field $Z-\tau z\partial_z$ satisfies the assumptions of Lemma~\ref{lem:model}(a), and for $q\ne p$ we use Lemma~\ref{lem:model}(b). Let $\psi_p(\rho)=\int_{K_\rho}|\mathsf DY-\tau\partial_z\otimes dz|^2$ and $\psi_q(\rho)=\min_{l\in\mathcal I}\int_{B_\rho(q)}|\mathsf DY-l|^2$. Then
\[
\psi_q(\rho)\le C\bigl((\rho/R)^{3+2\gamma}\psi_q(R)+R^{3+2\delta}\bigr),\qquad\rho\le R ,
\]
in both cases, and the iteration lemma gives
\begin{equation}\label{eq:excess}
\psi_q(\rho)\le C\bigl((\rho/R)^{3+2\delta}\psi_q(R)+\rho^{3+2\delta}\bigr).
\end{equation}

For $q=p$ and a fixed $R=R_1$ it follows that the mean value of $|\mathsf DY|^2$ over $K_\rho$ is bounded for $\rho\le R_1$. Let $q\in\mathcal A$, $q\neq p$, and $R=\frac14|q-p|$. Since $B_R(q)\subset K_{8R}$, the mean value of $|\mathsf DY|^2$ over $B_R(q)$ is bounded by a constant that does not depend on $q$, and $\psi_q(R)\le CR^3$. By~\eqref{eq:excess} the endomorphisms $l_\rho\in\mathcal I$ that attain the minimum for the radii $\rho=2^{-j}R$ satisfy $|l_\rho-l_{\rho/2}|^2\le C\rho^{-3}\psi_q(\rho)\le C\bigl((\rho/R)^{2\delta}+\rho^{2\delta}\bigr)$. The sum of these differences is bounded, and so the mean value of $|\mathsf DY|^2$ over $B_\rho(q)$ is bounded for all $\rho\le R$, uniformly in $q$.

\emph{Points outside the axis.} Let $q\in K_{R_1/10}\setminus\mathcal A$, $d=r(q)$, and let $a$ be the point of $\mathcal A$ with the same coordinate $z$. If $8d<|a-p|$, then the mean value of $|\mathsf DY|^2$ over $B_{2d}(a)$ is bounded by the previous step. Otherwise $B_{2d}(a)\cap K\subset K_{10d}$, and it is bounded by the step for $q=p$. We choose a ball as follows. If $B_{\mathsf c_\theta d/2}(q)$ does not meet $\{z=0\}$, let $B'$ be this ball. Otherwise let $q'$ be the point of $\{z=0\}$ with the same coordinate $y$ as $q$, and let $B'=B_{\mathsf c_\theta d}(q')\cap K$; this set contains $B_{\mathsf c_\theta d/2}(q)\cap K$. In both cases $B'$ is isometric to a Euclidean ball or half-ball, it is contained in $B_{2d}(a)$, and the mean value of $|\mathsf DY|^2$ over $B'$ is bounded by a constant that does not depend on $q$. In the first case let $\bar Y$ be the parallel field on $B'$ that is equal to the mean value of $Y$. In the second case let $\bar Y=\bar Y_3\partial_z$, where $\bar Y_3$ is the mean value of $Y_3$. By the inequality of Poincar\'e, in the second case also for $Y^\top$, which vanishes on $\{z=0\}$, the mean value of $|Y-\bar Y|^2$ over $B'$ is at most $Cd^2$. We rescale $B'$ by the factor $1/d$ and consider the field $(Y-\bar Y)/d$. We regard $G-\mathsf bY$, $G'-\mathsf b'\mathsf DY-\mathsf cY$ and $\varrho'-\mathsf kY_3$ as given. Then $Y-\bar Y$ satisfies the same system as $Y$, since the terms with $\mathsf b$, $\mathsf c$ and $\mathsf k$ are on the right side. The principal part is $\dvg(\mathsf a\mathsf D\,\cdot)$ in every component, and the boundary condition on $\{z=0\}$ is the homogeneous Dirichlet condition for the horizontal components and a conormal condition for the vertical one. On the rescaled set $\mathsf a$, $G-\mathsf bY$ and $\varrho'-\mathsf kY_3$ satisfy H\"older conditions with uniform constants. By~\eqref{eq:morrey} the term $\mathsf b'\mathsf DY$ satisfies the integral condition that is needed for a lower order term in the method of Campanato. By the interior and boundary estimates for the first derivatives of weak solutions in~\cite[Ch.~8]{GT01} for the Dirichlet condition and by the method of~\cite[Ch.~III]{Gia83} also for the conormal condition, we obtain a bound for $|\mathsf DY(q)|$ that does not depend on $q$. This completes the proof of Proposition~\ref{prop:gradient}.\qed

\begin{remark}\label{rem:threshold}
If $\theta\in(\pi,2\pi)$, there are solutions with the exponent $\frac{2\pi}\theta-1<1$, and in general $\nabla V$ is not bounded near the singular line. For $\theta=\pi$ the exponent is $1$, and the space $\mathcal I$ would have to be enlarged. We do not consider these angles.
\end{remark}

\subsection{Traceless and divergence-free variations on cone surfaces}\label{sec:gauge}
Every smooth path in $\T$ is represented by a smooth path of metrics that are all equal near $x$. Indeed, by Lemma~\ref{lem:cone}(a) the discs of radius $\rho_0$ around the cone points are isometric for all elements of $\T$, and the diffeomorphisms that realize the change of the metric can be chosen as isometries on slightly smaller discs. For the same reason every point of $\T$ has a neighbourhood for whose elements $\tau$ there is a smooth family $\hat h_\tau$ of hyperbolic cone metrics on $S$ such that $\hat h_\tau$ represents $\tau$ and does not depend on $\tau$ on discs of a fixed radius around $x$. We write $\hat h_\tau$ for every family of this kind. It is only used for $\tau$ in a small set, and for estimates on a compact subset of $\T$ finitely many families are sufficient.

\begin{lemma}\label{lem:gauge}
Let $\hat h_t$, $t\in[0,t_0]$, be a smooth path of hyperbolic cone metrics on $S$ with the angles $\theta_i$ that does not depend on $t$ near $x$. There is a unique smooth path of homeomorphisms $\psi_t$ of $S$ with $\psi_0=\id$ and $\psi_t(x_i)=x_i$, smooth outside $x$, whose velocity fields are in $H^1$, such that the metrics $h_t=\psi_t^*\hat h_t$ satisfy
\begin{equation}\label{eq:gauge}
\partial_th_t=h_t(\sigma_t\cdot,\cdot)
\end{equation}
with endomorphisms $\sigma_t$ that are self-adjoint, traceless and divergence-free for $h_t$. We have $\sigma_t=\Ow(r^\alpha)$, the endomorphisms $\sigma_t$ and $\dot\sigma_t=\partial_t\sigma_t$ are bounded on $S\setminus x$, and the velocity field of $\psi_t$ is of the form $\kappa_ty+\Ow(r^{1+\alpha})$ near $x$. If the path $\hat h_t$ depends smoothly on parameters, then $\sigma_t$ and $\dot\sigma_t$ are bounded uniformly for parameters in compact sets, and they depend continuously on the parameters, uniformly on compact subsets of $S\setminus x$.
\end{lemma}
\begin{proof}
Let $h$ be a hyperbolic cone metric, and for a vector field $\xi$ let $\mathcal D\xi$ be the traceless part of $\mathcal L_\xi h$. If $\xi$ is smooth with compact support in $S\setminus x$, then an integration by parts, in which the curvature $-1$ enters, gives
\begin{equation}\label{eq:bochner}
\frac12\int_S|\mathcal D\xi|^2\,da=\int_S\bigl(|\nabla\xi|^2+|\xi|^2\bigr)da .
\end{equation}
Indeed $|\mathcal D\xi|^2=2|\nabla\xi|^2+2\tr(\nabla\xi\nabla\xi)-2(\dvg\xi)^2$, and $\int\tr(\nabla\xi\nabla\xi)=\int(\dvg\xi)^2+\int|\xi|^2$. The fields with compact support in $S\setminus x$ are dense in $H^1$, since bounded fields are dense and $x$ has capacity zero. Hence~\eqref{eq:bochner} holds for all $\xi\in H^1$.

For fixed $t$ let $\xi_t\in H^1$ be the field for which the traceless part $\hat\sigma_t$ of $\partial_t\hat h_t+\mathcal L_{\xi_t}\hat h_t$ is orthogonal in $L^2$ to all $\mathcal D\xi$ with $\xi\in H^1$. By~\eqref{eq:bochner} it exists and is unique. The tensor $\hat\sigma_t$ is divergence-free outside $x$. In a conformal coordinate $\zeta$ around $x_i$ with $|\zeta|=\tanh(r/2)^{2\pi/\theta_i}$ it is the real part of $q\,d\zeta^2$ with a holomorphic function $q$ on the punctured disc. The area density of $\hat h_t$ is comparable to $|\zeta|^{\theta_i/\pi-2}$, and since $\hat\sigma_t$ is in $L^2$, the function $|q|^2|\zeta|^{2-\theta_i/\pi}$ is integrable. So $q$ has at most a simple pole. With $r$ comparable to $|\zeta|^{\theta_i/2\pi}$ we get
\[
|\hat\sigma_t|\le C|\zeta|^{1-\theta_i/\pi}\le C'r^{2\pi/\theta_i-2},
\]
and $\hat\sigma_t=\Ow(r^\alpha)$.

We determine $\xi_t$ near $x_i$, where $\partial_t\hat h_t=0$. Let $\xi_t=\chi\partial_\zeta$. The equation $\mathcal D\xi_t=\hat\sigma_t$ says that $\partial_{\bar\zeta}\chi$ is the quotient of $\bar q$ and the area density, up to a constant factor. This density is $|\zeta|^{\theta_i/\pi-2}$ times a smooth positive function of $|\zeta|^{\theta_i/\pi}$. From the identity
\[
\partial_{\bar\zeta}\Bigl(\frac{|\zeta|^{2a}\bar\zeta^{l+1}}{a+l+1}\Bigr)=|\zeta|^{2a}\bar\zeta^{l},\qquad a>0,\ l\ge-1,
\]
applied to the terms of the expansions of $\bar q$ and of the density, we obtain a solution of this equation of the size $|\zeta|^{2-\theta_i/\pi}$. The difference of $\chi$ and of this solution is holomorphic in the punctured disc. The length of $\partial_\zeta$ is comparable to $r^{1-2\pi/\theta_i}$, and as $\xi_t\in H^1$, the difference is holomorphic in the disc and vanishes at $0$. The field $\zeta\partial_\zeta$ is a multiple of $y+\Ow(r^3)$, a field of the size $|\zeta|^{2-\theta_i/\pi}|\partial_\zeta|$ is $\Ow(r^{2\pi/\theta_i-1})$, and $\zeta^2\partial_\zeta=\Ow(r^{1+2\pi/\theta_i})$. This proves that $\xi_t=\kappa_ty+\Ow(r^{1+\alpha})$.

The trace $f$ of $\partial_t\hat h_t+\mathcal L_{\xi_t}\hat h_t$ is bounded. This tensor is a variation through hyperbolic metrics and its traceless part is divergence-free, and so $\Delta f=2f$ on $S\setminus x$. Let $\chi_\eps$ be the function of $r$ that is $0$ for $r\le\eps^2$, $1$ for $r\ge\eps$, and equal to $\log(r/\eps^2)/\log(1/\eps)$ in between. Then
\[
\int\chi_\eps^2\bigl(|\nabla f|^2+2f^2\bigr)=-2\int\chi_\eps f\langle\nabla\chi_\eps,\nabla f\rangle\le\frac12\int\chi_\eps^2|\nabla f|^2+2\int f^2|\nabla\chi_\eps|^2 .
\]
The last integral is at most $C/|\log\eps|$. For $\eps\to0$ we get $f=0$.

The operators $\xi\mapsto\mathcal D^*\mathcal D\xi$ and the right sides depend smoothly on $t$ and on parameters and do not change near $x$, and by~\eqref{eq:bochner} their inverses are uniformly bounded. So $\xi_t$ depends smoothly on $t$ and on the parameters as an element of $H^1$ and, by elliptic regularity, also in $C^\infty$ on compact subsets of $S\setminus x$. The coefficients of $q$ and of the holomorphic part of $\chi$ are determined by the values on a circle around $x_i$, and therefore the bounds near $x_i$ are uniform and hold for the derivatives with respect to $t$ as well. The field $\xi_t$ is Lipschitz and vanishes at $x$, and it generates the homeomorphisms $\psi_t$. Then~\eqref{eq:gauge} holds with $\sigma_t=\psi_t^*\hat\sigma_t$. Conversely a path with the stated properties has the velocity fields $\xi_t$, which gives uniqueness. Finally
\[
\dot\sigma_t=\psi_t^*\bigl(\partial_t\hat\sigma_t+\mathcal L_{\xi_t}\hat\sigma_t\bigr),\qquad|\mathcal L_{\xi_t}\hat\sigma_t|\le C\bigl(|\xi_t||\nabla\hat\sigma_t|+|\nabla\xi_t||\hat\sigma_t|\bigr)\le C'r^\alpha
\]
near $x$, and $\dot\sigma_t$ is bounded.
\end{proof}

\subsection{The identity of Dular and Schlenker}\label{sec:identity}
Let $N$ be a regular domain in $(M,g)$, let $v\in T_g\QF$, and let $Z$ be a vector field on $\partial N\setminus\Sigma$ of the form
\begin{equation}\label{eq:Zform}
Z=\mathsf un+\mathsf X,\qquad \mathsf X=\kappa y+\Ow(r^{1+\alpha}),\qquad\mathsf u=\mathsf u_0+\mathsf u_2r^2+\Ow(r^{2+\alpha})\quad\text{near }\Sigma\cap\partial N,
\end{equation}
where $\mathsf X$ is tangential and $\kappa,\mathsf u_0,\mathsf u_2$ are constants. We extend $Z$ to $N$ such that $|\nabla^jZ|\le C_jr^{1+\alpha-j}$ for $j\ge2$ near $\Sigma$ and such that $Z$ and $\nabla Z$ are bounded, and consider the deformation
\[
\dot g_0=\dot{\mathbf m}(v)+\mathcal L_Zg
\]
of $N$. Let $I$ be the induced metric on $\partial N$, and let $\dot I$ and $\dot B$ be the variations of $I$ and $B$ defined by $\dot g_0$. We suppose that
\begin{equation}\label{eq:Isigma}
\dot I=I(\sigma\cdot,\cdot)
\end{equation}
with a bounded endomorphism $\sigma$ that is self-adjoint, traceless and divergence-free on $\partial N\setminus\Sigma$. We identify symmetric tensors with endomorphisms and with $1$-forms with values in $TN$, and $d^\nabla$ is the exterior derivative of such forms. Let $P=H\id-B$, which is non-negative.

\begin{proposition}\label{prop:identity}
There is a vector field $V$ on $N\setminus\Sigma$, bounded together with $\nabla V$, with $V-Z=fn$ on $\partial N$ for a function $f$, such that $\dot g=\dot{\mathbf m}(v)+\mathcal L_Vg$ is traceless and divergence-free. The form $d^\nabla\dot g$ is in $L^2(N)$, and with $w=(\dot g(n))^\top-2\nabla f$ we have
\begin{equation}\label{eq:identity}
\int_N\bigl(|d^\nabla\dot g|^2+|\dot g|^2\bigr)dv+\int_{\partial N}\bigl(4Hf^2+\langle Pw,w\rangle\bigr)da=2\int_{\partial N}\tr(\sigma\dot B)\,da+\frac12\int_{\partial N}H|\sigma|^2\,da .
\end{equation}
\end{proposition}

We denote the left side of~\eqref{eq:identity} by $Q$. All its terms are non-negative. For domains without singular lines the proposition is due to Dular and Schlenker~\cite[Lemma~1.4 and the proof of Lemma~4.4]{DS26}, and our proof follows theirs in the second part.

\begin{proof}
\emph{The normalization.} For a symmetric tensor $\eta$ let $\mathrm{Bi}(\eta)=\dvg\eta-\frac12d\tr\eta$. In curvature $-1$ we have $\mathrm{Bi}(\mathcal L_Vg)=\Delta V-2V$. So $\mathrm{Bi}(\dot g)=0$ if and only if $-\Delta V+2V=F$ with $F=\mathrm{Bi}(\dot{\mathbf m}(v))$, and $F$ vanishes near $\Sigma$. If $V^\top=\mathsf X$ on $\partial N$, then
\[
\dvg V=\dvg_{\partial N}\mathsf X+HV^\perp+\langle\nabla_nV,n\rangle
\]
on $\partial N$. Let $\varrho=-\frac12\tr\dot{\mathbf m}(v)-\dvg_{\partial N}\mathsf X$, and let $V$ be the field of Proposition~\ref{prop:gradient} for $F$, $\mathsf X$ and $\varrho$. By~\eqref{eq:natural} the function $\tau=\tr\dot g=\tr\dot{\mathbf m}(v)+2\dvg V$ vanishes on $\partial N\setminus\Sigma$. The tensor $\dot g$ is bounded. Locally in $N\setminus\Sigma$ it is of the form $\mathcal L_{V'}g$, since it is an infinitesimal deformation through hyperbolic metrics, and $\Delta V'=2V'$. The divergence of $\Delta V'-2V'$ is $(\Delta-4)\dvg V'$, and hence $\Delta\tau=4\tau$. Let $\chi_\eps$ be the function of $r$ from the proof of Lemma~\ref{lem:gauge}. Since $N$ has compact closure and the lines are orthogonal to $\partial N$,
\begin{equation}\label{eq:cutoff}
\int_N|\nabla\chi_\eps|^2\,dv\le\frac C{|\log\eps|},\qquad\int_{\partial N}|\nabla\chi_\eps|\,da\le\frac{C\eps}{|\log\eps|} .
\end{equation}
As $\tau$ is bounded and vanishes on $\partial N\setminus\Sigma$, we have
\[
\int_N\chi_\eps^2\bigl(\tfrac12|\nabla\tau|^2+4\tau^2\bigr)dv\le2\int_N\tau^2|\nabla\chi_\eps|^2\,dv\to0\qquad(\eps\to0),
\]
and $\tau=0$. Then $\mathrm{Bi}(\dot g)=0$ gives $\dvg\dot g=0$.

\emph{The integration by parts.} We follow~\cite[Secs.~3 and~4.2]{DS26}. The computations in this step are made on $N\setminus\Sigma$ and $\partial N\setminus\Sigma$. A traceless and divergence-free deformation through hyperbolic metrics satisfies $\nabla^*\nabla\dot g=2\dot g$, and since $(d^\nabla)^*d^\nabla\dot g=\nabla^*\nabla\dot g-3\dot g$ for such tensors,
\begin{equation}\label{eq:harmonic}
(d^\nabla)^*d^\nabla\dot g=-\dot g .
\end{equation}
Let $\mathsf W=(\dot g(n))^\top$, so that $w=\mathsf W-2\nabla f$, let $\dot g_\top$ be the endomorphism of $T\partial N$ defined by the restriction of $\dot g$, and let $\Phi$ be the endomorphism defined by the tangential part of $(d^\nabla\dot g)(n,\cdot)$. As $V-Z=fn$ on $\partial N$ and $\tr\dot g=0$, equation~\eqref{eq:Isigma} gives
\[
\dot g_\top=\sigma+2fB,\qquad\langle\dot g(n),n\rangle=-2fH .
\]
For a tangential vector $\xi$ we have $\langle(\nabla_\xi\dot g)(n),n\rangle=\langle\nabla\langle\dot g(n),n\rangle-2B\mathsf W,\xi\rangle$, and the tangential part of $\dvg\dot g=0$ on $\partial N$ is $((\nabla_n\dot g)(n))^\top+\dvg\dot g_\top+H\mathsf W+B\mathsf W=0$. Hence
\[
\langle(d^\nabla\dot g)(n,\xi),n\rangle=\bigl\langle((\nabla_n\dot g)(n))^\top-\nabla\langle\dot g(n),n\rangle+2B\mathsf W,\xi\bigr\rangle=-\bigl\langle\dvg\dot g_\top+\nabla\langle\dot g(n),n\rangle+P\mathsf W,\xi\bigr\rangle .
\]
By $\dvg\sigma=0$ and the Codazzi equation $\dvg B=\nabla H$ we have $\dvg\dot g_\top+\nabla\langle\dot g(n),n\rangle=2B\nabla f-2H\nabla f=-2P\nabla f$, and therefore
\begin{equation}\label{eq:normalpart}
\langle(d^\nabla\dot g)(n,\xi),n\rangle=-\langle Pw,\xi\rangle .
\end{equation}
Let $(e_1,e_2)$ be a local orthonormal frame of $T\partial N$. The component of~\eqref{eq:harmonic} in the direction $(n,n)$ is
\[
-\sum_i\langle(\nabla_{e_i}d^\nabla\dot g)(e_i,n),n\rangle=2fH .
\]
We differentiate the function $\langle(d^\nabla\dot g)(e_i,n),n\rangle=\langle Pw,e_i\rangle$ and use $\nabla_{e_i}n=Be_i$. The terms $\langle(d^\nabla\dot g)(e_i,Be_i),n\rangle$ add up to zero, because $B$ is symmetric and $d^\nabla\dot g$ is alternating, and we get
\begin{equation}\label{eq:traceB}
\tr(\Phi B)+\dvg(Pw)+2Hf=0 .
\end{equation}

Let $\eta$ be a symmetric tensor on $N$ and $\psi$ a function on $\partial N$, both vanishing near $\Sigma$, and let $\eta_\top$ be the restriction of $\eta$ to $T\partial N$. By~\eqref{eq:harmonic} and~\eqref{eq:normalpart}
\[
\int_N\bigl(\langle d^\nabla\dot g,d^\nabla\eta\rangle+\langle\dot g,\eta\rangle\bigr)dv=\int_{\partial N}\sum_i\langle(d^\nabla\dot g)(n,e_i),\eta(e_i)\rangle\,da=\int_{\partial N}\bigl(\tr(\Phi\eta_\top)-\langle Pw,(\eta(n))^\top\rangle\bigr)da .
\]
We write $\tr(\Phi\eta_\top)=\tr(\Phi(\eta_\top-2\psi B))+2\psi\tr(\Phi B)$, insert~\eqref{eq:traceB} and integrate by parts on $\partial N$. This gives
\begin{equation}\label{eq:parts}
\int_N\bigl(\langle d^\nabla\dot g,d^\nabla\eta\rangle+\langle\dot g,\eta\rangle\bigr)dv+\int_{\partial N}\bigl(4Hf\psi+\langle Pw,(\eta(n))^\top-2\nabla\psi\rangle\bigr)da=\int_{\partial N}\tr\bigl(\Phi(\eta_\top-2\psi B)\bigr)da .
\end{equation}

We take $\eta=\chi_\eps^2\dot g$ and $\psi=\chi_\eps^2f$. Then $\eta_\top-2\psi B=\chi_\eps^2\sigma$. Since $(\eta(n))^\top-2\nabla\psi=\chi_\eps^2w-4\chi_\eps f\nabla\chi_\eps$, we get
\begin{equation}\label{eq:cutidentity}
\begin{aligned}
\int_N\chi_\eps^2\bigl(|d^\nabla\dot g|^2+|\dot g|^2\bigr)+2\chi_\eps&\langle d^\nabla\dot g,d\chi_\eps\wedge\dot g\rangle\,dv\\
+\int_{\partial N}\chi_\eps^2\bigl(4Hf^2+\langle Pw,w\rangle\bigr)&-4\chi_\eps f\langle Pw,\nabla\chi_\eps\rangle\,da=\int_{\partial N}\chi_\eps^2\tr(\sigma\Phi)\,da.
\end{aligned}
\end{equation}
Next we compute $\tr(\sigma\Phi)$. Let $B'$ be the variation of $B$ that is defined by $\dot g$. From the variations of the normal vector and of the Levi-Civita connection one obtains
\begin{align*}
2B'&=(\nabla_n\dot g)_\top-\nabla\mathsf W-(\nabla\mathsf W)^*-\langle\dot g(n),n\rangle B+B\dot g_\top-\dot g_\top B,\\
\Phi&=(\nabla_n\dot g)_\top-\nabla\mathsf W-\langle\dot g(n),n\rangle B+\dot g_\top B,
\end{align*}
where $\nabla\mathsf W$ is formed on $\partial N$ and $(\nabla\mathsf W)^*$ is its adjoint. So $\Phi=2B'+(\nabla\mathsf W)^*-B\dot g_\top+2\dot g_\top B$. The variation $\dot B$ defined by $\dot g_0$ is $\dot B=B'+\Hess f-f(\id-B^2)$, since $\dot g=\dot g_0+\mathcal L_{V-Z}g$ and $V-Z=fn$ on $\partial N$. We insert $\dot g_\top=\sigma+2fB$. As $\tr\sigma=0$, the terms with $f\tr(\sigma B^2)$ cancel, and with $\sigma^2=\frac12|\sigma|^2\id$ we have $\tr(\sigma^2B)=\frac12H|\sigma|^2$. Since $\sigma$ is symmetric and divergence-free, $\tr(\sigma\Hess f)=\dvg(\sigma\nabla f)$ and $\tr(\sigma(\nabla\mathsf W)^*)=\dvg(\sigma\mathsf W)$. The result is
\begin{equation}\label{eq:Phi}
\tr(\sigma\Phi)=2\tr(\sigma\dot B)-2\dvg(\sigma\nabla f)+\dvg(\sigma\mathsf W)+\tfrac12H|\sigma|^2
\end{equation}
on $\partial N\setminus\Sigma$. The functions and tensors $f=(V-Z)^\perp$, $\nabla f$, $w$, $P$, $\sigma$ and $\dot g$ are bounded. Near $\Sigma$ we have $\dot B=-\Hess\mathsf u+\mathsf u(\id-B^2)+\mathcal L_{\mathsf X}B$, which is bounded by~\eqref{eq:regular} and~\eqref{eq:Zform}. By~\eqref{eq:cutoff} the term with $\langle Pw,\nabla\chi_\eps\rangle$ in~\eqref{eq:cutidentity} tends to zero, and after an integration by parts on $\partial N$ the two divergences in~\eqref{eq:Phi} contribute terms that are bounded by $C\int_{\partial N}|\nabla\chi_\eps|\,da$ and tend to zero as well. So the right side of~\eqref{eq:cutidentity} converges to the right side of~\eqref{eq:identity}. Moreover
\[
\Bigl|\int_N2\chi_\eps\langle d^\nabla\dot g,d\chi_\eps\wedge\dot g\rangle\Bigr|\le\Bigl(\int_N\chi_\eps^2|d^\nabla\dot g|^2\Bigr)^{1/2}\frac C{|\log\eps|^{1/2}} .
\]
It follows that $\int_N\chi_\eps^2|d^\nabla\dot g|^2$ is bounded for $\eps\to0$. Hence $d^\nabla\dot g\in L^2$, the mixed term tends to zero, and we obtain~\eqref{eq:identity}.
\end{proof}

\begin{corollary}\label{cor:rigid}
If $\sigma=0$ in Proposition~\ref{prop:identity}, then $v=0$.
\end{corollary}
\begin{proof}
All terms of $Q$ vanish, and $\dot g=0$. So $\dot{\mathbf m}(v)=-\mathcal L_Vg$ on $N\setminus\Sigma$. Since $\pi_1(N\setminus\Sigma)=\pi_1(M_r)$, the variation of the holonomy of $\pi_1(M_r)$ in the direction $v$ is trivial, and $v=0$ by Section~\ref{sec:deformations}.
\end{proof}

\subsection{The dual volume}\label{sec:dualvolume}
The \emph{dual volume} of a regular domain $N$ is $V^*(N)=\mathrm{Vol}(N)-\frac12\int_{\partial N}H\,da$. Let $g_t$, $t\in[0,t_0]$, be a smooth path in $\QF$ and let $N_t$ be regular domains in $(M,g_t)$. We identify them with a fixed domain $N$ by homeomorphisms that are smooth outside $\Sigma$, depend smoothly on $t$ and preserve $\Sigma$. We suppose that at each time the deformation of $N_t$ is of the form considered in Section~\ref{sec:identity}, with constants that are uniform in $t$, and that $I_t$ satisfies $\partial_tI_t=I_t(\sigma_t\cdot,\cdot)$ on $\partial N$ with $\sigma_t$ as in Lemma~\ref{lem:gauge}.

\begin{proposition}\label{prop:variation}
The function $t\mapsto V^*(N_t)$ is twice differentiable, and
\begin{align}
\frac d{dt}V^*(N_t)&=\frac14\int_{\partial N}\tr(\sigma_tB_t)\,da_t,\label{eq:first}\\
8\frac{d^2}{dt^2}V^*(N_t)&=Q_t-\frac12\int_{\partial N}H_t|\sigma_t|^2\,da_t+2\int_{\partial N}\tr(\dot\sigma_tB_t)\,da_t,\label{eq:second}
\end{align}
where $Q_t$ is the left side of~\eqref{eq:identity} for the deformation at the time $t$.
\end{proposition}
\begin{proof}
Let $\dot g_0=\dot{\mathbf m}(v)+\mathcal L_Zg$ be the deformation at a time $t$. The variation of the volume is $\frac12\int_N\tr\dot g_0$. The scalar curvature is constant along the deformation, and its linearization gives $\dvg\eta=-2\tr\dot g_0$ for the $1$-form $\eta=\dvg\dot g_0-d\tr\dot g_0$. We integrate this over the part of $N$ with $r\ge\eps$. Near $\Sigma$ we have $|\eta|\le C|\nabla\mathcal L_Zg|\le C'r^{\alpha-1}$, and the flux of $\eta$ through the tube $\{r=\eps\}$ is $O(\eps^\alpha)$. So the variation of the volume is $-\frac14\int_{\partial N}\eta(n)\,da$. A computation as in the proof of the formula of Rivin and Schlenker~\cite{RS99} gives, without a condition on the gauge,
\[
\eta(n)=-2\dot H-\tr(\sigma_tB_t)+\dvg_{\partial N}\varpi
\]
on $\partial N\setminus\Sigma$, where $\varpi$ is a bounded field. The integral of the divergence vanishes by~\eqref{eq:cutoff}, and we obtain
\[
\frac d{dt}\mathrm{Vol}(N_t)=\frac12\int_{\partial N}\bigl(\dot H+\tfrac12\tr(\sigma_tB_t)\bigr)da_t .
\]
The area form $da_t$ does not depend on $t$, since $\tr\sigma_t=0$. This proves~\eqref{eq:first}. The endomorphisms $\sigma_t$, $\dot\sigma_t$, $B_t$ and $\partial_tB_t$ are bounded, uniformly in $t$, and we can differentiate~\eqref{eq:first} under the integral. The result is
\[
4\frac{d^2}{dt^2}V^*(N_t)=\int_{\partial N}\tr(\dot\sigma_tB_t)\,da_t+\int_{\partial N}\tr(\sigma_t\partial_tB_t)\,da_t ,
\]
and~\eqref{eq:identity} for the second integral gives~\eqref{eq:second}.
\end{proof}
\space
\section{Surfaces of constant curvature}\label{sec:surfaces}

\subsection{Existence and position}\label{sec:kexistence}
Let $g\in\QF$ and $k\in(-1,0)$. The two components of $M\setminus C(g)$ are hyperbolic ends with particles in the sense of Chen and Schlenker~\cite[Def.~2.7]{CS19}. By~\cite[Thm.~1.3]{CS19} each of them contains exactly one closed surface of constant curvature $k$. Here and in~\cite[Sec.~5]{CS19} the surfaces are embedded, isotopic to $S\times\{t\}$, orthogonal to the lines and concave, which means that the shape operator with respect to the normal vector that points to infinity is non-negative. The angles are arbitrary numbers in $(0,\pi)$, and the only condition on the genus is $\sum_i(2\pi-\theta_i)>2\pi\chi(S)$. The principal curvatures of these surfaces tend to $\sqrt{1+k}$ at the points of $\Sigma$~\cite[Sec.~5.2]{CS19}.

Let $N_k(g)$ be the compact domain that is bounded by the two surfaces of constant curvature $k$, let $I$, $B$ and $H$ be the induced metric, the shape operator and the mean curvature of $\partial N_k(g)$ with respect to the exterior normal vector, and let
\[
\I_k(g)=[\,|k|I\,]\in\T\times\T .
\]
We put $s=\sqrt{1+k}$ and $d_k=\artanh\sqrt{1+k}$.

\begin{lemma}\label{lem:asymptotics}
If $\alpha>0$ is small enough, then $B=s\id+\Ow(r^\alpha)$ near $\Sigma$. If $\zeta$ is a coordinate around a point of $\Sigma\cap\partial N_k(g)$ that is conformal for the metric $I(B\cdot,\cdot)$ and vanishes at this point, then $|\zeta|=C_0r^{2\pi/\theta_i}(1+\Ow(r^\alpha))$ with $C_0>0$, and the area density of $I$ with respect to $\zeta$ is $C_0'|\zeta|^{\theta_i/\pi-2}(1+\Ow(r^\alpha))$ with $C_0'>0$.
\end{lemma}
\begin{proof}
Let $h=|k|I$ and $\mathsf b=B/s$. Then $h$ is a hyperbolic cone metric, $\mathsf b$ satisfies the Codazzi equation, and $\det\mathsf b=1$ by the Gauss equation. For the conformal structure of $h(\mathsf b\cdot,\cdot)$ the $(2,0)$-part $q\,d\zeta^2$ of $h$ is holomorphic; this is the Hopf differential of the identity as a harmonic map to $(S,h)$. As $\mathsf b\to\id$ at the cone point, $h$ and the conformal structure are quasiconformally related, with constants that tend to $1$ at the cone point. Hence a punctured neighbourhood of the point is a punctured disc for this conformal structure, and
\begin{equation}\label{eq:qc}
|\zeta|=r^{2\pi/\theta_i+o(1)} .
\end{equation}
We write $h=q\,d\zeta^2+(\mathsf H+\mathsf L)|d\zeta|^2+\bar q\,d\bar\zeta^2$ with $\mathsf H>\mathsf L\ge0$ and $\mathsf H\mathsf L=|q|^2$. Since $\det\mathsf b=1$, we have $h(\mathsf b\cdot,\cdot)=(\mathsf H-\mathsf L)|d\zeta|^2$, and $\mathsf L/\mathsf H\to0$ at the point. The area of $h$ is finite. So $\mathsf H$ is integrable, $|q|\le\mathsf H$ is integrable, and $q$ has at most a simple pole.

The curvature equation for the harmonic map is $\Delta_0\log\mathsf H=2(\mathsf H-\mathsf L)$ in the punctured disc, where $\Delta_0$ is the flat Laplace operator. The right side is integrable. Let $\mathsf w$ be its logarithmic potential on the disc. Then $\log\mathsf H-\mathsf w$ is harmonic on the punctured disc. As $\log\mathsf H$ is subharmonic there and $\mathsf H$ is integrable, the mean value property gives $\log\mathsf H\le-2\log|\zeta|+C$, and $\mathsf w=O(1+|\log|\zeta||)$. So $\log\mathsf H-\mathsf w$ is bounded from above by a multiple of $1+|\log|\zeta||$, and it is therefore the sum of a multiple of $\log|\zeta|$ and of a harmonic function on the disc. Since $\mathsf w=o(\log|\zeta|)$, we get $\mathsf H=|\zeta|^{2\kappa+o(1)}$ with some $\kappa$. The area of $\{|\zeta|<\eps\}$ for $h$ is thus $\eps^{2\kappa+2+o(1)}$, and by~\eqref{eq:qc} it is $\eps^{\theta_i/\pi+o(1)}$. So $2\kappa=\theta_i/\pi-2>-2$. Consequently $\Delta_0\log\mathsf H$ is in $L^p$ for some $p>1$, the potential $\mathsf w$ is H\"older continuous, and
\[
\mathsf H=|\zeta|^{\theta_i/\pi-2}e^{\mathsf w'}
\]
with a H\"older continuous function $\mathsf w'$. Now
\[
|\mathsf b-\id|\le C|q|/\mathsf H\le C'|\zeta|^{1-\theta_i/\pi},
\]
and the exponent is positive. The metric $h$ is equal to $\mathsf H|d\zeta|^2$ up to a factor $1+O(|\zeta|^{\delta})$ for some $\delta>0$. Integration along rays gives the asserted form of $|\zeta|$ as a function of $r$ up to the estimates of the derivatives. These follow from the interior estimates for the equation of $\log\mathsf H$ and for holomorphic functions on the annuli $\{\rho<|\zeta|<4\rho\}$, rescaled to a fixed size.
\end{proof}

So $N_k(g)$ is a regular domain in the sense of Section~\ref{sec:domains}, if $\alpha$ is small enough.

\begin{lemma}\label{lem:position}
The domain $N_k(g)$ is convex, contains $C(g)$ and is contained in the closed $d_k$-neighbourhood of $C(g)$. Let $A_0$ be the area of the elements of $\T\times\T$ and $L(g)=L_{\beta_-(g)}(m_-(g))+L_{\beta_+(g)}(m_+(g))$. Then
\begin{equation}\label{eq:Hbound}
\int_{\partial N_k(g)}H\,da\le e^{2d_k}\bigl(A_0+L(g)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
\emph{Convexity.} Let $\bar N$ be the preimage of $N=N_k(g)$ in the space $X$ of Lemma~\ref{lem:cover}. It is closed, and it is connected, because $N\setminus\Sigma\to M\setminus\Sigma$ is a homotopy equivalence. We show that it is locally convex. This is clear at interior points, and at the boundary points that do not lie on the preimage of $\Sigma$ it follows from $B>0$. Let $p$ be a boundary point over $\Sigma\cap\partial N$. In the projective model with the origin $p$, geodesics that do not meet the axis are straight line segments, as long as they are contained in a sector of angle less than $\pi$ around the axis. The set $\bar N$ is given near $p$ by $z\le\mathsf h(y)$ with a function $\mathsf h$ on the cone that is differentiable at $0$ with derivative zero and concave on every segment that does not contain $0$. A geodesic that does not meet the axis is contained in such a sector, and it lies in $\bar N$ if its endpoints do. A geodesic that meets the axis consists of segments in two half-planes bounded by the axis. Their union is isometric to a plane, and the part of $\bar N$ in it is the region below the graph of a function that is concave on both sides of the axis and differentiable with derivative zero at the axis. So this part is convex. By Lemma~\ref{lem:cover} the set $\bar N$ is convex. A geodesic of $M$ either is contained in a line $\Sigma_i$ or does not meet $\Sigma$, except possibly at its endpoints, because the angles are smaller than $\pi$. It lifts to a geodesic of $X$ in all cases, and hence $N$ is convex.

\emph{Position.} The domain contains $C(g)$ by construction. Let $d$ be the maximum of the distance from $C(g)$ on $\partial N$, let it be attained at $p$, and let $q\in\partial C(g)$ be the nearest point. The plane through $q$ orthogonal to the segment $pq$ is locally a support plane of $C(g)$, and near $p$ the domain $N$ is contained in the $d$-neighbourhood of the half-space bounded by this plane. The boundary of this neighbourhood is umbilic with the principal curvature $\tanh d$ and touches $\partial N$ at $p$. If $p\notin\Sigma$, then $B\ge\tanh d$ at $p$. If $p\in\Sigma$, then $q\in\Sigma$ by Lemma~\ref{lem:cone}(c), and a comparison of the terms of second order in~\eqref{eq:graph} shows that $s\ge\tanh d$. In both cases $1+k=\det B\ge\tanh^2d$, and $d\le d_k$.

\emph{Mean curvature.} For a convex set $K$ let $K(t)$ be its closed $t$-neighbourhood. If $K\subset K'$, then $K(t)\subset K'(t)$, the nearest point retraction maps $\partial K'(t)$ onto $\partial K(t)$, and $\area(\partial K(t))\le\area(\partial K'(t))$. For $t\ge0$ we have
\begin{align*}
\area(\partial N(t))&=\int_{\partial N}\det(\cosh t\id+\sinh t\,B)\,da,\\
\area(\partial C(g)(t))&=A_0\cosh^2t+L(g)\sinh t\cosh t .
\end{align*}
The second formula is clear for surfaces that are bent along finitely many geodesics. In general a convex pleated surface is locally the limit of surfaces of this kind, which bound the intersections of finitely many supporting half-spaces, and the bending measure is defined as the limit of their bending measures~\cite{EM87}. The areas of the parallel surfaces converge as well. For $t\to\infty$ the first area divided by $\frac14e^{2t}$ tends to $\int_{\partial N}(1+H+\det B)\,da$. The area of the boundary of the $t$-neighbourhood of $C(g)(d_k)$, divided in the same way, tends to $e^{2d_k}(A_0+L(g))$. As $N\subset C(g)(d_k)$, this proves~\eqref{eq:Hbound}.
\end{proof}

By Proposition~\ref{prop:continuity} and Lemma~\ref{lem:lengths} the function $L(g)$ is continuous on $\QF$. So for every compact set $\mathcal K\subset\QF$ there is a constant $C_{\mathcal K}$ with
\begin{equation}\label{eq:Huniform}
\int_{\partial N_k(g)}H\,da\le C_{\mathcal K}\qquad(g\in\mathcal K,\ -1<k\le-\tfrac12).
\end{equation}

\subsection{Smooth dependence on the metric}\label{sec:ksmooth}
In this subsection $k$ is fixed. Let $g_0\in\QF$, and let $\mathbf m_g$ be the metrics of Lemma~\ref{lem:deformation} on a set $W$ that contains $N_k(g_0)$ in its interior.

\begin{lemma}\label{lem:smooth}
For $g$ close to $g_0$ the surface $\partial N_k(g)$ is the graph
\[
\{\exp_p(\mathsf v_g(p)n(p)):p\in\partial N_k(g_0)\}
\]
over $\partial N_k(g_0)$ of a function $\mathsf v_g$ that depends smoothly on $g$, and near $\Sigma$ the function $\mathsf v_g$ and its derivatives with respect to $g$ are of the form $\mathsf v_0+\mathsf v_2r^2+\Ow(r^{2+\alpha})$ with constants $\mathsf v_0,\mathsf v_2$.
\end{lemma}
\begin{proof}
Let $\delta\in(0,1)$ and decrease $\alpha$ such that $2+\alpha<2\pi/\theta_i$ for all $i$. For $j=0$ and $j=2$ let $E^j$ be the space of functions on $\partial N_k(g_0)$ that are of class $C^{j,\delta}$ outside $\Sigma$ and near each point of $\Sigma$ are of the form $\mathsf v'$ plus a constant if $j=0$, and $\mathsf v'$ plus a linear combination of $1$ and $r^2$ if $j=2$, where $|\nabla^i\mathsf v'|\le Cr^{j+\alpha-i}$ for $i\le j$ and where the $C^{0,\delta}$ seminorm of $\nabla^j\mathsf v'$ on the balls of radius $r/2$ is at most $Cr^{\alpha-\delta}$. These are Banach spaces.

For a small $\mathsf v\in E^2$ let $S_{\mathsf v}$ be the graph of $\mathsf v$ and let $\mathsf K(\mathsf v,g)$ be the determinant of its shape operator for the metric $\mathbf m_g$, regarded as a function on $\partial N_k(g_0)$. Near $\Sigma$ the metric does not depend on $g$, and $\mathsf K$ is a smooth function of $\mathsf v$, $B$, $\nabla\mathsf v$, $\nabla^2\mathsf v$ and of the contraction of $\nabla B$ with $\nabla\mathsf v$. By Lemma~\ref{lem:asymptotics} the tensor $B-s\id$ is $\Ow(r^\alpha)$. The derivative $\nabla\mathsf v$ is $O(r)$, and the contraction of $\nabla B$ with $\nabla\mathsf v$ is $O(r^{\alpha-1}r)$. So $\mathsf K$ is a smooth map from a neighbourhood of $(0,g_0)$ to $E^0$. The first variation of the shape operator under a normal variation $\mathsf vn$ is $-\Hess\mathsf v+\mathsf v(\id-B^2)$. With $P=H\id-B$, $\dvg P=0$ and $\tr(P(\id-B^2))=H(1-\det B)=|k|H$ we get
\[
\partial_{\mathsf v}\mathsf K(0,g_0)\mathsf v=\mathsf J\mathsf v,\qquad\mathsf J\mathsf v=-\dvg(P\nabla\mathsf v)+|k|H\mathsf v .
\]
Since $P$ and $H$ are positive and bounded from below, the quadratic form of $\mathsf J$ is positive definite on $H^1$. So $\mathsf J$ is injective on $E^2$, and for $f\in E^0$ there is a solution $\mathsf v\in H^1$ of $\mathsf J\mathsf v=f$.

We show that $\mathsf v\in E^2$. The interior regularity is standard. Near a point of $\Sigma$ let $\zeta$ be the coordinate of Lemma~\ref{lem:asymptotics}. Since $P=(1+k)B^{-1}$, the operator $\dvg(P\nabla\,\cdot)$ is a constant multiple of the Laplace operator of the conformal class of $I(B\cdot,\cdot)$, divided by the area density $\mathsf A$ of $I$. So $\Delta_0\mathsf v=C\mathsf A(|k|H\mathsf v-f)$ in the coordinate $\zeta$, also at the point $0$, because $\mathsf v\in H^1$. As $\mathsf A\in L^p$ for some $p>1$, the function $\mathsf v$ is H\"older continuous, and after decreasing $\alpha$ we have
\[
\Delta_0\mathsf v=C_1|\zeta|^{\theta_i/\pi-2}+O\bigl(|\zeta|^{\mu-2}\bigr),\qquad\mu=(2+\alpha)\frac{\theta_i}{2\pi}\in(0,1).
\]
The first term is the Laplacian of a multiple of $|\zeta|^{\theta_i/\pi}$. For a function $f'$ on the disc with $|f'|\le C|\zeta|^{\mu-2}$ the integral of $f'(\omega)\log|1-\zeta/\omega|$ over the disc is bounded by a multiple of $|\zeta|^\mu$, because $0<\mu<1$. The difference of $\mathsf v$ and of these two solutions is harmonic, hence equal to a constant plus $O(|\zeta|)$. By Lemma~\ref{lem:asymptotics} $|\zeta|^{\theta_i/\pi}$ is a multiple of $r^2+\Ow(r^{2+\alpha})$, and $|\zeta|^\mu$ and $|\zeta|$ are $O(r^{2+\alpha})$. So $\mathsf v$ has the form required in the definition of $E^2$, and the estimates for the derivatives follow from the interior estimates on rescaled annuli. By the open mapping theorem $\mathsf J\colon E^2\to E^0$ is an isomorphism.

By the implicit function theorem there is a smooth family $\mathsf v_g\in E^2$ with $\mathsf K(\mathsf v_g,g)=1+k$ and $\mathsf v_{g_0}=0$. For $g$ close to $g_0$ the graph is a concave surface of constant curvature $k$ in the end of $(M,g)$ that is orthogonal to $\Sigma$, and it lies outside $C(g)$ by Proposition~\ref{prop:continuity}. By the uniqueness in~\cite[Thm.~1.3]{CS19} it is a component of $\partial N_k(g)$. The estimates for all derivatives follow from the equation by interior estimates on rescaled annuli.
\end{proof}

Next we parametrize the surfaces by $S$ in such a way that the metric is given.

\begin{lemma}\label{lem:polar}
Let $h$ be the cone metric $dr^2+\sinh^2r\,d\phi^2$ on a punctured disc, and let $Y$ be a smooth vector field with $\langle Y,\partial_r\rangle\to0$ for $r\to0$ such that $\mathcal L_Yh=h(\mathsf e\cdot,\cdot)$ with $\mathsf e=c\id+\Ow(r^\alpha)$ and a constant $c$. Then $Y=\kappa y+\Ow(r^{1+\alpha})$ with $\kappa\in\C$.
\end{lemma}
\begin{proof}
Let $Y=Y^r\partial_r+Y^\phi\partial_\phi$. The $rr$-component of the equation is $2\partial_rY^r=c+\Ow(r^\alpha)$, and hence $Y^r=\frac c2r+\Ow(r^{1+\alpha})$. The $r\phi$-component is $\partial_\phi Y^r+\sinh^2r\,\partial_rY^\phi=\Ow(r^{1+\alpha})$. So $\partial_rY^\phi=\Ow(r^{\alpha-1})$, and $Y^\phi=f(\phi)+\Ow(r^\alpha)$. The $\phi\phi$-component is
\[
2\sinh r\cosh r\,Y^r+2\sinh^2r\,\partial_\phi Y^\phi=\sinh^2r\,(c+\Ow(r^\alpha)).
\]
We divide by $\sinh^2r$ and let $r\to0$, and obtain $f'=0$. The derivatives are estimated in the same way.
\end{proof}

\begin{lemma}\label{lem:param}
Let $g_t$ be a smooth path in $\QF$ and let $h_t$ be a path of cone metrics on $S\sqcup S$ as in Lemma~\ref{lem:gauge} that represents $\I_k(g_t)$. Let $F_t\colon(S\sqcup S,|k|^{-1}h_t)\to\partial N_k(g_t)$ be the isometries that are compatible with the markings. They extend to homeomorphisms from a fixed domain $N$ to $N_k(g_t)$ such that the assumptions of Section~\ref{sec:dualvolume} are satisfied, and Proposition~\ref{prop:variation} holds with $\sigma_t$ and $\dot\sigma_t$ defined by $h_t$.
\end{lemma}
\begin{proof}
It is enough to consider $t$ close to a given value, which we call $0$. By Lemma~\ref{lem:smooth} there are maps $G_t(p)=\exp_p(\mathsf v_t(p)n(p))$ from $\partial N_k(g_0)$ to $\partial N_k(g_t)$, with $G_0=\id$. The metrics $\check h_t=|k|G_t^*I_t$ form a smooth path, and near $\Sigma$ the derivative at $t=0$ is
\[
2\mathsf u\,|k|I(B\cdot,\cdot),\qquad\mathsf u=\partial_t\mathsf v_t|_{t=0}=\mathsf u_0+\mathsf u_2r^2+\Ow(r^{2+\alpha}).
\]
Let $h_t=\psi_t^*\hat h_t$ as in Lemma~\ref{lem:gauge}, where $\hat h_t$ does not depend on $t$ near $x$, and let $e_t\colon(S\sqcup S,\hat h_t)\to(\partial N_k(g_0),\check h_t)$ be the isometry that is compatible with the markings. It is unique, since an isometry that is isotopic to the identity relative to $x$ is the identity. It is obtained from developing maps of $\hat h_t$ and $\check h_t$ on the universal covering of $S\setminus x$, and so $e_t$ is smooth in $t$ outside $x$. Let $Y$ be its velocity at $t=0$, regarded as a vector field on $\partial N_k(g_0)$. Near $\Sigma$ we have
\[
\mathcal L_Y\check h_0=-\partial_t\check h_t|_{t=0}=\check h_0(\mathsf e\cdot,\cdot),\qquad\mathsf e=-2\mathsf uB=-2\mathsf u_0s\id+\Ow(r^\alpha).
\]
The distance of $e_t(p)$ from the cone point for $\check h_t$ does not depend on $t$. We differentiate this and obtain that the radial component of $Y$ at the distance $r$ is $O(r)$. By Lemma~\ref{lem:polar} $Y=\kappa y+\Ow(r^{1+\alpha})$. We have $F_t=G_t\circ e_t\circ\psi_t$. By Lemma~\ref{lem:gauge} the velocity of $\psi_t$ has the same form, and the velocity of $F_t$ at $t=0$ is a field $Z=\mathsf un+\mathsf X$ as in~\eqref{eq:Zform}. The maps $F_t$ do not depend on the surface over which the graphs are formed. So the same argument with $\partial N_k(g_{t'})$ in place of $\partial N_k(g_0)$ shows that the velocity $Z_t$ of $F_t$ has this form for all $t$ close to $0$, with constants that are bounded and depend continuously on $t$. We extend $Z_t$ to a neighbourhood of $N_k(g_t)$ such that the extension depends smoothly on $t$ outside $\Sigma$, has the properties required in Section~\ref{sec:identity} with uniform constants, and is tangential to $\Sigma$ at the points of $\Sigma$. For example, near $\Sigma$ the components of $Z_t$ in the coordinates~\eqref{eq:fermi} are extended by functions that do not depend on $z$ near each endpoint of a singular segment. The extended fields are Lipschitz, and the flow of the family $Z_t$ defines homeomorphisms $N=N_k(g_0)\to N_k(g_t)$ that extend $F_t\circ F_0^{-1}$. The boundedness of $\partial_tB_t$ was shown in the proof of Proposition~\ref{prop:identity}. The factor $|k|$ is constant and does not change $\sigma_t$ and $\dot\sigma_t$.
\end{proof}

\begin{proposition}\label{prop:Ik}
For every $k\in(-1,0)$ the map $\I_k\colon\QF\to\T\times\T$ is a smooth diffeomorphism. In particular, for every pair of metrics in $\T\times\T$ there is exactly one $g\in\QF$ and exactly one convex domain in $(M,g)$ that is regular in the sense of Section~\ref{sec:domains}, whose boundary has constant curvature $k$ and whose boundary metrics are the given ones up to the factor $|k|^{-1}$ and up to isotopy relative to $x$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:smooth} the lengths of closed curves for $\I_k(g)$ depend smoothly on $g$, and by Lemma~\ref{lem:cone}(b) $\I_k$ is smooth. Let $v\in T_g\QF$ with $d\I_k(v)=0$, and let $g_t$ be a path with $g_0=g$ and velocity $v$. Then the path $\hat h_t=\hat h_{\I_k(g_t)}$ from Section~\ref{sec:gauge} has the derivative zero at $t=0$, and $\sigma_0=0$ in Lemma~\ref{lem:gauge}. By Lemma~\ref{lem:param} and Corollary~\ref{cor:rigid} $v=0$. Since $\dim\QF=2D=\dim(\T\times\T)$, the map $\I_k$ is a local diffeomorphism.

We show that $\I_k$ is proper. Let $g_j\in\QF$ and suppose that $\I_k(g_j)$ stays in a compact set. The nearest point retraction from $\partial N_k(g_j)$ to $\partial C(g_j)$ does not increase lengths, and by Lemma~\ref{lem:cone}(c) it preserves the homotopy classes of curves in the regular parts. For every simple closed curve $a$ in $S\setminus x$ and on both sides
\[
L_a(m_\pm(g_j))\le|k|^{-1/2}L_a(\I_k(g_j)_\pm),
\]
and by Lemma~\ref{lem:cone}(b) the metrics $m(g_j)$ stay in a compact set. By Proposition~\ref{prop:compactness} a subsequence of $(g_j)$ converges. So $\I_k$ is a proper local diffeomorphism, and since $\T\times\T$ is connected and simply connected and $\QF$ is connected by Proposition~\ref{prop:bers}, it is a diffeomorphism. For the second statement let $N$ be a regular convex domain in $(M,g)$ whose boundary has constant curvature $k$. Then $C(g)\subset N$. At a point of $\partial N\setminus\Sigma$ we have $\det B=1+k>0$, and so $B>0$, and at the points of $\Sigma\cap\partial N$ we have $s=\sqrt{1+k}>0$ in~\eqref{eq:regular}. Every point $p$ of $\partial C(g)\setminus\Sigma$ is an interior point of a geodesic segment in $C(g)\subset N$. If $p\in\partial N$, then this segment is tangential to $\partial N$ at $p$, and this is impossible, since $B>0$. Let $p\in\Sigma\cap\partial C(g)$. The set $C(g)$ contains a totally geodesic disc orthogonal to $\Sigma$ with the centre $p$, by Proposition~\ref{prop:P0} if $g\notin\F$, and because $C(g)$ is a totally geodesic surface if $g\in\F$. If $p\in\partial N$, then this disc is $\{z=0\}$ in the coordinates of~\eqref{eq:graph}, whereas $N$ is given near $p$ by $z\le-\frac s2r^2+\Ow(r^{2+\alpha})$. As $s>0$, the points of the disc close to $p$ and different from $p$ do not belong to $N$, a contradiction. So $\partial N$ is contained in $M\setminus C(g)$, and the principal curvatures tend to $\sqrt{1+k}$ at $\Sigma$. By~\cite[Prop.~5.8]{CS19} $N=N_k(g)$, and the statement follows from the first one.
\end{proof}

We denote the inverse map by $J_k\colon\T\times\T\to\QF$, and we put
\[
V_k^*\colon\T\times\T\to\R,\qquad V_k^*(h)=V^*(N_k(J_k(h))).
\]

\subsection{The limit of the metrics}\label{sec:klimit}
\begin{lemma}\label{lem:Ikm}
If $g_j\to g$ in $\QF$ and $k_j\to-1$, then $\I_{k_j}(g_j)\to m(g)$. So $\I_k\to m$ for $k\to-1$, uniformly on compact subsets of $\QF$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:position} the set $N_{k_j}(g_j)$ contains $C(g_j)$ and is contained in its $d_{k_j}$-neighbourhood, and $d_{k_j}\to0$. With Proposition~\ref{prop:continuity} it follows that $N_{k_j}(g_j)\to C(g)$ in the Hausdorff topology. The first statement is Lemma~\ref{lem:boundarylimit}(a) for $K_j=N_{k_j}(g_j)$, and the second one follows from it.
\end{proof}
\space
\section{Uniqueness for the metric}\label{sec:metric}

\subsection{A bound from below}\label{sec:norm}
\begin{lemma}\label{lem:norm}
Let $\mathcal K\subset\QF\setminus\F$ be compact. There is $c_0>0$ such that
\[
\int_{N_k(g)}|\dot g|^2\,dv\ge c_0|v|^2
\]
for all $g\in\mathcal K$, $k\in(-1,-\frac12]$, $v\in T_g\QF$ and all tensors $\dot g=\dot{\mathbf m}(v)+\mathcal L_Vg$ on $N_k(g)\setminus\Sigma$ with a vector field $V$ in $H^1$.
\end{lemma}
\begin{proof}
It is enough to prove this for $g$ in a neighbourhood of a point $g_0\in\mathcal K$. The interior of $C(g_0)$ is not empty, and there is a compact connected domain $\Omega$ with smooth boundary in the interior of $C(g_0)\setminus\Sigma$ such that $\pi_1(\Omega)\to\pi_1(M_r)$ is onto. By Proposition~\ref{prop:continuity} and the convexity of $C(g)$ we have $\Omega\subset C(g)\subset N_k(g)$ for $g$ close to $g_0$, where the metrics are represented by $\mathbf m_g$. We show that the integral over $\Omega$ is bounded from below. Suppose that this is false. Then there are $g_j\to g_0$, vectors $v_j\in T_{g_j}\QF$ with $|v_j|=1$ and fields $V_j$ with $\dot{\mathbf m}(v_j)+\mathcal L_{V_j}g_j\to0$ in $L^2(\Omega)$, and we may assume that $v_j\to v$ with $|v|=1$. We follow~\cite[Lemma~4.2]{DS26}. By Korn's inequality there is a constant $C$ with
\begin{equation}\label{eq:korn}
\int_\Omega|\nabla V|^2\le C\int_\Omega\bigl(|\mathcal L_Vg_0|^2+|V|^2\bigr)
\end{equation}
for all $V\in H^1(\Omega)$. If the norms $l_j$ of $V_j$ in $H^1(\Omega)$ were not bounded, then for a subsequence $V_j/l_j$ would converge weakly in $H^1$ and strongly in $L^2$ to a field $V$ with $\mathcal L_Vg_0=0$. Such a field lifts to a Killing field that is invariant under the holonomy of $\pi_1(\Omega)$, which is the holonomy group of $M_r$. This group is irreducible~\cite[Prop.~6.4]{MS09}, and no Killing field except zero is invariant under it. So $V=0$, and~\eqref{eq:korn} shows that $V_j/l_j\to0$ in $H^1$, a contradiction. Hence a subsequence of $V_j$ converges weakly to a field $V$ with $\dot{\mathbf m}(v)+\mathcal L_Vg_0=0$ on $\Omega$. The variation of the holonomy of $\pi_1(M_r)$ in the direction $v$ is then trivial, and $v=0$, which is a contradiction.
\end{proof}

The map $(g,k)\mapsto\I_k(g)$ is continuous on $\QF\times(-1,0)$. This is a part of the statement that the surfaces of constant curvature form a foliation~\cite[Thm.~1.3]{CS19}, together with the proof of Lemma~\ref{lem:smooth}: the function $\mathsf K(\mathsf v,g)-(1+k)$ depends smoothly on $k$ as well, and the implicit function theorem can be applied with the parameter $(g,k)$.

\begin{lemma}\label{lem:second}
Let $\mathcal K\subset\QF\setminus\F$ be compact. There are constants $a_1,a_2,a_3>0$ such that for all $g\in\mathcal K$, $k\in(-1,-\frac12]$ and every line $\gamma$ in $\T\times\T$ with $\gamma(0)=\I_k(g)$ and $\dot\gamma(0)=q$
\begin{equation}\label{eq:secondbound}
\bigl|(V_k^*\circ\gamma)'(0)\bigr|\le a_3|q|,\qquad(V_k^*\circ\gamma)''(0)\ge a_1|dJ_k(q)|^2-a_2|q|^2 .
\end{equation}
\end{lemma}
\begin{proof}
We represent $\gamma$ by the metrics $\hat h_{\gamma(t)}$ from Section~\ref{sec:gauge} and apply Lemma~\ref{lem:gauge}. By Lemma~\ref{lem:param} the derivatives are given by Proposition~\ref{prop:variation}. By Lemma~\ref{lem:Ikm} and since $\I_k(g)$ is continuous in $(g,k)$, the union of the sets $\I_k(\mathcal K)$ for $k\in(-1,-\frac12]$ is contained in a compact set. So $|\sigma_0|\le C|q|$ and $|\dot\sigma_0|\le C|q|^2$ on $S\setminus x$ with a constant that does not depend on $g$ and $k$, by Lemma~\ref{lem:gauge} and because a change of the parameter of the line multiplies the two tensors by the corresponding powers. Since $B\ge0$, we have $|B|\le H$, and by~\eqref{eq:Huniform} the integrals over $\partial N_k(g)$ in~\eqref{eq:first} and~\eqref{eq:second} are bounded by $C|q|$ and $C|q|^2$, respectively. By Proposition~\ref{prop:identity} and Lemma~\ref{lem:norm} $Q_0\ge c_0|dJ_k(q)|^2$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:metric}}\label{sec:metricproof}
Let $g_0,g_1\in\QF$ with $m(g_0)=m(g_1)$. Suppose first that $g_0\notin\F$. Let $\eta>0$, and let $\mathcal K$ be the closed ball of radius $\eta$ around $g_0$ for the distance of the Riemannian metric on $\QF$. We suppose that $\eta$ is so small that $\mathcal K$ is compact and does not meet $\F$. Let $a_1,a_2,a_3$ be the constants of Lemma~\ref{lem:second} for $\mathcal K$. For $k\in(-1,-\frac12]$ let $\gamma\colon[0,1]\to\T\times\T$ be the line from $\I_k(g_0)$ to $\I_k(g_1)$ and $\ell_k=|\I_k(g_1)-\I_k(g_0)|$. By Lemma~\ref{lem:Ikm} $\ell_k\to0$ for $k\to-1$. The path $J_k\circ\gamma$ starts at $g_0$ and ends at $g_1$. Let $t\in(0,1]$ be such that $J_k(\gamma([0,t]))\subset\mathcal K$. We integrate the second inequality in~\eqref{eq:secondbound} over $[0,t]$ and use the first one at the endpoints:
\[
a_1\int_0^t|(J_k\circ\gamma)'|^2\,dt'\le2a_3\ell_k+a_2\ell_k^2 .
\]
So the length of $J_k\circ\gamma$ on $[0,t]$ is at most $C\ell_k^{1/2}$ with a constant that depends only on $\mathcal K$. If $k$ is so close to $-1$ that this is smaller than $\eta$, then the path cannot reach the boundary of $\mathcal K$, and $J_k(\gamma([0,1]))\subset\mathcal K$. The distance of $g_0$ and $g_1$ is therefore at most $C\ell_k^{1/2}$ for all $k$ close to $-1$, and $g_0=g_1$.

If $g_0$ and $g_1$ are both Fuchsian, then $m_+(g_0)=m_+(g_1)$, and this metric determines the manifold, since $(M,g_i)$ is isometric to $S\times\R$ with the metric $dt^2+\cosh^2t\,m_+(g_i)$. So $m$ is injective. It is continuous by Proposition~\ref{prop:continuity} and proper by Proposition~\ref{prop:compactness}. As $\QF$ and $\T\times\T$ are manifolds of the same dimension, $m$ is an open map by invariance of domain. Its image is open and closed, and $\T\times\T$ is connected. Hence $m$ is a homeomorphism.\qed

\begin{corollary}\label{cor:Jk}
For $k\to-1$ the maps $J_k$ converge to $m^{-1}$, uniformly on compact subsets of $\T\times\T$.
\end{corollary}
\begin{proof}
Let $h_j\to h$ in $\T\times\T$, $k_j\to-1$ and $g_j=J_{k_j}(h_j)$. As in the proof of Proposition~\ref{prop:Ik}, the lengths of simple closed curves for $m(g_j)$ are bounded, and every subsequence of $(g_j)$ has a subsequence that converges to some $g\in\QF$. By Lemma~\ref{lem:Ikm} $h=\lim\I_{k_j}(g_j)=m(g)$. So $g_j\to m^{-1}(h)$.
\end{proof}
\space
\section{Comparison with the length of the bending lamination}\label{sec:hessian}

In this section $g_0\in\QF\setminus\F$ and $b_0=\beta(g_0)$. We regard pairs of laminations as laminations on $S\sqcup S$, and $L_{b}$ is the function $(h_-,h_+)\mapsto L_{b_-}(h_-)+L_{b_+}(h_+)$ on $\T\times\T$. For a cone metric $h$ on $S\sqcup S$ and $b=(b_-,b_+)$ let $M_b$ be the measure on $S\sqcup S$ that is locally the product of the transverse measure of the geodesic realization of $b$ and of the length along the leaves. The support of $b$ carries the field of lines orthogonal to the leaves and the one tangential to them, with the unit vectors $\nu$ and $\tau$, which are defined up to the sign. So $\nu\otimes\nu$ and $\tau\otimes\tau$ are well defined.

\subsection{The limit of the shape operators}\label{sec:shape}
Let $g_j\to g_0$ in $\QF$ and $k_j\to-1$. We choose metrics $h_j$ on $S\sqcup S$ that represent $\I_{k_j}(g_j)$, do not depend on $j$ near $x$, and converge smoothly to a metric $h_\infty$. By Lemma~\ref{lem:Ikm} $h_\infty$ represents $m(g_0)$. Let
\[
i_j\colon(S\sqcup S,|k_j|^{-1}h_j)\to\partial N_{k_j}(g_j)
\]
be the isometries that are compatible with the markings. The shape operators, the mean curvatures and the area elements of $\partial N_{k_j}(g_j)$ are regarded as objects on $S\sqcup S$ and denoted by $B_j$, $H_j$ and $da_j$. The realization of $b_0$ and the measure $M_{b_0}$ are formed with respect to $h_\infty$.

\begin{proposition}\label{prop:shape}
We have
\begin{equation}\label{eq:shape}
B_j\,da_j\ \to\ \nu\otimes\nu\,M_{b_0}
\end{equation}
weakly as measures with values in the endomorphisms on $(S\sqcup S)\setminus x$, and for every $\eps>0$ there is $\rho>0$ with $\int_{D_\rho(x)}H_j\,da_j<\eps$ for all large $j$, where $D_\rho(x)$ is the union of the discs of radius $\rho$ around the cone points.
\end{proposition}
\begin{proof}
\emph{The mean curvature outside $x$.} We represent the metrics $g_j$ as in Lemma~\ref{lem:deformation}. By Proposition~\ref{prop:continuity} and Lemma~\ref{lem:position} the sets $K_j=N_{k_j}(g_j)$ converge to $C(g_0)$. By Lemma~\ref{lem:boundarylimit}(b) the maps $i_j$ converge uniformly to the isometry $i\colon(S\sqcup S,h_\infty)\to\partial C(g_0)$ that is compatible with the markings, and $H_j\,da_j\to M_{b_0}$ weakly on $(S\sqcup S)\setminus x$.

\emph{The mean curvature near $x$.} Let $p_0\in\partial C(g_0)\cap\Sigma_i$, and let $E$ be the totally geodesic plane orthogonal to $\Sigma_i$ at $p_0$ in the model~\eqref{eq:fermi}. By Proposition~\ref{prop:P0} $\partial C(g_0)$ coincides with $E$ on a disc of radius $5\rho$ around $p_0$, for all small $\rho>0$. The metrics $g_j$ do not depend on $j$ near $p_0$. Let $\mathsf y$ be the hyperbolic sine of the signed distance from $E$, with $\mathsf y<0$ on the side of $C(g_0)$. This function is smooth on the model space, also in directions along $\Sigma_i$, and satisfies $\Hess\mathsf y=\mathsf yg$ outside $\Sigma_i$. Let $S_j$ be the part of $\partial N_{k_j}(g_j)$ near $p_0$ over the disc $D_\rho$ of radius $\rho$ in $E$. The surfaces converge to $E$, and there are $\eps_j\to0$ such that $|\mathsf y|\le\eps_j$ on the part of $\partial N_{k_j}(g_j)$ over the disc of radius $4\rho$, and $N_{k_j}(g_j)$ contains the points over this disc with $\mathsf y=-\eps_j$.

We claim that the angle between $S_j$ and the level sets of $\mathsf y$ tends to zero for $j\to\infty$, uniformly on $S_j\setminus\Sigma_i$. Let $p\in S_j\setminus\Sigma_i$. We use the projective model in a sector around $\Sigma_i$ that contains $p$ in its middle half-plane and has the angle $\theta_i$; in this model $S_j$ is a concave graph over $E$, and distances and angles over the disc of radius $4\rho$ are distorted by bounded factors, which tend to $1$ for $\rho\to0$. Let $e\in E$ be the unit vector in the direction in which the support plane at $p$ ascends, and let $\mathsf s_p\ge0$ be its slope. The intersection of $S_j$ with the half-plane bounded by $\Sigma_i$ through $p$ is a concave curve that is orthogonal to $\Sigma_i$. So the slope of the support plane in the outward radial direction $e_r$ is not positive, and the angle between $-e$ and $e_r$ is at most $\pi/2$. The points of the sector can be reached from the projection of $p$ along every direction that makes an angle smaller than $\theta_i/2$ with $e_r$, up to the distance $\rho$ at least. So there is a direction $e'$ with this property whose angle with $-e$ is at most $\pi/2-\theta_i/4$. The point $q$ over the disc of radius $4\rho$ in the direction $e'$, at the distance $\rho$ and with $\mathsf y=-\eps_j$ belongs to $N_{k_j}(g_j)$, and so does the segment from $p$ to $q$, by convexity. Hence $q$ lies below the support plane. This gives $\mathsf s_p\,\rho\sin(\theta_i/4)\le C\eps_j$, which proves the claim.

In particular $\langle\nabla\mathsf y,n\rangle\ge\frac12$ on $S_j\setminus\Sigma_i$ for large $j$, and the tangential part of $\nabla\mathsf y$ on $S_j$ tends to zero uniformly. On $S_j\setminus\Sigma_i$ the Laplacian of the restriction of $\mathsf y$ is $2\mathsf y-H_j\langle\nabla\mathsf y,n\rangle$. We integrate over $S_j$ without a small disc around $\Sigma_i$. The flux through the boundary of this disc tends to zero with its radius, because $\nabla\mathsf y$ is bounded. So
\[
\frac12\int_{S_j}H_j\,da_j\le\Bigl|\int_{S_j}2\mathsf y\,da_j\Bigr|+\Bigl|\int_{\partial S_j}\langle\nabla\mathsf y,n'\rangle\,dl\Bigr|\to0,
\]
where $n'$ is the conormal vector. As the $i_j$ converge uniformly, this proves the second statement of the proposition.

\emph{The direction.} The operators $P_j=H_j\id-B_j$ are non-negative and divergence-free by the Codazzi equation, and $|P_j|\le H_j$. After passing to a subsequence, $P_j\,da_j$ converges weakly on $(S\sqcup S)\setminus x$ to a measure $\mu$ with values in the non-negative symmetric endomorphisms, with $\tr\mu=M_{b_0}$. So $\mu$ is supported on the support $\lambda$ of $b_0$. For a smooth vector field $\xi$ with compact support in $(S\sqcup S)\setminus x$ the integrals of $\langle P_j,\nabla\xi\rangle$, formed with the connection of $h_j$, are zero, and in the limit
\begin{equation}\label{eq:stationary}
\int\langle\nabla\xi,d\mu\rangle=0
\end{equation}
for the connection of $h_\infty$. We claim that the component $\mu(\nu,\nu)$ is zero. Consider a small convex disc $\mathcal D$ outside $x$ and a geodesic arc $\mathsf t$ in it such that all leaves of $\lambda$ that meet a smaller disc $\mathcal D'$ cross $\mathsf t$ at angles bounded from below. The set $\lambda\cap\mathsf t$ is closed and has measure zero in $\mathsf t$. Indeed, $\lambda$ has measure zero in $S\sqcup S$, since a maximal lamination that contains it has as complementary regions a number $l$ of ideal triangles and, for every $i$, a punctured monogon with a cone point of angle $\theta_i$; these have the areas $\pi$ and $\pi-\theta_i$, on each copy of $S$ we have $l+n=-2\chi(S)+2n$, and the sum of the areas is $-2\pi\chi(S)+\sum_i(2\pi-\theta_i)$, the area of $S$. See~\cite{CB88} for the case without cone points.

Let $\delta>0$ be small. We cover $\lambda\cap\mathcal D'$ by strips $\mathcal S_l=\{|\mathsf s_l|\le\delta\}$, $l=1,\dots,N(\delta)$, where $\mathsf s_l$ is the signed distance in $\mathcal D$ from the geodesic that contains a leaf. Two leaves that cross $\mathsf t$ at points at distance at most $\delta/C$ are at distance at most $\delta$ in $\mathcal D'$, where $C$ depends on $\mathcal D$ and on the angles between the leaves and $\mathsf t$. So we can choose leaves through points of $\lambda\cap\mathsf t$ whose mutual distances are at least $\delta/C$. The number of strips that is needed is at most $C\delta^{-1}$ times the measure of the $\delta$-neighbourhood of $\lambda\cap\mathsf t$ in $\mathsf t$. Since $\lambda\cap\mathsf t$ is compact and has measure zero,
\begin{equation}\label{eq:strips}
\delta N(\delta)\to0\qquad(\delta\to0).
\end{equation}
Let $f\ge0$ be a smooth function with support in $\mathcal D'$, and let $\varphi$ be a smooth function on $\R$ with $0\le\varphi'\le1$, $\varphi'=1$ on $[-\delta,\delta]$, $\varphi'=0$ outside $[-2\delta,2\delta]$ and $|\varphi|\le2\delta$. For $\xi=f\varphi(\mathsf s_l)\nabla\mathsf s_l$ we have
\[
\nabla\xi=f\varphi'\,d\mathsf s_l\otimes d\mathsf s_l+f\varphi\,\nabla^2\mathsf s_l+\varphi\,df\otimes d\mathsf s_l,
\]
and~\eqref{eq:stationary} gives $\int_{\mathcal S_l}f\,d\mu(\nabla\mathsf s_l,\nabla\mathsf s_l)\le C\delta M_{b_0}(\mathcal D')$. Two disjoint geodesics in $\mathcal D$ that come closer than $\delta$ in $\mathcal D'$ are at distance at most $C\delta$ in $\mathcal D'$ and make an angle of at most $C\delta$ with each other. So, for a suitable sign, $|\nu\mp\nabla\mathsf s_l|\le C\delta$ on $\lambda\cap\mathcal S_l\cap\mathcal D'$, and since $\mu\ge0$, we have $\mu(\nu,\nu)\le2\mu(\nabla\mathsf s_l,\nabla\mathsf s_l)+C\delta^2\tr\mu$ there. The sum over $l$ is
\[
\int f\,d\mu(\nu,\nu)\le C\delta N(\delta)M_{b_0}(\mathcal D')+C\delta^2N(\delta)M_{b_0}(\mathcal D') .
\]
By~\eqref{eq:strips} the left side is zero, and the claim is proved. Since $\mu\ge0$, also $\mu(\nu,\tau)=0$, and $\mu=\tau\otimes\tau\,M_{b_0}$. So $B_j\,da_j=(H_j\id-P_j)\,da_j$ converges to $\nu\otimes\nu\,M_{b_0}$. As this holds for every subsequence, \eqref{eq:shape} is proved.
\end{proof}

\begin{corollary}\label{cor:first}
Let $g\in\QF\setminus\F$, and let $q_k$ be vectors in $\R^{2D}$ with $q_k\to q$ for $k\to-1$. Then
\[
dV_k^*(\I_k(g))(q_k)\to-\tfrac12\,dL_{\beta(g)}(m(g))(q).
\]
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:variation} the left side is $\frac14\int\tr(\sigma_kB_k)\,da_k$, where $\sigma_k$ is defined by Lemma~\ref{lem:gauge} for the metric $\hat h_{\I_k(g)}$ and the vector $q_k$. For $k\to-1$ the $\sigma_k$ converge to the endomorphism $\sigma$ for $m(g)$ and $q$, uniformly on compact subsets of $(S\sqcup S)\setminus x$, and they are uniformly bounded. By Proposition~\ref{prop:shape} the integral converges to $\frac14\int\sigma(\nu,\nu)\,dM_{\beta(g)}=-\frac14\int\sigma(\tau,\tau)\,dM_{\beta(g)}$. For a weighted multicurve $b$ the derivative of $L_b$ in the direction $q$ is $\frac12\int\sigma(\tau,\tau)\,dM_b$. Both sides of this formula depend continuously on $b\in\ML\times\ML$, the left one by Lemma~\ref{lem:lengths} and the right one, because the measures $M_b$, lifted to the unit tangent bundle, depend continuously on $b$ and their supports have a distance of at least $\rho_0$ from $x$. So it holds for all $b$.
\end{proof}

\subsection{The second derivative}\label{sec:secondcompare}
\begin{lemma}\label{lem:lengthsecond}
Let $h_t$ be a path of hyperbolic cone metrics on $S\sqcup S$ with $\partial_th_t=h_t(\sigma_t\cdot,\cdot)$ as in Lemma~\ref{lem:gauge}, let $b\in\ML\times\ML$ and let $M_b$ be formed with respect to $h_0$. Then
\begin{equation}\label{eq:lengthsecond}
\int\bigl(\sigma_0(\tau,\tau)^2+\sigma_0(\tau,\nu)^2+2\dot\sigma_0(\tau,\tau)\bigr)dM_b\ \le\ 4\frac{d^2}{dt^2}L_b([h_t])\Big|_{t=0}.
\end{equation}
\end{lemma}
\begin{proof}
Let first $b$ be a simple closed geodesic $a$ of weight one for $h_0$. We write $\sigma=\sigma_0$, $\sigma_{\tau\tau}=\sigma(\tau,\tau)$ and $\sigma_{\tau\nu}=\sigma(\tau,\nu)$ along $a$, and we denote the derivative along $a$ by a prime. We have $\partial_th_t(\tau,\tau)=\sigma_{\tau\tau}$ and $\partial_t^2h_t(\tau,\tau)=|\sigma\tau|^2+\dot\sigma_0(\tau,\tau)=\sigma_{\tau\tau}^2+\sigma_{\tau\nu}^2+\dot\sigma_0(\tau,\tau)$ at $t=0$. The second derivative of the length of the fixed curve $a$ is therefore
\[
\int_a\Bigl(\tfrac12\bigl(\sigma_{\tau\tau}^2+\sigma_{\tau\nu}^2+\dot\sigma_0(\tau,\tau)\bigr)-\tfrac14\sigma_{\tau\tau}^2\Bigr)dl=\int_a\bigl(\tfrac14\sigma_{\tau\tau}^2+\tfrac12\sigma_{\tau\nu}^2+\tfrac12\dot\sigma_0(\tau,\tau)\bigr)dl .
\]
The geodesic for $h_t$ in the homotopy class of $a$ in $S\setminus x$ is obtained from $a$ by a normal displacement $t\mathsf y\nu+O(t^2)$, up to a reparametrization. It does not come close to $x$. The second derivative of the length with respect to the displacement $\mathsf y$ is $\int_a(\mathsf y'^2+\mathsf y^2)\,dl$, since the curvature is $-1$. The mixed derivative with respect to $t$ and to the displacement is
\[
\int_a\bigl(\tfrac12\mathsf y(\nabla_\nu\sigma)(\tau,\tau)+\mathsf y'\sigma_{\tau\nu}\bigr)dl .
\]
A symmetric, traceless and divergence-free endomorphism in dimension two satisfies the Codazzi equation. So $(\nabla_\nu\sigma)(\tau,\tau)=(\nabla_\tau\sigma)(\nu,\tau)=\sigma_{\tau\nu}'$, and the mixed derivative is $\frac12\int_a\mathsf y'\sigma_{\tau\nu}\,dl$. As the geodesic minimizes the length among the curves near $a$, the second derivative of $L_a([h_t])$ at $t=0$ is
\[
\int_a\bigl(\tfrac14\sigma_{\tau\tau}^2+\tfrac12\sigma_{\tau\nu}^2+\tfrac12\dot\sigma_0(\tau,\tau)\bigr)dl+\min_{\mathsf y}\int_a\bigl(\mathsf y'^2+\mathsf y^2+\mathsf y'\sigma_{\tau\nu}\bigr)dl .
\]
The minimum is at least $-\frac14\int_a\sigma_{\tau\nu}^2\,dl$, and we obtain~\eqref{eq:lengthsecond} for $a$. By linearity it holds for all pairs of weighted multicurves. These are dense in $\ML\times\ML$. The right side of~\eqref{eq:lengthsecond} depends continuously on $b$ by Lemma~\ref{lem:lengths}, and the left side is the integral of a continuous function on the unit tangent bundle of $(S\setminus x,h_0)$ over a measure that depends continuously on $b$ and is supported at a distance of at least $\rho_0$ from $x$. So the inequality holds for all $b$.
\end{proof}

For weighted multicurves, metrics without cone points and Weil--Petersson geodesics this computation is contained in~\cite[Lemma~3.2]{TomT}.

\begin{proposition}\label{prop:hessian}
Let $g_0\in\QF\setminus\F$ and $b_0=\beta(g_0)$, let $\mathcal K$ be a compact neighbourhood of $g_0$ in $\QF\setminus\F$, and let $c_0$ be the constant of Lemma~\ref{lem:norm} for $\mathcal K$. For every $\eta>0$ there are a neighbourhood $U_\eta\subset\mathcal K$ of $g_0$ and $k_\eta\in(-1,-\frac12)$ such that
\begin{equation}\label{eq:hessian}
8(V_k^*\circ\gamma)''(0)\ \ge\ c_0|dJ_k(q)|^2-4(L_{b_0}\circ\gamma)''(0)-\eta|q|^2
\end{equation}
for all $g\in U_\eta$, $k\in(-1,k_\eta)$ and every line $\gamma$ in $\T\times\T$ with $\gamma(0)=\I_k(g)$ and $\dot\gamma(0)=q$.
\end{proposition}
\begin{proof}
Suppose that this is false for some $\eta>0$. Both sides are homogeneous of degree two in $q$. So there are $g_j\to g_0$, $k_j\to-1$ and vectors $q_j$ with $|q_j|=1$ for which the inequality does not hold, and we may assume that $q_j\to q$. Let $\gamma_j$ be the corresponding lines and $\gamma$ the line with $\gamma(0)=m(g_0)$ and $\dot\gamma(0)=q$. We apply Lemma~\ref{lem:gauge} to the paths $\hat h_{\gamma_j(t)}$ and $\hat h_{\gamma(t)}$, denote the endomorphisms at $t=0$ by $\sigma_j$, $\dot\sigma_j$ and $\sigma$, $\dot\sigma$, and use the notation of Section~\ref{sec:shape} for $h_j=\hat h_{\gamma_j(0)}$. By Proposition~\ref{prop:variation}, Lemma~\ref{lem:param} and Lemma~\ref{lem:norm}
\[
8(V_{k_j}^*\circ\gamma_j)''(0)-c_0|dJ_{k_j}(q_j)|^2\ge-\frac12\int H_j|\sigma_j|^2\,da_j+2\int\tr(\dot\sigma_jB_j)\,da_j .
\]
The endomorphisms $\sigma_j$ and $\dot\sigma_j$ are uniformly bounded and converge to $\sigma$ and $\dot\sigma$, uniformly on compact subsets of $(S\sqcup S)\setminus x$. By Proposition~\ref{prop:shape} the right side converges to
\[
\int\bigl(-\tfrac12|\sigma|^2+2\dot\sigma(\nu,\nu)\bigr)dM_{b_0}=-\int\bigl(\sigma(\tau,\tau)^2+\sigma(\tau,\nu)^2+2\dot\sigma(\tau,\tau)\bigr)dM_{b_0} .
\]
Here we have used that $\tr\sigma=0$ and that $\tr\dot\sigma=0$, which follows from $\tr\sigma_t=0$ for all $t$. By Lemma~\ref{lem:lengthsecond} this is at least $-4(L_{b_0}\circ\gamma)''(0)$, which is the limit of $-4(L_{b_0}\circ\gamma_j)''(0)$. This contradicts the choice of $g_j$, $k_j$ and $q_j$.
\end{proof}
\space
\section{Local uniqueness for laminations and mixed data}\label{sec:laminations}

\subsection{A Lipschitz estimate for the metric}\label{sec:lip}
\begin{proposition}\label{prop:lipschitz}
Every $g_0\in\QF$ has a neighbourhood $U$ in $\QF$ such that $|m(g_1)-m(g_2)|\le C|g_1-g_2|$ for all $g_1,g_2\in U$, where the norm on the right side is taken in a chart.
\end{proposition}
\begin{proof}
Let $W$ and $\mathbf m_g$ be as in Lemma~\ref{lem:deformation}, where $W$ contains a neighbourhood of $N_{-1/2}(g_0)$, and let $g_1,g_2$ be close to $g_0$ and $d=|g_1-g_2|$. The metrics $\mathbf m_{g_1}$ and $\mathbf m_{g_2}$ agree near $\Sigma$, and their distance in the $C^1$ norm on $W$ is at most $C_1d$. The set $C(g_0)$ is contained in the interior of $N_{-1/2}(g_0)$. By Proposition~\ref{prop:continuity} and Lemma~\ref{lem:smooth} there is $\rho>0$, which does not depend on $g_1$ and $g_2$, such that the $\rho$-neighbourhood of $C(g_2)$ is contained in $N_{-1/2}(g_1)\subset W$, if $g_1,g_2$ are close enough to $g_0$.

Let $u=\sinh d_{g_2}(\cdot,C(g_2))$. By Lemma~\ref{lem:cone}(c) $\Hess u\ge ug_2$ outside $C(g_2)$ for the metric $g_2$, in the sense of barriers, and $|du|$ is bounded on $W$. So along a geodesic $a$ of $g_1$ in $W$ with unit speed that does not meet $\Sigma$ we have $(u\circ a)''\ge u\circ a-C_2d$ where $u\circ a>0$, in the sense of barriers, and $u\circ a$ has no maximum larger than $C_2d$ in the interior of an interval. For a geodesic in $\Sigma$ the same holds, since the metrics agree near $\Sigma$. We put $K=\{u\le C_2d\}$. For small $d$ this set is contained in $N_{-1/2}(g_1)$, which is convex for $g_1$ by Lemma~\ref{lem:position}. So every geodesic of $g_1$ with endpoints in $K$ is contained in $W$, and hence in $K$. This means that $K$ is convex for $g_1$, and $C(g_1)\subset K$.

Let $a$ be a simple closed curve in $S\setminus x$. We consider its geodesic on $\partial_\pm C(g_2)$ and push it along the normal rays to the boundary of $K$, where the arcs of the normal bundle over the bending locus are inserted. With $\sinh\rho'=C_2d$ the length of the resulting curve for $g_2$ is at most $\cosh\rho'\,L_a(m_\pm(g_2))+\sinh\rho'\,i(a,\beta_\pm(g_2))$. For $g_1$ this length changes at most by the factor $1+C_1d$. The curve lies on $\partial K$, hence not in the interior of $C(g_1)$, and it does not meet $\Sigma$. Its image under the nearest point retraction to $C(g_1)$ for $g_1$ is a curve in the regular part of the corresponding component of $\partial C(g_1)$, and by Lemma~\ref{lem:cone}(c), applied to $g_1$ and to $g_2$, it is homotopic to $a$ in $S\setminus x$. Since $\beta$ is continuous, the numbers $i(a,\beta_\pm(g_2))$ are bounded, and
\[
L_a(m_\pm(g_1))\le L_a(m_\pm(g_2))+C_ad .
\]
Exchanging $g_1$ and $g_2$ we get $|L_a(m_\pm(g_1))-L_a(m_\pm(g_2))|\le C_ad$. By Lemma~\ref{lem:cone}(b) finitely many of the functions $L_a$ define an injective immersion of $\T$, and as $m$ is continuous, the proposition follows.
\end{proof}

\subsection{Local injectivity}\label{sec:localinj}
\begin{proposition}\label{prop:localinj}
Let $g_0\in\QF\setminus\F$. There is a neighbourhood $U$ of $g_0$ such that $g_1=g_2$ for all $g_1,g_2\in U$ that satisfy one of the following conditions: $\beta(g_1)=\beta(g_2)$, or $m_-(g_1)=m_-(g_2)$ and $\beta_+(g_1)=\beta_+(g_2)$, or $m_+(g_1)=m_+(g_2)$ and $\beta_-(g_1)=\beta_-(g_2)$.
\end{proposition}
\begin{proof}
Let $\mathcal K$ be a compact neighbourhood of $g_0$ in $\QF\setminus\F$ that is a closed ball in a chart, let $c_0$ be the constant of Lemma~\ref{lem:norm} for $\mathcal K$ and the Euclidean norm of this chart, and let $C$ be the constant of Proposition~\ref{prop:lipschitz}, where we suppose that this proposition holds on $\mathcal K$. We fix $\eta>0$ with $\eta C^2<\frac14c_0$ and take $U_\eta$ and $k_\eta$ from Proposition~\ref{prop:hessian}. Since $m$ is a homeomorphism, there is a closed ball $\mathcal B$ around $m(g_0)$ in $\T\times\T$ such that $m^{-1}(\mathcal B)$ is contained in the interior of $U_\eta$. By Corollary~\ref{cor:Jk} $J_k(\mathcal B)\subset U_\eta$ if $k$ is close to $-1$.

For $b\in\ML\times\ML$ let $e(b)$ be the maximum of $|(L_{b_0}\circ\gamma)''(t)-(L_b\circ\gamma)''(t)|$ over all lines $\gamma$ with $|\dot\gamma|=1$ and all $t$ with $\gamma(t)\in\mathcal B$. By Lemma~\ref{lem:lengths} $e(b)\to0$ for $b\to b_0=\beta(g_0)$. Let $U\subset\mathcal K$ be a neighbourhood of $g_0$ such that $m(U)$ is contained in the interior of $\mathcal B$ and $4e(\beta(g))C^2<\frac14c_0$ for all $g\in U$.

Let $g_1,g_2\in U$ satisfy one of the conditions, and let $b_i=\beta(g_i)$. For $k$ close to $-1$ the points $\I_k(g_1)$ and $\I_k(g_2)$ lie in $\mathcal B$. Let $\gamma_k\colon[0,1]\to\mathcal B$ be the line from $\I_k(g_1)$ to $\I_k(g_2)$ and $\gamma$ the line from $m(g_1)$ to $m(g_2)$. The path $J_k\circ\gamma_k$ is contained in $U_\eta\subset\mathcal K$ and joins $g_1$ to $g_2$, so that $\int_0^1|(J_k\circ\gamma_k)'|^2dt\ge|g_1-g_2|^2$. We integrate~\eqref{eq:hessian} along $\gamma_k$ and obtain
\[
8\bigl[(V_k^*\circ\gamma_k)'\bigr]_0^1\ge c_0|g_1-g_2|^2-4\bigl[(L_{b_0}\circ\gamma_k)'\bigr]_0^1-\eta|\dot\gamma_k|^2 .
\]
For $k\to-1$ we have $\dot\gamma_k\to\dot\gamma=m(g_2)-m(g_1)$, and by Corollary~\ref{cor:first}, applied to $g_1$ at $t=0$ and to $g_2$ at $t=1$,
\begin{equation}\label{eq:integrated}
-4\bigl(dL_{b_2}(\dot\gamma)|_{\gamma(1)}-dL_{b_1}(\dot\gamma)|_{\gamma(0)}\bigr)\ge c_0|g_1-g_2|^2-4\bigl[(L_{b_0}\circ\gamma)'\bigr]_0^1-\eta|m(g_1)-m(g_2)|^2 .
\end{equation}
The functions $L_{b_i}$ are sums over the two sides. If $m_-(g_1)=m_-(g_2)$, then the component of $\dot\gamma$ on the first factor of $\T\times\T$ is zero and does not contribute to any of the derivatives. So in all three cases we may replace $b_1$ and $b_2$ on the left side of~\eqref{eq:integrated} by the same lamination $b$, whose components are $\beta_\pm(g_1)$, and the left side is equal to $-4[(L_b\circ\gamma)']_0^1$. Hence
\[
c_0|g_1-g_2|^2\le4\int_0^1\bigl((L_{b_0}-L_b)\circ\gamma\bigr)''dt+\eta|m(g_1)-m(g_2)|^2\le\bigl(4e(b)+\eta\bigr)C^2|g_1-g_2|^2\le\tfrac12c_0|g_1-g_2|^2,
\]
and $g_1=g_2$.
\end{proof}
\space
\section{Convex cores with unbounded boundary metric}\label{sec:squeeze}

In this section we study sequences $g_j\in\QF_{\theta_j}\setminus\F$ with $\theta_j\to\theta$ in $(0,\pi)^n$ for which the metric on one side of the convex core is not bounded, while the bending laminations are bounded. We show that then the lifted core is locally close to a totally geodesic surface, and draw conclusions on the bending laminations. For genus at least two the same situation is studied in~\cite[Sec.~3.4]{LS14}, and the use of short arcs in annuli of bounded area is taken from~\cite[Claim~3.5]{LS14}.

We may assume that $\theta_j\in\Theta$ for a compact set $\Theta$ and use the notation of Section~\ref{sec:core}. Let $X_j$ be the space $X$ for $g_j$, let $\tilde C_j=\tilde C(g_j)\subset X_j$ and $\tilde S_{\pm,j}=\tilde S_\pm(g_j)$, and let $\bar\beta_{\pm,j}$ be the lifts of $\beta_\pm(g_j)$ to $\bar S$. The group $\Gamma=\pi_1(\bar S)$ acts on $X_j$, and it is identified with the group of deck transformations of $\tilde S_{\pm,j}$ by the markings. Distances on $\tilde S_{\pm,j}$ are always measured with the path metric, which is denoted by $d_{\pm}$, and $d$ is the distance in $X_j$. For a path $a$ that is transverse to $\bar\beta_{\pm,j}$ we denote its transverse measure by $i(a,\bar\beta_{\pm,j})$. If $a$ is a geodesic for the path metric, then this is an upper bound for the total turning of $a$ as a curve in $X_j$.

\subsection{Shortcuts}\label{sec:shortcut}
\begin{lemma}\label{lem:shortcut}
Let $a$ be a simple closed curve in $S\setminus x$, neither contractible nor peripheral, such that $L_a(m_+(g_j))\to\infty$ and such that $i(a,\beta_\pm(g_j))$ are bounded. Let $\tilde a_j$ be a lift of the closed geodesic for $m_+(g_j)$ in the class of $a$ to $\tilde S_{+,j}$. After passing to a subsequence there are points $p_j\in\tilde a_j$ and $q_j\in\tilde S_{+,j}\cup\tilde S_{-,j}$ with $d(p_j,q_j)\to0$, and either $q_j\in\tilde S_{-,j}$ for all $j$, or $q_j\in\tilde a_j$ for all $j$ and $d_+(p_j,q_j)\to\infty$.
\end{lemma}
\begin{proof}
Let $\Delta\in\Gamma$ generate the stabilizer of $\tilde a_j$; it does not depend on $j$. Let $a_{\pm,j}$ be the closed geodesics for the path metrics in $\tilde S_{\pm,j}/\langle\Delta\rangle$, where $a_{+,j}$ is the image of $\tilde a_j$, and let $\ell_j$ be the length of $a_{+,j}$. Their transverse measures are bounded by a constant $C_1$. We replace $a_{\pm,j}$ by inscribed geodesic polygons in $X_j/\langle\Delta\rangle$ that are $\frac1j$-close to them, have almost the same length on every piece and total turning at most $C_1+1$. We keep the notation. The polygons are homotopic, and they bound an annulus $\mathcal R_j\to X_j/\langle\Delta\rangle$ that is composed of finitely many triangles, each of which is a union of geodesic segments from a vertex to the points of the opposite side. With the induced metric these triangles have curvature at most $-1$, and the total angle at interior vertices can be made at least $2\pi$; see~\cite[Lemma~3.2 and Claim~3.3]{LS14}, where the genus is not used. We regard $\mathcal R_j$ as an annulus with this metric. By the formula of Gauss and Bonnet its area is at most the total turning of its boundary, hence at most $C_2=2C_1+2$.

We divide $a_{+,j}$ into pieces of equal length between $\frac12\ell_j^{1/2}$ and $\ell_j^{1/2}$. One of them, called $s_j$, has transverse measure at most $C_1\ell_j^{-1/2}$, since there are at least $\ell_j^{1/2}$ pieces. So its length $|s_j|$ tends to infinity and its turning tends to zero. Let $t_j$ be the geodesic of $X_j$ with the same endpoints. By comparison with the hyperbolic plane every point of $s_j$ has distance $o(1)$ from $t_j$, and the lengths of $s_j$ and $t_j$ differ by $o(1)$. We may assume that $s_j$ has been replaced by $t_j$ in the boundary of $\mathcal R_j$. The bound for the area remains true with another constant $C_2$.

Let $\eta_j=6C_2/|t_j|$, and let $t_j'$ be the middle third of $t_j$. We consider the geodesics in $\mathcal R_j$ that start orthogonally at the points of $t_j'$, up to the length $\eta_j$. If they were disjoint and did not meet $\partial\mathcal R_j$ again, then they would fill a region of area at least $\frac13|t_j|\eta_j=2C_2$, because the curvature is at most $-1$. So one of the following cases occurs.

In the first case one of the geodesics ends on $a_{-,j}$. In the second case one of them ends on $a_{+,j}$, or two of them meet, or one of them meets itself. In the second case we obtain a path of length at most $2\eta_j$ in $\mathcal R_j$ between two points $p',q'$ of $a_{+,j}$, where $p'\in t_j'$ and $q'=p'$ is possible if one geodesic meets itself; in this case the path is a loop. It does not bound a disc in $\mathcal R_j$ together with a part of $t_j$, because a disc with curvature at most $-1$ that is bounded by a geodesic segment and by one or two geodesic segments orthogonal to it does not exist by the formula of Gauss and Bonnet. So the part of $\tilde a_j$ between the corresponding lifts of $p'$ and $q'$ leaves the lift of $t_j$, or it is not contained in one lift, and its length is at least $\frac13|t_j|-o(1)$. Going back from the polygons to $\tilde a_j$ and $\tilde S_{-,j}$ we obtain points $p_j$ and $q_j$ as in the statement. In the second case $d_+(p_j,q_j)$ is the length of the part of $\tilde a_j$ between them, since $\tilde a_j$ is a geodesic for the path metric, whose universal covering is a $\mathrm{CAT}(-1)$ space.
\end{proof}

\subsection{Flatness}\label{sec:flatness}
\begin{lemma}\label{lem:flat}
Let $p_j\in\tilde S_{+,j}$ and $q_j\in\partial\tilde C_j$ with $d(p_j,q_j)\to0$, and suppose that the distance of $p_j$ from the singular lines on $\tilde S_{+,j}$ is at least $\rho_0$, and that either $q_j\in\tilde S_{-,j}$ for all $j$, or $q_j\in\tilde S_{+,j}$ for all $j$ and $d_+(p_j,q_j)\to\infty$. After passing to a subsequence the pointed spaces $(X_j,p_j)$ converge to a pointed space $(X_\infty,p_\infty)$ of the same kind, and the sets $\tilde C_j$ converge to a complete totally geodesic surface $E\subset X_\infty$ without boundary, which is orthogonal to all singular lines that it meets. The convergence is uniform on the balls of radius $R$ around $p_j$ for every fixed $R$. For every $R$ and large $j$ the intersection of $\partial\tilde C_j$ with the ball of radius $R$ around $p_j$ is contained in two discs, called \emph{sheets}, one of which contains $p_j$ and the other one $q_j$. Each of them converges to the corresponding part of $E$ together with its path metric, and the outer normal vectors converge to the two opposite unit normal fields of $E$. The measures of the discs of radius $R$ around $p_j$ and $q_j$ in $\partial\tilde C_j$ with respect to the product of the transverse measure and the length along the leaves tend to zero, and so do the transverse measures of all geodesic arcs of length at most $R$ in $\partial\tilde C_j$ that start at $p_j$ or $q_j$.
\end{lemma}
\begin{proof}
\emph{The limit space.} The space $X_j$ is simply connected and $\mathrm{CAT}(-1)$, and by Lemma~\ref{lem:tubes} its singular lines have mutual distances at least $2\eps_1$. Their angles are $k_i\theta_{j,i}$. So the balls of a fixed radius around $p_j$ converge for a subsequence, in the bilipschitz sense and smoothly on compact sets of regular points, to balls in a space $X_\infty$ with the same properties. We may assume that $\tilde C_j$ converges on these balls to a closed convex set $C_\infty$. By Lemma~\ref{lem:lambdadistance} the point $p_\infty$ has distance at least $\rho_1$ from the singular lines.

The set $\tilde C_j$ is invariant under $\hat\Gamma$, and hence $C_\infty$ is invariant under the rotations about the singular lines of $X_\infty$ by the angles $\theta_i<\pi$.

\emph{$C_\infty$ has no interior points.} Suppose that it has interior points. We first show that then there are interior points arbitrarily close to $p_\infty$. Let $z$ be a point of the closure of the interior of $C_\infty$ that is nearest to $p_\infty$, and suppose that $z\ne p_\infty$. If $z$ is a regular point, let $z'\neq z$ be a point of the segment from $z$ to $p_\infty$ close to $z$, and let $\mathcal B$ be a small ball of interior points close to $z$. The union of the segments from $z'$ to the points of $\mathcal B$ is contained in $C_\infty$, and it has interior points arbitrarily close to $z'$, which contradicts the choice of $z$. Let $z$ be a point of a singular line $l$. If the segment from $z$ to $p_\infty$ is not contained in $l$ near $z$, then we rotate $\mathcal B$ about $l$ by a multiple of $\theta_i$ such that the half-plane bounded by $l$ through the centre of $\mathcal B$ and the one through $z'$ make an angle smaller than $\pi$. The segments from $z'$ to the points of a smaller ball in $\mathcal B$ do not meet $l$, and the argument is the same. If the segment is contained in $l$ near $z$, no rotation is needed. So there is an interior point $o$ near $p_\infty$ such that the ball around $p_\infty$ that contains $o$ is regular. The projection from $o$ shows that near $p_\infty$ the surfaces $\partial\tilde C_j$ are graphs of uniformly Lipschitz functions over a fixed surface. So $p_j$ and $q_j$, which both converge to $p_\infty$, are joined by paths in $\partial\tilde C_j$ whose length tends to zero. This contradicts the assumptions on $q_j$.

\emph{$C_\infty$ is not contained in a geodesic.} The disc of radius $\rho_1$ around $p_j$ for the path metric of $\tilde S_{+,j}$ is contained in $\partial(\tilde C_j\cap B_{\rho_1}(p_j))$, and its area is at least that of a disc of the same radius in the hyperbolic plane. If $C_\infty$ were contained in a geodesic near $p_\infty$, then these areas would tend to zero, because the area of the boundary of a convex set is monotone. So $C_\infty$ has dimension two near $p_\infty$. It also has dimension two near each of its other points, by the argument above with two-dimensional pieces in place of balls.

\emph{Position with respect to the singular lines.} So $C_\infty$ is a convex set of dimension two. Let $l$ be a singular line of $X_\infty$ that meets $C_\infty$. The set $C_\infty$ is invariant under the rotation about $l$ by the angle $\theta_i<\pi$. If $C_\infty$ contained a segment of $l$, then it would be this segment near $l$ or contain several half-discs that are bounded by it, and it would have interior points or dimension one near $l$, which is not possible for a connected convex set of dimension two. So $C_\infty$ meets $l$ in one point $p$, contains a point $q\neq p$ near it and the images of $q$ under the rotations, and by convexity it contains a neighbourhood of $p$ in a totally geodesic disc. The disc is invariant under the rotation, and it is orthogonal to $l$. Thus $C_\infty$ is contained in a totally geodesic surface $E$ that is orthogonal to the singular lines it meets, and $C_\infty$ contains a neighbourhood in $E$ of every such point.

\emph{$C_\infty$ has no boundary in $E$.} Suppose that the boundary of $C_\infty$ relative to $E$ is not empty, and let $e$ be a boundary point with the smallest distance $\varrho\ge0$ from $p_\infty$. The point $e$ does not lie on a singular line. We show that the segment from $p_\infty$ to $e$ does not meet the singular lines either. Suppose that it passes through a point $p$ of a singular line $l$. We rotate the part of the segment from $p$ to $e$ about $l$ by multiples of $\theta_i$. The end points $e'$ of these segments are boundary points of $C_\infty$. The directions at $p$ in $E$ that make an angle smaller than $\pi$ with the direction to $p_\infty$ form a sector of angle $2\pi$, and since $\theta_i<\pi$, one of the rotated segments has its direction in this sector. For this one $d(p_\infty,e')<d(p_\infty,p)+d(p,e)=\varrho$, a contradiction.

Let $\delta>0$ be small. In the regular neighbourhood of the segment from $p_\infty$ to $e$ consider the curve that starts at the point at distance $\delta$ from $p_\infty$ on one side of $E$, follows the segment at the distance $\delta$ until it has passed $e$, goes around $e$ at the distance $\delta$ and returns on the other side of $E$. Its distance from $C_\infty$ is at least $\frac\delta2$, its length is at most $2\varrho+10\delta$, and for large $j$ it lies outside $\tilde C_j$. The nearest point retraction to $\tilde C_j$ maps it to a path in $\partial\tilde C_j$ of length at most $2\varrho+11\delta$. Its endpoints are, for large $j$, at distance at most $3\delta$ from $p_\infty$. If $\varrho>0$, then $\partial\tilde C_j$ consists near $p_\infty$ of two graphs over a disc in $E$, and the endpoints lie on different graphs. If $\varrho=0$, then $\partial\tilde C_j$ is connected near $p_\infty$, and the endpoints can be joined to every point of $\partial\tilde C_j$ near $p_\infty$ by paths of length at most $20\delta$, which are obtained in the same way by projection of paths outside $\tilde C_j$. In both cases $p_j$ and $q_j$ can be joined in $\partial\tilde C_j$ by a path whose length is bounded by $2\varrho+50\delta$. This contradicts the assumptions on $q_j$. So $C_\infty=E$, and $E$ is complete.

\emph{The sheets.} Let $R>0$. For large $j$ the set $\tilde C_j$ is contained in a neighbourhood of $E$ on the ball of radius $R+1$, whose size tends to zero, and it contains points close to every point of $E$ in this ball. By convexity its boundary there consists of two graphs over $E$, and the slopes of the support planes tend to zero on the ball of radius $R$. Near a point in which $E$ meets a singular line this is the estimate for the slopes in the proof of Proposition~\ref{prop:shape}, applied in a sector of angle $\theta_i$. So the path metrics of the two graphs converge to that of $E$. If $p_j$ and $q_j$ belonged to the same graph, then their distance on $\partial\tilde C_j$ would tend to zero. Hence they belong to different ones. The two outer normal vectors converge to opposite normal vectors of $E$. The last statement follows from the slopes as in the proof of Proposition~\ref{prop:shape}: the integral of the mean curvature over a disc in one of the graphs is bounded by twice the flux of the gradient of $\sinh d(\cdot,E)$, with a sign on the two sides of $E$, through its boundary plus the integral of this function, and both tend to zero. A geodesic arc of length at most $R$ that starts at $p_j$ is crossed by a leaf at most once, and the leaf has a length of at least two in the disc of radius $R+1$ around $p_j$. So the transverse measure of the arc is at most the measure of this disc.
\end{proof}

All statements in Lemma~\ref{lem:flat} concern balls of a fixed radius around $p_j$. Nothing is claimed on the other parts of $\tilde S_{\pm,j}$.

\subsection{Two sheets on the same side}\label{sec:sameside}
\begin{proposition}\label{prop:sameside}
Let $a$ be as in Lemma~\ref{lem:shortcut}, and suppose that the points $q_j$ of this lemma belong to $\tilde S_{+,j}$. If $\beta_+(g_j)\to b$ in $\ML$, then $b$ has a closed leaf of weight at least $\pi$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:cone}(a) the points $p_j\in\tilde a_j$ satisfy the assumption on the distance from the singular lines in Lemma~\ref{lem:flat}. Let $E$ be the limit surface, and let the sheets that contain $p_j$ and $q_j$ be called the $p$-sheet and the $q$-sheet. Both belong to $\tilde S_{+,j}$, since they are connected. We omit the sign and write $\tilde S_j=\tilde S_{+,j}$, $\bar\beta_j=\bar\beta_{+,j}$, and $d_S$ for the distance on $\tilde S_j$. We have $d_S(p_j,q_j)\to\infty$. The surface $E$ does not meet the singular lines. Indeed, a singular line that crosses $E$ would meet both sheets, but every singular line meets $\tilde S_j$ in exactly one point by Proposition~\ref{prop:P0}. So $E$ is a hyperbolic plane, and for every $R$ the discs of radius $R$ around $p_j$ and $q_j$ in $\tilde S_j$ are smooth hyperbolic discs for large $j$.

We use the following remark several times. If $w\in\Gamma$ and $d_S(p_j,wp_j)\le R$ for a fixed $R$, then $wp_j$ lies on the $p$-sheet, $d(wp_j,wq_j)\to0$ and $d_S(wp_j,wq_j)\to\infty$. So $wq_j$ lies on the $q$-sheet, and $d_S(q_j,wq_j)-d_S(p_j,wp_j)\to0$. The element $w$ may depend on $j$.

\emph{Step 1. An axis at bounded distance is impossible.} Let $w_j\in\Gamma$, let $A_j\subset\tilde S_j$ be its axis and $l_j>0$ its translation length on $\tilde S_j$. We claim that the following three conditions cannot hold together, with a constant $C$: $d_S(p_j,A_j)\le C$, $d_S(q_j,A_j)\le C$ and $l_j\le C$. Suppose that they hold. Let $R>2C$. The arc of $A_j$ of length $R$ around the point next to $p_j$ lies on the $p$-sheet, and by Lemma~\ref{lem:flat} it converges to a geodesic arc of $E$. So $d(q,q')\ge d_S(q,q')-o(1)$ for the points $q,q'$ of this arc. Since $l_j\le C$, every arc of $A_j$ of length $\frac R2$ is contained in the image of this arc under a power of $w_j$. So $A_j$ is a local quasigeodesic of $X_j$ on arcs of length $\frac R2$ with constants that tend to the optimal ones for $j\to\infty$. For large $R$ and $j$ it is a quasigeodesic of the $\mathrm{CAT}(-1)$ space $X_j$, and $d(q,q')\ge\frac12d_S(q,q')-1$ for all $q,q'\in A_j$. If $q$ and $q'$ are the points of $A_j$ next to $p_j$ and $q_j$, then $d(q,q')\le2C+1$, and $d_S(q,q')\le4C+4$. So $d_S(p_j,q_j)$ is bounded, a contradiction.

\emph{Step 2. The point $p_j$ lies in a thin part.} Suppose that the injectivity radius of $\bar S$ with the metric $\bar m_+(g_j)$ at the image of $p_j$ is bounded from below for a subsequence. The pointed surfaces converge to a complete hyperbolic surface of finite area, whose universal covering is $E$, since the discs around $p_j$ converge to those in $E$. A surface of this kind contains a closed geodesic. So there are $w_j\in\Gamma$ whose axes have bounded distance from $p_j$ and whose translation lengths $l_j$ are bounded and bounded from below. By the remark $d_S(q_j,w_jq_j)$ is bounded, and since $l_j$ is bounded from below and $\tilde S_j$ is a $\mathrm{CAT}(-1)$ space, $d_S(q_j,A_j)$ is bounded. This contradicts Step~1. Hence the injectivity radius at $p_j$ tends to zero. The disc of radius one around $p_j$ does not contain cone points, and by the description of thin parts of hyperbolic surfaces $p_j$ lies in a tube $\mathcal T_j$ around a simple closed geodesic of $\bar S$. Here we use that cone points of $\bar S$ have distance at least $2\rho_0$, so that a disc of a fixed radius in which the injectivity radius is small contains no cone point and the tube is the quotient of a neighbourhood of a geodesic in the hyperbolic plane. Let $c_j\in\Gamma$ be the generator of the group of the lift of $\mathcal T_j$ that contains $p_j$, $A_j$ its axis on $\tilde S_j$ and $l_j$ its translation length. Then $d_S(p_j,c_jp_j)\to0$, and
\begin{equation}\label{eq:tube}
\sinh\tfrac12d_S(p,c_jp)=\sinh\tfrac{l_j}2\cosh d_S(p,A_j)
\end{equation}
for the points $p$ of the lifted tube. The same holds for $q_j$, because the injectivity radius at $q_j$ also tends to zero by the remark and $c_j$ moves $q_j$ by a small distance.

\emph{Step 3. The motion of $c_j$ near $E$.} The ball of radius $\rho_1$ around $p_j$ in $X_j$ is regular. The isometry $c_j$ moves the points of the $p$-sheet at distance at most $\frac12\rho_1$ from $p_j$ by at most $C\delta_j$ with $\delta_j=d_S(p_j,c_jp_j)$, by~\eqref{eq:tube}. So on a smaller ball it is the restriction of $\exp(\delta_j\xi_j)$ with a Killing field $\xi_j$ of $\HH^3$ that is bounded on this ball, uniformly in $j$. After passing to a subsequence $\xi_j$ converges to a Killing field $\xi\ne0$ near $p_\infty$. As $c_j$ preserves $\tilde S_j$ and maps the $p$-sheet to itself near $p_j$, the field $\xi$ is tangential to $E$ along $E$. The support planes of both sheets make angles with $E$ that tend to zero. So for points $z$ of the $p$-sheet or the $q$-sheet near $p_\infty$ the quotient of $d_S(z,c_jz)$ and $d(z,c_jz)$ tends to one, uniformly, and $\delta_j^{-1}d_S(z,c_jz)$ converges uniformly to $|\xi|$. These are statements on quotients: the errors are small compared with $\delta_j$. By~\eqref{eq:tube} the gradient of $\log d_S(p,c_jp)$ has the length $\tanh d_S(p,A_j)+o(1)$. So $\tanh d_S(p_j,A_j)$ and $\tanh d_S(q_j,A_j)$ have the same limit. If it is smaller than one, then $d_S(p_j,A_j)$ and $d_S(q_j,A_j)$ are bounded, and $l_j\to0$, which contradicts Step~1. So both distances tend to infinity. The gradient of $|\xi|$ at $p_\infty$ is not zero, and $-\nabla\log|\xi|$ is the limit of the unit vectors at $p_j$ and also at $q_j$ in the direction of $A_j$.

\emph{Step 4. The points $p_j$ and $q_j$ lie on different sides of $A_j$.} Suppose that they lie on the same side. By Step~3 the quotient of $d_S(q_j,c_jq_j)$ and $d_S(p_j,c_jp_j)$ tends to one, and by~\eqref{eq:tube} $d_S(q_j,A_j)-d_S(p_j,A_j)\to0$. So there is a power $w_j=c_j^{m_j}$ with $d_S(w_jp_j,q_j)\to0$, since the points $c_j^mp_j$, $m\in\Z$, follow each other at the distance $\delta_j\to0$ on a curve at constant distance from $A_j$. The isometry $w_j$ of $X_j$ preserves the orientation and $\tilde C_j$. It maps the $p$-sheet near $p_j$ to the $q$-sheet near $q_j$, and therefore the outer normal vectors of the $p$-sheet to those of the $q$-sheet. Let $\nu$ be the limit of the outer normal vectors of the $p$-sheet; then those of the $q$-sheet converge to $-\nu$. The derivative of $w_j$ at $p_j$ converges, for a subsequence, to an isometry of the tangent space $T_{p_\infty}X_\infty$ that maps $\nu$ to $-\nu$. Since $w_j$ commutes with $c_j$, its derivative maps $\xi_j(p_j)$ to $\xi_j(w_jp_j)$, and both vectors converge to $\xi(p_\infty)$, because $d(w_jp_j,p_j)\to0$. So the limit maps $\xi(p_\infty)$ to itself, and it maps the direction from $p_j$ to $A_j$ on $\tilde S_j$ to the direction from $w_jp_j$ to $A_j$, and hence it maps $-\nabla\log|\xi|$ to itself. The vectors $\xi$ and $\nabla|\xi|$ at $p_\infty$ are orthogonal and span $T_{p_\infty}E$. So the limit isometry is the identity on $T_{p_\infty}E$ and maps $\nu$ to $-\nu$. This contradicts the fact that it preserves the orientation.

\emph{Step 5. The bending between the sheets.} Let $\delta_j=d_S(p_j,c_jp_j)$ as before. We define $\kappa_j$ as the arc of $\tilde a_j$ from $p_j$ to $q_j$. It is a geodesic of $\tilde S_j$, since $q_j\in\tilde a_j$ by Lemma~\ref{lem:shortcut}. We claim that
\begin{equation}\label{eq:pi}
i(\kappa_j,\bar\beta_j)\ge\pi-\eps_j\qquad\text{with }\eps_j\to0 .
\end{equation}
Let $q_j'$ be the point of the $q$-sheet that lies on the geodesic of $X_j$ through $p_j$ in the direction of the normal of the $p$-sheet, and let $\kappa_j'$ be the geodesic of $\tilde S_j$ from $p_j$ to $q_j'$. The path $\kappa_j'$ and the segment from $q_j'$ to $p_j$ in $X_j$ form a closed curve. It bounds a disc with curvature at most $-1$, composed of geodesic triangles as in the proof of Lemma~\ref{lem:shortcut}, after an approximation of $\kappa_j'$ by polygons. Its exterior angles at $p_j$ and $q_j'$ are at most $\frac\pi2+o(1)$. Indeed, the angles of the disc are not smaller than the angles in $X_j$ between the sides, and these converge to $\frac\pi2$, since the angles of the support planes with $E$ tend to zero and the direction of the segment converges to the normal of $E$. By the formula of Gauss and Bonnet the turning of $\kappa_j'$ is at least $\pi-\eps_j'$ with $\eps_j'\to0$, and $i(\kappa_j',\bar\beta_j)\ge\pi-\eps_j'$. A leaf that crosses the geodesic $\kappa_j'$ meets it only once and separates $p_j$ from $q_j'$ on $\tilde S_j$. So it meets $\kappa_j$ or the shortest path from $q_j$ to $q_j'$. The length of this path tends to zero, and by the last statement of Lemma~\ref{lem:flat} its transverse measure $\eps_j''$ tends to zero, too. This proves~\eqref{eq:pi} with $\eps_j=\eps_j'+\eps_j''$.

The distance $d_S(q_j,q_j')$ tends to zero, but we do not know that it is small compared with $\delta_j$. So the numbers of turns of $\kappa_j$ and $\kappa_j'$ around the tube may differ by an unbounded amount. In the following steps we count turns only on $\kappa_j$, which is a part of the fixed geodesic $\tilde a_j$, and $\kappa_j'$ is not used any more. By Step~4 $\kappa_j$ crosses $A_j$.

\emph{Step 6. The leaves in the tube.} Let $\tilde\lambda_j^p$ and $\tilde\lambda_j^q$ be the broken geodesics on $\tilde S_j$ whose vertices are the points $c_j^mp_j$ and $c_j^mq_j$, $m\in\Z$, respectively, and let $\lambda_j^p$ and $\lambda_j^q$ be their images in $\mathcal T_j$. These are loops of the lengths $\delta_j$ and $d_S(q_j,c_jq_j)$, which tend to zero, and by the last statement of Lemma~\ref{lem:flat}, applied to one side of each of the broken geodesics, the transverse measures of the two loops tend to zero. Let $\hat\eps_j$ be their sum. By Step~4 the vertices of $\tilde\lambda_j^p$ and $\tilde\lambda_j^q$ lie on two curves at constant distance from $A_j$ on different sides. So the closed region between the two broken geodesics is convex. It contains $A_j$ and $\kappa_j$, and its quotient is an annulus $\mathcal A_j\subset\mathcal T_j$. The leaves of $\bar\beta_j$ are simple and disjoint. Those that meet $\mathcal A_j$ are of the following kinds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item the image $\bar A_j$ of $A_j$ itself, with a weight $\varpi_j\ge0$;
\item strands that cross $\mathcal A_j$ from one boundary curve to the other. Their total mass $\mu_j$ is the transverse measure of $\bar A_j$, and $\mu_j\le\hat\eps_j$, since they cross $\lambda_j^p$;
\item strands that enter and leave $\mathcal A_j$ through the same boundary curve. Their total mass is at most $\hat\eps_j$.
\end{enumerate}
We count the intersection points of these leaves with the image of $\kappa_j$ in $\mathcal A_j$. For a strand with the lift $\mathsf l$ this is the number of the $m\in\Z$ for which $c_j^m\mathsf l$ meets $\kappa_j$, that is, separates $p_j$ from $q_j$. If the strand is of the third kind, then the lifts $c_j^m\mathsf l$ bound disjoint half-planes that do not contain $A_j$, and at most two of them contain $p_j$ or $q_j$. So there are at most two intersection points. If the strand is of the second kind, then the lines $c_j^m\mathsf l$ are ordered along $A_j$, and the number is determined up to an error of one by the positions of $p_j$ and $q_j$ with respect to them. For two disjoint strands of the second kind these numbers differ at most by two, since between two lines $c_j^m\mathsf l$ and $c_j^{m+1}\mathsf l$ there is exactly one of the lifts $c_j^{m'}\mathsf l'$ of the other strand. Let $T_j$ be the largest of these numbers, and $T_j=0$ if there are no strands of the second kind. From~\eqref{eq:pi} we get
\begin{equation}\label{eq:wT}
\varpi_j+T_j\mu_j\ge\pi-\eps_j-2\hat\eps_j .
\end{equation}
Here $T_j$ may be unbounded, and $\mu_j\to0$.

\emph{Step 7. The classes $c_j$.} We describe the numbers of turns topologically. Consider the universal covering of $\bar S$, its circle at infinity and an axis of $c_j$. The two components of the complement of the endpoints of the axis in the circle are identified with $\R$ such that $c_j$ acts as $u\mapsto u+1$ on both of them. A geodesic $\mathsf l$ that crosses the axis has one endpoint $u_\mathsf l$ in the first and one endpoint $v_\mathsf l$ in the second component. We put $\operatorname{tw}(\mathsf l)=u_\mathsf l-v_\mathsf l$. The geodesics $\mathsf l$ and $c_j^m\mathsf l'$ cross if and only if $u_\mathsf l-u_{\mathsf l'}-m$ and $v_\mathsf l-v_{\mathsf l'}-m$ have different signs. So the number $N(\mathsf l,\mathsf l')$ of the $m\in\Z$ for which they cross satisfies
\begin{equation}\label{eq:twist}
\bigl|N(\mathsf l,\mathsf l')-|\operatorname{tw}(\mathsf l)-\operatorname{tw}(\mathsf l')|\bigr|\le1 .
\end{equation}
This holds for the geodesics of every metric on $\bar S$, and $N(\mathsf l,\mathsf l')$ depends only on the endpoints at infinity.

Fix a hyperbolic metric $h_0$ on $\bar S$. Let $\bar a$ be the image of $\tilde a_j$ in $\bar S$, which is a closed curve whose class does not depend on $j$, and let $e$ be a simple closed curve in $\bar S$. Let $\tilde e$ be a lift of $e$ that crosses the axis of $c_j$. We claim that $N(\tilde a_j,\tilde e)\le C(e)$ with a constant that does not depend on $j$ and on the choice of the lift. Let $l_0(c_j)$, $l_0(\bar a)$, $l_0(e)$ be the lengths for $h_0$. If two different axes of a discrete group remain at distance at most one from each other along a segment, then the length of this segment is at most the sum of the two translation lengths and a constant that depends only on $h_0$. So the orthogonal projections of the lifts of $\bar a$ and $e$ to the axis of $c_j$ for $h_0$ have length at most $l_0(c_j)+l_0(\bar a)+C$ and $l_0(c_j)+l_0(e)+C$. If $\tilde a_j$ and $c_j^m\tilde e$ cross, then their projections meet. The number of these $m$ is at most $1+(2l_0(c_j)+l_0(\bar a)+l_0(e)+2C)/l_0(c_j)$, and $l_0(c_j)$ is bounded from below by the shortest length of $h_0$. This proves the claim.

Let $\mathsf l$ be the lift of a leaf of $\bar\beta_j$ that contains a strand of the second kind. As $\kappa_j\subset\tilde a_j$, the numbers of Step~6 give $N(\mathsf l,\tilde a_j)\ge T_j-2$. With~\eqref{eq:twist} it follows that
\begin{equation}\label{eq:turns}
N(\mathsf l,\tilde e)\ge T_j-C'(e)
\end{equation}
for every lift $\tilde e$ of $e$ that crosses the axis.

We now use the metric $\bar m_+(g_j)$ and compare with intersection points in $\bar S$. Let $\eps_0\in(0,2\rho_0)$ be a constant such that the tubes in which the injectivity radius is at most $\eps_0$ are embedded and disjoint for all $j$, and let $\mathcal T_j'$ be the tube around $\bar A_j$ that is the image of the convex set $\{z\in\tilde S_j:d_S(z,c_jz)\le\eps_0\}$. The boundary curves of this tube have a length of at least $c(\eps_0)>0$. The convex set does not contain a cone point $y$, since otherwise $y$ and $c_jy$ would be cone points at distance at most $\eps_0<2\rho_0$. By~\eqref{eq:tube} it is therefore the closed $r_j$-neighbourhood of $A_j$ with $\sinh\frac{\eps_0}2=\sinh\frac{l_j}2\cosh r_j$, and $r_j\to\infty$, because $l_j\to0$. A geodesic that crosses $A_j$ at an angle $\alpha$ leaves this set on each side along a ray. The distance from $A_j$ at the arc length $s$ from the crossing point is given by $\sinh d_S=\sin\alpha\sinh s$, and it follows that the angle $\psi$ of the ray with the exterior normal vector satisfies
\[
\cos^2\psi=1-\frac{\cos^2\alpha}{\cosh^2r_j}\ge\tanh^2r_j .
\]
Let $z$ be the initial point of the ray, $z_1$ another point of it and $z_2\ne z$ the projection of $z_1$ to the convex set. The triangle with the vertices $z,z_2,z_1$ has an angle of at least $\frac\pi2-\psi$ at $z$ and of at least $\frac\pi2$ at $z_2$. By comparison with the hyperbolic plane $\cosh d_S(z,z_2)\le1/\cos\psi\le\coth r_j$. So the projection of the ray has a diameter smaller than one for large $j$. Points of the boundary of the convex set are moved by $c_j^m$ at least by $c|m|$ as long as this is at most $4$, with a constant $c>0$ that depends only on $\eps_0$, by~\eqref{eq:tube} for $c_j^m$. If $\mathsf l$ and $c_j^m\tilde e$ cross outside this set, then the projections of two of their rays meet, and the number of these $m$ is bounded by a constant that depends only on $\eps_0$. So at least $T_j-C''(e)$ of the intersections in~\eqref{eq:turns} take place in the lift of $\mathcal T_j'$, and they give different intersection points of the leaf and of $e$ in the embedded tube $\mathcal T_j'$, on the strand of $e$ that is the image of $\tilde e$. Different crossings of $e$ with $\bar A_j$ belong to different strands of $e$ in $\mathcal T_j'$, and each of these strands meets $\bar A_j$ once. Hence
\begin{equation}\label{eq:ecount}
i(e,\bar\beta_j)\ge i(e,c_j)\bigl(\varpi_j+(T_j-C''(e))\mu_j\bigr)\ge i(e,c_j)\bigl(\pi-\eps_j-2\hat\eps_j-C''(e)\mu_j\bigr)
\end{equation}
by~\eqref{eq:wT}. For fixed $e$ the last bracket tends to $\pi$. The left side is bounded, because $\bar\beta_j$ converges to the lift $\bar b$ of $b$. So $i(e,c_j)$ is bounded for every simple closed curve $e$, and the classes $c_j$ belong to a finite set. Here only the free homotopy classes in $\bar S$ are concerned. We replace the elements $c_j$ of $\Gamma$ by conjugate ones, and $\tilde a_j$ by its image under the same element of $\Gamma$, such that for a subsequence $c_j=c$ does not depend on $j$. Up to powers of $c$ only finitely many lifts of $\bar a$ cross the axis of $c$. So we may also assume that $\tilde a_j$ does not depend on $j$.

\emph{Step 8. The atom.} We realize $\bar\beta_j$, $\bar b$, $\bar a$ and $c$ by geodesics for $h_0$. The geodesics $\bar a$ and $c$ are fixed. Let $t$ be a closed geodesic arc that crosses $c$ once at an interior point of $t$, and that meets $c$ nowhere else. We may assume that $t$ is contained in an embedded collar of $c$. Let $\mathsf l$ be the lift of a leaf of $\bar\beta_j$ that contains a strand of the second kind. By Step~7 it crosses the axis of $c$ and at least $T_j-2$ of the images of a fixed lift of $\bar a$ under powers of $c$. The projections of these images to the axis are translates of one segment by multiples of $l_0(c)$. So the projection of $\mathsf l$ to the axis has a length of at least $T_jl_0(c)-C$, where $C$ does not depend on $j$. The points of $\mathsf l$ whose distance from the axis is not smaller than a given positive number project to two segments whose length is bounded in terms of this number. Hence $\mathsf l$ crosses at least $T_j-C(t)$ of the images of a lift of $t$ under powers of $c$, and since these crossings are in an embedded collar, the strand crosses $t$ at least $T_j-C(t)$ times. The closed geodesic $c$ crosses $t$ once. With~\eqref{eq:wT}
\[
\bar\beta_j(t)\ge \varpi_j+(T_j-C(t))\mu_j\ge\pi-\eps_j-2\hat\eps_j-C(t)\mu_j ,
\]
and for a fixed arc $t$ the right side tends to $\pi$.
If the endpoints of $t$ do not lie on leaves of $\bar b$ with positive weight, then $\bar b(t)=\lim\bar\beta_j(t)\ge\pi$. This holds for arbitrarily short arcs $t$ around a point of $c$. So the transverse measure of $\bar b$ has an atom of mass at least $\pi$ at $c$, and $c$ is a closed leaf of $\bar b$ of weight at least $\pi$. Its image in $S$ is a closed leaf of $b$ with the same weight.
\end{proof}

\subsection{Laminations that fill the surface}\label{sec:fill}
\begin{lemma}\label{lem:fill}
Let $b^j=(b^j_-,b^j_+)\to b=(b_-,b_+)$ in $\ML\times\ML$, and let $c_j$ be closed curves in $S\setminus x$ that are neither contractible nor homotopic to a multiple of a puncture, such that $i(b^j_-,c_j)+i(b^j_+,c_j)\to0$. Then there is a curve $\ell$ with the following property: it is a simple closed curve that is neither contractible nor peripheral, or a leaf of a geodesic lamination with compact support, and it does not cross any leaf of $b_-$ and $b_+$. Conversely, if a curve $\ell$ with this property exists for a pair $b$, then $b$ does not fill $S$.
\end{lemma}
\begin{proof}
We realize all curves and laminations as geodesics for a complete hyperbolic metric of finite area on $S\setminus x$. Every closed geodesic meets a fixed compact set. If the lengths of the $c_j$ are bounded, we may assume that $c_j=c$ does not depend on $j$, and $i(b_\pm,c)=0$. If they are not bounded, we choose base points in the compact set, and a subsequence of the geodesics $c_j$ converges to a complete geodesic $a$, uniformly on compact subsets. It does not cross a leaf of $b_\pm$. Otherwise a short arc of $a$ would have a positive transverse measure for $b_\pm$, and nearby arcs of $c_j$ would have a transverse measure for $b^j_\pm$ that is bounded from below. In the first case we put $a=c$. If $a$ is a leaf of $b_-$ or $b_+$, we take $\ell=a$.

Otherwise $a$ lies in a component $W$ of the complement of the union of the supports of $b_-$ and $b_+$. If $W$ contains a simple closed curve that is neither contractible nor peripheral in $S\setminus x$, we take this curve as $\ell$. Suppose that there is no such curve. Then every closed curve in $W$ is contractible or a multiple of a puncture, and $W$ is a disc or a disc with one puncture. So $a$ is not closed. The part of $\partial W$ that consists of leaves or parts of leaves of $b_-$ and $b_+$ is formed by geodesics that meet at corners with exterior angles in $(0,\pi)$ or are asymptotic to each other in spikes. The area of $W$ is finite. By the formula of Gauss and Bonnet the sum of the exterior angles at the corners, plus $\pi$ for each spike, is finite. Suppose that there are infinitely many corners. Then their exterior angles tend to zero, and there are leaves of $b_-$ and $b_+$ that cross in a compact set at angles that tend to zero. A subsequence of them converges to a geodesic that is a leaf of the support of $b_-$ and of the support of $b_+$. It does not cross any leaf of $b_-$ and $b_+$, and we take it as $\ell$.

Suppose now that $W$ has finitely many corners and spikes. The universal covering $\widetilde W$ of $W$ is a convex subset of the hyperbolic plane, and the group of deck transformations is trivial or generated by a parabolic element. Let $\widehat W$ be the quotient of the closure of $\widetilde W$ by this group, that is, the completion of $W$ for its path metric. It has finite area and finitely many corners and spikes, and the complement of a suitable compact subset of $\widehat W$ consists of the ends of the spikes and of a neighbourhood of the puncture, if there is one. The image of a spike in $S\setminus x$ is contained in a compact set, and therefore we use $\widehat W$ and not the closure of $W$ in $S\setminus x$. We show that an end of $a$ goes to the puncture or leaves every compact subset of $\widehat W$. Suppose that an end of $a$ returns infinitely often to a compact subset of $\widehat W$. Then a lift of this end contains points $y_l$ that leave every bounded set and have bounded distance from the orbit of a point under the group. If the group is trivial, this is impossible. Otherwise the $y_l$ converge to the fixed point of the parabolic element, and the end goes to the puncture. The two ends of a lift of $a$ have different endpoints, and so not both ends of $a$ go to the puncture: for a suitable lift one of them ends at the fixed point of the parabolic element, and if the other one also went to the puncture, it would end at the same point. So one end of $a$ leaves every compact subset of $\widehat W$ without going to the puncture, and it is contained in a spike of $W$, that is, between two asymptotic leaves of $b_-$ or $b_+$. Its limit set contains a minimal component of $b_-$ or $b_+$. The leaves of this component are limits of $a$ and do not cross the leaves of $b_\pm$. We take one of them as $\ell$.

Conversely let $\ell$ be given for $b$. If $\ell$ is a closed curve, then $i(b_-,\ell)+i(b_+,\ell)=0$, and $b$ does not fill $S$. Otherwise we may replace $\ell$ by a leaf of a minimal component $\lambda$ in its closure. If $\lambda$ is a closed curve, we are in the first case. If not, then $\ell$ is recurrent. It does not cross the closed leaves of $b_\pm$ and is different from them, and so has a positive distance from a closed leaf at some point $p$. Let $t$ be a short arc through $p$ transverse to $\lambda$. If $b_\pm$ has no atom on $t$, the measure of small subarcs of $t$ around $p$ tends to zero. Long segments of $\ell$ that start at $p$ and return to $t$ close to $p$ with almost the same direction are closed by a small subarc of $t$. We obtain closed curves whose transverse measures for $b_\pm$ tend to zero and that are close to geodesics, so that they are neither contractible nor multiples of a puncture. So $b$ does not fill $S$.
\end{proof}

\subsection{Bounds for the metrics}\label{sec:boundsmetrics}
\begin{proposition}\label{prop:laminationbound}
Let $g_j\in\QF_{\theta_j}\setminus\F$ with $\theta_j\to\theta$ in $(0,\pi)^n$, and suppose that $\beta(g_j)\to b\in\U$. Then a subsequence of $(g_j)$ converges in $\mathcal Q$ to an element $g\in\QF_\theta\setminus\F$ with $\beta(g)=b$.
\end{proposition}

For genus at least two this is~\cite[Lemma~3.1]{LS14}, where the convergence is stated without markings.

\begin{proof}
By Proposition~\ref{prop:compactness} it is enough to show that the metrics $m(g_j)$ are bounded. The limit $g$ then satisfies $\beta(g)=b\ne0$ by Proposition~\ref{prop:continuity}, and $g\notin\F$. Suppose that the metrics are not bounded. By Lemma~\ref{lem:cone}(b) there is a simple closed curve $a$ such that, after passing to a subsequence and possibly exchanging the two sides, $L_a(m_+(g_j))\to\infty$. The numbers $i(a,\beta_\pm(g_j))$ converge. Let $p_j$ and $q_j$ be as in Lemma~\ref{lem:shortcut}. If $q_j\in\tilde S_{+,j}$, then $b_+$ has a closed leaf of weight at least $\pi$ by Proposition~\ref{prop:sameside}, which contradicts $b\in\U$.

Let $q_j\in\tilde S_{-,j}$. We apply Lemma~\ref{lem:flat}. One sheet belongs to $\tilde S_{+,j}$ and the other one to $\tilde S_{-,j}$. The area of $\bar S$ for $\bar m_+(g_j)$ is bounded. So there are a constant $R$ and elements $w_j\in\Gamma$, $w_j\neq1$, with $d_+(p_j,w_jp_j)\le R$. The point $w_jq_j$ belongs to $\tilde S_{-,j}$ and is close to $w_jp_j$, so that it lies on the $q$-sheet, and $d_-(q_j,w_jq_j)\le R+1$ for large $j$. The shortest paths on the sheets from $p_j$ to $w_jp_j$ and from $q_j$ to $w_jq_j$ have transverse measures that tend to zero by Lemma~\ref{lem:flat}. So the closed curves in $\bar S$ in the class of $w_j$ satisfy $i(w_j,\bar\beta_{\pm,j})\to0$. We need one curve in $S\setminus x$ for both sides. Let $h$ be a fixed metric in $\T_\theta$ and $\bar h$ its lift to $\bar S$, and realize the laminations $\bar\beta_{\pm,j}$ and the class of $w_j$ by geodesics for $\bar h$. Let $e_j$ be the closed geodesic in the class of $w_j$. Its transverse measures are $i(w_j,\bar\beta_{\pm,j})$. By Lemma~\ref{lem:cone}(a) no leaf meets the discs of radius $\rho_0$ around the cone points, and $e_j$ can be moved away from the cone points inside these discs without a change of the transverse measures. The projection of the resulting curve to $S$ is a closed curve $c_j$ in $S\setminus x$, which is the same for both signs, and $i(c_j,\beta_\pm(g_j))\to0$. The curves $c_j$ are neither contractible in $S\setminus x$ nor multiples of a puncture, because otherwise $w_j$ or its image under the covering would be of finite order in the orbifold fundamental group of $S$ and $w_j=1$. By Lemma~\ref{lem:fill} $b$ does not fill $S$, a contradiction.
\end{proof}

\begin{proposition}\label{prop:mixedbound}
Let $g_j\in\QF_{\theta_j}\setminus\F$ with $\theta_j\to\theta$ in $(0,\pi)^n$. Suppose that the Fenchel--Nielsen coordinates of $m_-(g_j)$ converge and that $\beta_+(g_j)\to b\in\mathcal V$, with the set $\mathcal V$ of Section~\ref{sec:results}. Then a subsequence of $(g_j)$ converges in $\mathcal Q$ to an element $g\in\QF_\theta\setminus\F$ with $\beta_+(g)=b$. The same holds if the two sides are exchanged.
\end{proposition}

Without particles, for closed surfaces of genus at least two, this is a theorem of Mesbah~\cite[Thm.~B]{Mes23}.

\begin{proof}
As before it is enough to show that $m_+(g_j)$ is bounded; the limit has the lamination $\beta_+(g)=b\ne0$ and is not Fuchsian. Suppose that it is not bounded, and let $a$ be a simple closed curve with $L_a(m_+(g_j))\to\infty$. By Lemma~\ref{lem:lengthbound} the lengths of $\beta_-(g_j)$ are bounded for the bounded metrics $m_-(g_j)$. So the laminations $\beta_-(g_j)$ stay in a compact subset of $\ML$, and $i(a,\beta_\pm(g_j))$ are bounded. Let $p_j$ and $q_j$ be as in Lemma~\ref{lem:shortcut}. If $q_j\in\tilde S_{+,j}$, then Proposition~\ref{prop:sameside} contradicts $b\in\mathcal V$.

Let $q_j\in\tilde S_{-,j}$. We replace $p_j$ and $q_j$ by their images under the same element of $\Gamma$, so that $q_j$ lies at bounded distance from a base point of $\tilde S_{-,j}$ that is moved by a fixed finite set of generators of $\Gamma$ by a bounded distance. This is possible because the metrics $m_-(g_j)$ are bounded and marked. The conclusions of Lemma~\ref{lem:shortcut} and the assumptions of Lemma~\ref{lem:flat} are not changed. There is $R$ with $d_-(q_j,wq_j)\le R$ for all generators $w$ in the finite set. So $wq_j$ lies on the $q$-sheet, and the point $wp_j\in\tilde S_{+,j}$, which is close to $wq_j$, lies on the $p$-sheet. Hence $d_+(p_j,wp_j)\le R+1$ for large $j$ and all these generators. It follows that the translation lengths on $\tilde S_{+,j}$ of all elements of $\Gamma$ are bounded, for each element by a constant that does not depend on $j$. This contradicts $L_a(m_+(g_j))\to\infty$.
\end{proof}
\space
\section{Global uniqueness for laminations and mixed data}\label{sec:global}

\subsection{The laminations that occur}\label{sec:image}
\begin{lemma}\label{lem:image}
Let $g\in\QF\setminus\F$. Then $\beta(g)\in\U$, and $\beta_\pm(g)\in\mathcal V$.
\end{lemma}

The first statement is~\cite[Lemma~4.3]{LS14}.

\begin{proof}
A closed leaf of $\beta_\pm(g)$ has weight less than $\pi$, because $C(g)$ is compact and has interior points, and so the interior dihedral angle at the leaf is positive. Suppose that $\beta(g)$ does not fill $S$. By Lemma~\ref{lem:fill}, applied to a constant sequence of laminations and to closed curves whose intersection numbers with $\beta(g)$ tend to zero, there is a curve $\ell$ that does not cross any leaf of $\beta_-(g)$ and $\beta_+(g)$ and is a simple closed curve or a leaf of a geodesic lamination with compact support. For the metrics $m_-(g)$ and $m_+(g)$ it is realized by simple geodesics $\ell_-$ and $\ell_+$, which do not meet $\Sigma$. Since they do not cross the bending laminations, their lifts to $\tilde S_\pm(g)$ are geodesics of $X$. We choose lifts that correspond to each other, that is, with the same endpoints in the boundary at infinity of $\Gamma$. As $\Gamma$ acts cocompactly on $\tilde C(g)$, the two geodesics of $X$ have bounded distance from each other, and in a $\mathrm{CAT}(-1)$ space they are equal. But $\tilde S_-(g)$ and $\tilde S_+(g)$ are disjoint, a contradiction. So $\beta(g)\in\U$.

It remains to show that $\beta_\pm(g)\ne0$. If $\beta_+(g)=0$, then $\tilde S_+(g)$ is a totally geodesic surface that is orthogonal to the singular lines. It is closed, connected and locally convex in $X$, and by Lemma~\ref{lem:cover} it is convex. So $\partial_+C(g)$ is a compact convex subset of $M$ and contains $C(g)$, which contradicts $g\notin\F$. The same holds for $\beta_-(g)$.
\end{proof}

\begin{lemma}\label{lem:open}
The sets $\U\subset\ML\times\ML$ and $\mathcal V\subset\ML$ are open. The set $\mathcal V$ is connected.
\end{lemma}
\begin{proof}
Let $b^j\to b$ in $\ML$, and suppose that $b^j$ has a closed leaf $c_j$ of weight at least $\pi$. The lengths of the $b^j$ for a fixed metric are bounded, and hence so are the lengths of the $c_j$. For a subsequence $c_j=c$ is constant. Then $b^j-\pi c$ is a measured lamination, a subsequence of these laminations converges, and $b$ has the leaf $c$ with weight at least $\pi$. So $\mathcal V$ is open. If $b^j\to b$ in $\ML\times\ML$ and the $b^j$ do not fill $S$, then there are closed curves $c_j$ as in Lemma~\ref{lem:fill} with $i(b^j_-,c_j)+i(b^j_+,c_j)\to0$, and by this lemma $b$ does not fill $S$. This shows that $\U$ is open.

If $b\in\mathcal V$, then $tb\in\mathcal V$ for $0<t\le1$. Fix a metric in $\T$. The laminations of length one are homeomorphic to a sphere of dimension $D-1\ge1$, and it is connected. The laminations of length smaller than $\pi\ell_0$, where $\ell_0$ is the smallest length of a closed geodesic, belong to $\mathcal V$ if they are not zero. So $\mathcal V$ is connected.
\end{proof}

\subsection{Coverings}\label{sec:coverings}
The following argument, in which all cone angles are considered together and the number of solutions is determined for the angles $2\pi/k_i$, is used by Lecuire and Schlenker in~\cite[Sec.~6.3]{LS14} for the conformal structures at infinity.
Let $\F_\theta\subset\QF_\theta$ be the set of Fuchsian metrics and $\mathcal Q^*=\bigcup_\theta(\QF_\theta\setminus\F_\theta)$. We identify the spaces $\T_\theta$ for different angles with $\R^D$ by the Fenchel--Nielsen coordinates and consider the maps
\[
\Phi_1=(\beta_-,\beta_+,\theta)\colon\mathcal Q^*\to\ML\times\ML\times(0,\pi)^n,\qquad\Phi_2=(m_-,\beta_+,\theta)\colon\mathcal Q^*\to\R^D\times\ML\times(0,\pi)^n .
\]
By Lemma~\ref{lem:image} the image of $\Phi_1$ is contained in $\U\times(0,\pi)^n$ and that of $\Phi_2$ in $\R^D\times\mathcal V\times(0,\pi)^n$.

\begin{proposition}\label{prop:covering}
The maps
\[
\Phi_1\colon\mathcal Q^*\to\U\times(0,\pi)^n\qquad\text{and}\qquad\Phi_2\colon\mathcal Q^*\to\R^D\times\mathcal V\times(0,\pi)^n
\]
are proper local homeomorphisms. The number of preimages of a point is finite, and it is locally constant.
\end{proposition}
\begin{proof}
The maps are continuous by Proposition~\ref{prop:continuity}, and they are proper by Propositions~\ref{prop:laminationbound} and~\ref{prop:mixedbound}. By Proposition~\ref{prop:bers} the space $\mathcal Q$ is homeomorphic to $\R^{2D}\times(0,\pi)^n$ by a map that preserves $\theta$. The set $\bigcup_\theta\F_\theta$ is closed in $\mathcal Q$, since it is the set in which $L_{\beta(g)}(m(g))=0$ by Lemma~\ref{lem:image}, and this function is continuous. Let $\Phi$ be one of the two maps, and let $\Phi^\theta$ be its restriction to $\QF_\theta\setminus\F_\theta$, regarded as a map to a manifold $\mathcal Y$ of dimension $2D$. By Proposition~\ref{prop:localinj} and invariance of domain $\Phi^\theta$ is a local homeomorphism for every $\theta$.

Let $g_0\in\QF_{\theta_0}\setminus\F_{\theta_0}$. In the product structure of $\mathcal Q$ we choose a closed ball $\mathcal B\subset\R^{2D}$ whose interior contains $g_0$ and a connected neighbourhood $\Theta_0$ of $\theta_0$ such that $\mathcal B\times\Theta_0\subset\mathcal Q^*$ and $\Phi^{\theta_0}$ is injective on $\mathcal B\times\{\theta_0\}$. We may assume that $\Phi$ maps $\mathcal B\times\Theta_0$ to a coordinate domain of $\mathcal Y$. There is a connected neighbourhood $\mathcal Y_0$ of $\Phi^{\theta_0}(g_0)$ in $\mathcal Y$ such that, after $\Theta_0$ has been decreased, $\Phi^\theta(\partial\mathcal B)\cap\mathcal Y_0=\emptyset$ for $\theta\in\Theta_0$. For $\theta\in\Theta_0$ and $y\in\mathcal Y_0$ the degree of $\Phi^\theta$ on $\mathcal B$ over $y$ does not depend on $\theta$ and $y$, and for $\theta=\theta_0$ it is $1$ or $-1$. The local degree of the local homeomorphism $\Phi^\theta$ is constant on the connected set $\mathcal B$ and is $1$ or $-1$. So every $y\in\mathcal Y_0$ has exactly one preimage in the interior of $\mathcal B$ under $\Phi^\theta$. This means that $\Phi$ is bijective from an open neighbourhood of $g_0$ in $\mathcal Q^*$ to $\mathcal Y_0\times\Theta_0$. A continuous bijection of this kind between manifolds of the same dimension is a homeomorphism, and $\Phi$ is a local homeomorphism. The space $\mathcal Q$ is a Hausdorff space by Lemma~\ref{lem:hausdorff}. A proper local homeomorphism between manifolds has finite fibres with a locally constant number of elements.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:bending}}\label{sec:bendingproof}
Let $N_1(b,\theta)$ be the number of preimages of $(b,\theta)$ under $\Phi_1$. By Proposition~\ref{prop:covering} it does not depend on $\theta\in(0,\pi)^n$, since $(0,\pi)^n$ is connected. Let $\theta_i=2\pi/k_i$ with integers $k_i\ge3$, and let $b\in\U$ be a pair of weighted multicurves. We show that $N_1(b,\theta)=1$. Let $\bar S\to S$ be the covering in Section~\ref{sec:goodcovers}. The lift $\bar b$ of $b$ is a pair of weighted multicurves on $\bar S$. Its weights are smaller than $\pi$, and it fills $\bar S$. Indeed, let $e$ be the closed geodesic in the class of a closed curve in $\bar S$ that is not contractible, for a metric that is lifted from $S$. We move $e$ away from the cone points inside the discs of radius $\rho_0$, as in the proof of Proposition~\ref{prop:laminationbound}. Its projection is a closed curve $c$ in $S\setminus x$ that is neither contractible nor a multiple of a puncture, and $i(e,\bar b_\pm)$ is the transverse measure of $c$ and at least $i(c,b_\pm)$. So $i(e,\bar b_-)+i(e,\bar b_+)\ge\eta$ with the constant $\eta$ for $b$. By the theorem of Bonahon and Otal~\cite{BO04} there is exactly one quasi-Fuchsian metric $g'$ on $\bar S\times\R$ whose bending laminations are $\bar b$. By uniqueness its conformal structures at infinity are invariant under the group of the covering, as points of the Teichm\"uller space of $\bar S$. By~\cite{MH75} the points of the Teichm\"uller space of $\bar S$ that are invariant under this group are the lifts of the points of $\T_{S,x}$. Indeed, for an invariant point the group acts on $\bar S$ by conformal maps that are isotopic to the covering transformations. The two actions define the same extension of $\pi_1(\bar S)$ by the group, with the same elliptic elements, and the isomorphism of the two orbifold fundamental groups of the quotients is induced by a homeomorphism. By Proposition~\ref{prop:bers} this pair is $c(g)$ for some $g\in\QF_\theta$. The induced metric $\bar g$ and $g'$ have the same conformal structures at infinity and are isotopic by the theorem of Bers. So $\beta(g)$ lifts to $\bar b$, and $\beta(g)=b$. As $b\neq0$, we have $g\notin\F$. If $g_1\in\QF_\theta\setminus\F$ also satisfies $\beta(g_1)=b$, then $\bar g_1$ and $\bar g$ are isotopic by uniqueness, and $g_1=g$ by Lemma~\ref{lem:descend}. This proves $N_1(b,\theta)=1$.

Consequently $N_1(b,\theta)=1$ for all $\theta\in(0,\pi)^n$ and all pairs of weighted multicurves $b\in\U$. These pairs are dense in $\ML\times\ML$, hence in the open set $\U$, and $N_1$ is locally constant. So $N_1=1$ on $\U\times(0,\pi)^n$, and $\Phi_1$ is a homeomorphism onto $\U\times(0,\pi)^n$. For every $\theta$ the map $\beta\colon\QF_\theta\setminus\F_\theta\to\U$ is a homeomorphism.\qed

In particular we obtain a proof of~\cite[Thms.~1.12 and~1.13]{LS14} in which the case of laminations supported on closed curves is reduced to the theorem of Bonahon and Otal for closed surfaces.

\begin{remark}\label{rem:rational}
The variation of the angles cannot be replaced by a topological argument in all cases. For a torus with one cone point or a sphere with four cone points we have $D=2$. Then $\QF\setminus\F$ is homeomorphic to the complement of a plane in $\R^4$, its fundamental group is infinite cyclic, and a manifold with this fundamental group has coverings of every finite degree.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:mixed}}\label{sec:mixedproof}
Let $N_2$ be the number of preimages of the points of $\R^D\times\mathcal V\times(0,\pi)^n$ under $\Phi_2$. By Proposition~\ref{prop:covering} and Lemma~\ref{lem:open} it is constant. It is at least one, since $\mathcal Q^*$ is not empty by Theorem~\ref{thm:bending}. Let $\theta_i=2\pi/k_i$ with integers $k_i\ge3$, and let $g,g'\in\QF_\theta\setminus\F$ with $m_-(g)=m_-(g')$ and $\beta_+(g)=\beta_+(g')$. By Proposition~\ref{prop:orbifold} $g=g'$. So $N_2\le1$ for these angles, and $N_2=1$ everywhere. For every $\theta$ the map $(m_-,\beta_+)\colon\QF_\theta\setminus\F_\theta\to\T_\theta\times\mathcal V$ is a homeomorphism. For $(m_+,\beta_-)$ the proof is the same.\qed
\space
\section{Angles of the form \texorpdfstring{$2\pi/k$}{2pi/k}}\label{sec:covers}

Let $\theta_i=2\pi/k_i$ with integers $k_i\ge3$. We use the covering $\bar S\to S$ and the metrics $\bar g$ on $\bar S\times\R$ from Section~\ref{sec:goodcovers}.

\subsection{Uniqueness}\label{sec:orbifoldproof}
\begin{proof}[Proof of Proposition~\ref{prop:orbifold}]
Suppose that on each side one of the data $c$, $m$ and $\beta$ agrees for $g$ and $g'$. An isotopy of $S$ relative to $x$ lifts to $\bar S$. So the corresponding data of $\bar g$ and $\bar g'$ agree on the two sides of $\bar S\times\R$. By~\cite[Thm.~1.3]{TomT} the metrics $\bar g$ and $\bar g'$ are isotopic, or $\beta$ is prescribed on both sides and both metrics are Fuchsian. For the metric on both sides this is~\cite[Thm.~1.1]{DS26}, and for the lamination on both sides it is~\cite[Thm.~1.3]{DS24}. In the first case the assertion follows from Lemma~\ref{lem:descend}. In the second case $C(\bar g)$ and $C(\bar g')$ are surfaces, and $g,g'\in\F$.
\end{proof}

\subsection{The dual volume}\label{sec:orbifoldvolume}
For $g\in\QF$ let $V^*(g)=\mathrm{Vol}(C(g))-\frac12L_{\beta(g)}(m(g))$. This is the analogue of the dual volume $V^*(N)$ in Section~\ref{sec:dualvolume} for the convex core. Volumes and lengths are multiplied by the order of $\mathcal G$ when one passes to $\bar S\times\R$. From the minimum principle~\cite[Thm.~1.6]{TomT} we therefore obtain the following statement.

\begin{proposition}\label{prop:orbifoldminimum}
Let $\theta_i=2\pi/k_i$ with integers $k_i\ge3$, and let $g,g_0\in\QF$. Then
\[
V^*(g)+\tfrac12L_{\beta(g_0)}(m(g))\ge\mathrm{Vol}(C(g_0)).
\]
If $g\notin\F$, then equality holds only for $g=g_0$.
\end{proposition}

We remark without a detailed proof that the bound with the constant $\frac14$ for the quadratic form that pairs the variations of the metric and of the bending~\cite[Thm.~1.7]{TomT} holds for these angles as well. The space $\QF$ is a complex submanifold of the space of quasi-Fuchsian metrics on $\bar S\times\R$, and one restricts the form to the vectors that are invariant under $\mathcal G$ and divides it by the order of $\mathcal G$. For such vectors the infimum in the definition of the norm in~\cite[Sec.~3.1]{TomT} can be taken over invariant tensors, because the average of a tensor over $\mathcal G$ has at most the same norm and represents the same vector.
\space
\section{Open questions}\label{sec:open}

\subsection{Other pairs of data}\label{sec:openmixed}
Theorems~\ref{thm:metric} to~\ref{thm:mixed} and Proposition~\ref{prop:bers} concern two metrics, two laminations, two conformal structures, and a metric on one side together with a lamination on the other side. We do not know whether $g\in\QF$ is determined by a conformal structure at infinity on one side and by the metric or the lamination on the other side, if the angles are not of the form $2\pi/k_i$. For manifolds without singularities this is contained in~\cite[Thm.~1.3]{TomT}.

\subsection{The quadratic form and the minimum principle}\label{sec:openform}
For manifolds without singularities the metric $m$ is of class $C^1$, and the form that pairs the variations of the metric and of the bending lamination is bounded from above by $-\frac14$ times the square of the norm of the variation~\cite[Thm.~1.7]{TomT}. The definition of this form and the differentiability of $m$ use the results of Bonahon~\cite{Bon98} on shear-bend coordinates. For general cone angles these results are not available to us, and we do not know whether $m$ is differentiable. We only prove that it is locally Lipschitz. We also do not prove that the minimum principle in Proposition~\ref{prop:orbifoldminimum} holds for all angles in $(0,\pi)$.

\subsection{Larger angles}\label{sec:openangles}
For cone angles in $[\pi,2\pi)$ the proof of Proposition~\ref{prop:gradient} does not apply; see Remark~\ref{rem:threshold}. The structure of the convex core is also different: for surfaces with such cone points the correspondence between measured laminations and measured geodesic laminations is lost; see~\cite[Sec.~1.3]{LS14}.

\subsection{Other manifolds}\label{sec:opentopology}
Convex co-compact manifolds with particles are defined in~\cite{MS09,LS14} for other topological types, and their singular set may be a graph. One may also allow cusps. We expect that the methods of Sections~\ref{sec:analysis} to~\ref{sec:laminations} apply if the singular set consists of disjoint lines, but we have not studied the compactness results of Sections~\ref{sec:core} and~\ref{sec:squeeze} in this generality. For the metric on the boundary of the convex core this is carried out in~\cite[Thm.~1.2]{TomV}, if the singular set consists of disjoint arcs and every sphere (torus) in the boundary contains at least three (one) of their endpoints. Bending laminations, singular graphs and cusps are not treated there.

\subsection{Smooth boundary}\label{sec:opensmooth}
Lecuire and Schlenker~\cite[Sec.~7]{LS14} ask whether a convex domain with smooth boundary orthogonal to the lines is determined by the induced metric or by the third fundamental form of the boundary. For the metric, constant curvature and regular domains this is Proposition~\ref{prop:Ik}. Metrics of variable curvature greater than $-1$ and the third fundamental form are treated in~\cite[Thms.~1.1 and~1.2]{TomW}, with existence and uniqueness among strictly convex regular domains, which answers the question.
\space
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}